\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,microtype,needspace,flafter}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{placeins}
\usepackage{algorithm}
\usepackage{algpseudocode}
\floatname{algorithm}{Algorithm}

\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\algrenewcommand\algorithmicensure{\textbf{Output:}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,positioning,matrix}
\usepackage[sort,compress]{cite}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\edimm}{\operatorname{edim}_{\mathrm m}}
\newcommand{\edim}{\operatorname{edim}}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf1}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}
\hypersetup{pdftitle={Edge multiset dimension of subdivided complete graphs},pdfauthor={Pedro M. M. de Castro},pdfsubject={Sharp asymptotic bounds, Sidon sets, and distance histograms},pdfkeywords={Edge multiset dimension; graph subdivision; Sidon set; degree sequence; incidence matrix}}
\title{Edge multiset dimension of subdivided complete graphs}
\author{Pedro M. M. de Castro\,\orcidlink{0000-0002-9470-7458}\\
\small Centro de Inform\'atica, Universidade Federal de Pernambuco\\
\small Recife, Pernambuco, Brazil\\
\small \texttt{pmmc@cin.ufpe.br}}
\date{October 26, 2026}
\begin{document}
\maketitle

\begin{abstract}
An edge of a graph can be identified by its distances to a suitable set
of vertices. If the reports omit the names of these vertices, only
a multiset of distances remains, and finding a suitable set becomes
more difficult. We determine the asymptotic cost of this loss of
information for subdivided complete graphs. Let \(K_n\) be the complete
graph on \(n\ge3\) vertices, and let \(S_L(K_n)\) replace
each edge with a path of \(L\) edges, where \(L\ge2\) is an integer.
Let \(\edimm\)
be the minimum number of vertices whose distance multisets distinguish
all edges. For every fixed \(L\ge3\), we prove
\[
 \edimm(S_L(K_n))=\Theta_L\!\left(n^{1+1/\lfloor L/2\rfloor}\right)
 \qquad(n\longrightarrow\infty).
\]
Retaining the names requires only \(\Theta(n)\) vertices. Without them,
the cost is quadratic at length three, has order \(n^{3/2}\) at lengths
four and five, and has smaller exponents at longer fixed lengths.
We also settle existence at the two shortest lengths for every
\(n\ge3\): no selection works at length two, whereas at length three
at most \(\binom n2\) vertices suffice. The proofs combine a count of
integer vectors with realizable vertex labels. Sidon sets distinguish
endpoint pairs at odd lengths, and exact finite certificates complete
the length-three construction.

\end{abstract}



\section{Introduction}

Distances from a few observation vertices can identify an unknown edge
of a network. Each observation vertex, called a \emph{landmark},
reports its distance to the nearer endpoint of the edge. Kelenc,
Tratnik and Yero~\cite{kelenc} introduced the edge metric dimension
to measure the smallest number of landmarks needed for this task.
Their starting point was that a set distinguishing all vertices can
still leave two edges indistinguishable. Identifying connections
therefore requires its own choice of observation vertices.

The usual record associates each distance with the landmark that
supplied it. If this association is lost, the values and their
repetitions form a multiset. Ikhlaq et al.~\cite{ikhlaq} introduced
edge multiset dimension to study identification from these records.
The graph and the landmark set remain known.
Their results include families where a small selection suffices and
families where no selection works. This raises two questions: when
does losing the names make identification impossible, and when it
remains possible, how many additional landmarks are required?

We study these questions on subdivisions of complete graphs.
For integers \(n\ge3\) and \(L\ge2\), let \(K_n\) be the complete graph
on \(n\) vertices, and let \(S_L(K_n)\) replace every edge of \(K_n\)
with a path of \(L\) edges. The replacement paths have disjoint
internal vertices. We call the inherited vertices \emph{original}
and the others \emph{internal}. Lengthening the paths adds observation
positions while preserving the symmetry among the originals, so this
family separates the freedom to place landmarks from the difficulty
of distinguishing equivalent parts of the graph.

Subdivisions already serve as examples for comparing distance
identification parameters. Knor, \v{S}krekovski and
Yero~\cite[Proposition 2.5]{knor} determined the named-distance
minimum for \(S_2(K_n)\), which grows linearly with \(n\), in their
study of vertex and edge identification in 2-connected graphs.
For multiset records, the survey of Farhan et
al.~\cite[Section 6.1]{farhan} gives computed values for small
subdivisions and asks whether \(S_2(K_n)\) has no resolving set for
every \(n\ge3\)~\cite[Problem 24]{farhan}.
These results leave a broader issue: how does the replacement length
affect both existence and the cost of identification without names?

Consider \(S_3(K_5)\), with 25 vertices and 30 edges
(Fig.~\ref{fig:information-loss}). Choose the five originals as
landmarks. A middle edge is one step from the two originals at the
ends of its path and four steps from the other three.
The two reports equal to one identify the path when their names are
retained. Once the names are removed, all ten middle edges give
\(\{1,1,4,4,4\}\). The record still identifies the middle position,
leaving ten possibilities for the path.

Choosing more vertices does not by itself settle this ambiguity.
If every vertex is selected, a permutation of the five originals
still exchanges paths while preserving the selection.
A successful choice must break this symmetry and distinguish all
30 edges. Ten suitably placed landmarks achieve this, as the construction
in Section~\ref{sec:three-matrix} will show.\footnote{\raggedright An interactive demonstration of distance reports and landmark choices is available at \url{https://www.cin.ufpe.br/~pmmc/demos/edge-multiset/}.}

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 original/.style={circle,fill=black,inner sep=0pt,minimum size=4pt},
 internal/.style={circle,draw=black!55,fill=white,inner sep=0pt,minimum size=3pt}]
\node[anchor=west] at (0,4.65) {(a) \(S_3(K_5)\)};
\node[anchor=west] at (5.0,4.65) {(b) Distances to two middle edges};
\foreach \i/\ang in {0/90,1/18,2/-54,3/-126,4/162}
 {\coordinate (v\i) at ({2.1+1.75*cos(\ang)},{2.55+1.75*sin(\ang)});}
\foreach \i/\j in {0/1,0/2,0/3,0/4,1/2,1/3,1/4,2/3,2/4,3/4}{
 \draw[black!40] (v\i)--(v\j);
 \node[internal] at ($(v\i)!1/3!(v\j)$) {};
 \node[internal] at ($(v\i)!2/3!(v\j)$) {};
}
\draw[blue!70!black,line width=1.8pt] ($(v0)!1/3!(v1)$)--($(v0)!2/3!(v1)$);
\draw[orange!85!black,line width=1.8pt] ($(v0)!1/3!(v2)$)--($(v0)!2/3!(v2)$);
\node[above right=2pt] at ($(v0)!.5!(v1)$) {$e$};
\node[left=3pt] at ($(v0)!.5!(v2)$) {$f$};
\foreach \i/\ang in {0/90,1/18,2/-54,3/-126,4/162}{
 \node[original] at (v\i) {};
 \node at ({2.1+2.02*cos(\ang)},{2.55+2.02*sin(\ang)}) {$\i$};
}
\node at (2.1,.32) {25 vertices, 30 edges};
\foreach \y/\j/\edge/\col in {3.7/1/e/blue!70!black,2.55/2/f/orange!85!black}{
 \coordinate (a) at (5.25,\y); \coordinate (b) at (7.35,\y);
 \coordinate (c) at (9.45,\y); \coordinate (d) at (11.55,\y);
 \draw (a)--(d);
 \draw[\col,line width=1.8pt] (b)--(c);
 \node[original,label=below:$0$] at (a) {};
 \node[internal] at (b) {}; \node[internal] at (c) {};
 \node[original,label=below:$\j$] at (d) {};
 \node[below=3pt] at (8.4,\y) {$\edge$};
 \node[above=3pt] at (6.3,\y) {1 step};
 \node[above=3pt] at (10.5,\y) {1 step};
}
\node[align=center,text width=7.0cm] at (8.4,1.25)
 {From every other original vertex:\\3 edges to an original vertex,\\then 1 more edge.};
\node[anchor=west] at (0,-.4) {(c) Reports in vertex order \(0,1,2,3,4\)};
\node[text=black] (re) at (2.7,-1.05) {$e:\ (1,1,4,4,4)$};
\node[text=black] (rf) at (9.1,-1.05) {$f:\ (1,4,1,4,4)$};
\node[draw,inner sep=5pt] (out) at (5.9,-2.0) {Same multiset \(\{1,1,4,4,4\}\)};
\draw[->] (re.south)--(out.north west);
\draw[->] (rf.south)--(out.north east);
\node[fill=white,inner sep=3pt] at (5.9,-1.32) {forget the names};
\end{tikzpicture}
\caption{Losing the names of the landmarks in \(S_3(K_5)\).
In (a), the five filled vertices are selected; the highlighted middle
edges are different. In (b), each is one step from the original vertices
at the ends of its replacement path.
Every other original vertex is four steps away. In (c), the two ordered
records become the same multiset. Crossings without a vertex do not
join paths.}
\label{fig:information-loss}
\end{figure}

\Needspace{10\baselineskip}
We now make the measurement precise. Throughout, graphs are finite,
simple, connected and unweighted. For a graph \(G\) with vertex set
\(V(G)\) and edge set \(E(G)\), let \(d(u,v)\) denote the number of
edges in a shortest path between vertices \(u,v\in V(G)\).
For an edge \(e=xy\in E(G)\) and a vertex \(s\in V(G)\), put
\[
 d(e,s)=\min\{d(x,s),d(y,s)\}.
\]
Fig.~\ref{fig:subdivision-measurement} illustrates the replacement
length and this distance on an expanded path.

A landmark set \(W\subseteq V(G)\) is \emph{edge multiset resolving}
if the multisets \(\{d(e,s):s\in W\}\) differ for every two distinct
edges \(e,f\in E(G)\). Each selected vertex contributes one entry;
equal distances retain their repetitions.
The least size of such a set is the \emph{edge multiset dimension}
\(\edimm(G)\), with value \(\infty\) if no such set exists.
Retaining the names of the landmarks instead gives the
\emph{edge metric dimension} \(\edim(G)\).
In both definitions, each vertex may be selected at most once.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 original/.style={circle,fill=black,inner sep=0pt,minimum size=4pt},
 internal/.style={circle,draw=black!65,fill=white,inner sep=0pt,minimum size=3.5pt}]
\node[anchor=west] at (0,4.1) {(a) Replacing one edge of \(K_5\)};
\node[anchor=west] at (6.7,4.1) {(b) Measuring from \(W=\{s_1,s_2,s_3\}\)};
\foreach \L/\yy in {2/3.25,3/2.1,5/.95}{
 \node[anchor=east] at (.65,\yy) {\(L=\L\)};
 \coordinate (left\L) at (1.05,\yy);
 \coordinate (right\L) at (5.2,\yy);
 \draw (left\L)--(right\L);
 \node[original,label=above:\(u\)] at (left\L) {};
 \node[original,label=above:\(v\)] at (right\L) {};
 \pgfmathtruncatemacro{\last}{\L-1}
 \foreach \j in {1,...,\last}{
  \node[internal] at ($(left\L)!\j/\L!(right\L)$) {};
 }
}
\node[align=center] at (3.1,.15) {\(L\) edges, \(L-1\) new vertices};
\foreach \j in {0,...,5}{\coordinate (p\j) at ({7.05+.9*\j},2.1);}
\draw (p0)--(p5);
\draw[blue!70!black,line width=1.8pt] (p2)--(p3);
\foreach \j in {1,...,4}{\node[internal] at (p\j) {};}
\node[original] at (p0) {};
\node[original] at (p5) {};
\foreach \j in {0,1,5}
 {\draw[blue!70!black,line width=.8pt] (p\j) circle[radius=4.2pt];}
\node[below=6pt] at (p0) {\(s_1\)};
\node[below=6pt] at (p1) {\(s_2\)};
\node[below=6pt] at (p5) {\(s_3\)};
\node[below=6pt] at (p2) {\(x\)};
\node[below=6pt] at (p3) {\(y\)};
\node[above=4pt] at ($(p2)!.5!(p3)$) {\(e\)};
\draw[decorate,decoration={brace,amplitude=5pt}]
 (7.05,2.55)--(8.85,2.55)
 node[midway,above=7pt] {\(d(x,s_1)=2\)};
\draw[decorate,decoration={brace,mirror,amplitude=5pt}]
 (7.05,1.3)--(9.75,1.3)
 node[midway,below=7pt] {\(d(y,s_1)=3\)};
\node at (9.25,.05) {\(d(e,s_1)=\min\{2,3\}=2\)};
\node[draw,inner sep=5pt] at (9.25,-.65)
 {Distance multiset: \(\{1,2,2\}\)};
\node[anchor=west] at (10.4,3.25) {\(L=5\)};
\end{tikzpicture}
\caption{Replacement length and distance to an edge.
In (a), the same original edge \(uv\) is replaced by paths of two,
three and five edges. This operation is applied to every edge of
\(K_5\), keeping its five original vertices.
In (b), the circled vertices form \(W=\{s_1,s_2,s_3\}\), and
\(e=xy\) is the highlighted edge on a length-five path.
The distances from \(e\) to \(s_1,s_2,s_3\) are two, one and two,
respectively, giving \(\{1,2,2\}\). Filled vertices are original.}
\label{fig:subdivision-measurement}
\end{figure}

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:main}
For every \(n\ge3\),
\[
 \edimm(S_2(K_n))=\infty,
 \qquad \edimm(S_3(K_n))\le\binom n2.
\]
For every fixed integer \(L\ge3\),
\[
 \edimm(S_L(K_n))=
 \Theta_L\!\left(n^{1+1/\lfloor L/2\rfloor}\right)
 \qquad\text{as }n\longrightarrow\infty,
\]
where the constants and the sufficient order may depend on \(L\).
\end{theorem}
The lower bound is proved in Section~\ref{sec:lower}, the matching
constructions for \(L\ge4\) in Sections~\ref{sec:symmetric}
and~\ref{sec:odd}, and the two short-length statements in
Section~\ref{sec:short}, including its finite certificates.
The first statement answers the length-two question above.
Length three then marks a change in existence at every order:
a suitable selection always exists, and its minimum size grows
quadratically in \(n\).

At lengths four and five the minimum has order \(n^{3/2}\), at
lengths six and seven it has order \(n^{4/3}\), and longer fixed
lengths give smaller exponents. With the landmark names retained,
only \(\Theta(n)\) vertices are needed at every length
(Proposition~\ref{prop:ordered}).
Thus the theorem gives matching bounds for the cost of losing
correspondence throughout this family, beyond the previously
computed finite cases. It also identifies how additional positions
along the paths reduce that cost.

The lower bound comes from comparing edges next to the same original
vertex. After accounting for the choices on each edge's own path,
the changing part depends on landmark counts in the first half of
the other endpoint's paths. Many different count vectors require
many selected vertices. For an upper bound, we choose these
vectors and realize them by selecting internal vertices.
The middle edge of an odd-length path sees the sum of its two endpoint
vectors, so these sums must identify the pair. Sidon sets supply this
property. Length three requires a separate matrix construction,
completed at the remaining finite orders by exact certificates.
Section~\ref{sec:quantitative} gives finite existence ranges and
quantifies restrictions on the available landmark positions.
The corresponding refinements use exact lattice counts, label
constructions and probabilistic bounds, developed in
Appendices~\ref{supp:exact}--\ref{app:refinements}.

\section{What the distance multiset records}\label{sec:geometry}

We first express edge distances through landmark positions on the
replacement paths. This will isolate the counts that distinguish edges
and turn equality of multisets into equations for those counts.

Throughout the article, \(n\ge3\) and \(L\ge2\) are integers. Index the
original vertices by \(0,\ldots,n-1\). Sums over original vertices and
the rows and columns of binary matrices encoding landmark selections
use these indices. For distinct
originals \(i,j\) and an integer \(0\le t\le L\), let \(x_{ij}(t)\) be
the vertex in position \(t\) on the path from \(i\) to \(j\). Thus
\(x_{ij}(0)=i\), \(x_{ij}(L)=j\), and
\(x_{ij}(t)=x_{ji}(L-t)\). We call \(ij\) the \emph{support} of each
edge on this path.

Orient an edge so that its nearer original endpoint is \(i\), and write
\[
e=x_{ij}(a)x_{ij}(a+1),\qquad
0\le a\le\lfloor(L-1)/2\rfloor,\qquad b=L-1-a.
\]
Here \(a\) and \(b\) are the distances from \(e\) to \(i\) and \(j\),
respectively, and \(a\le b\). We call \(a\) the \emph{edge depth} and
put \(\delta=b-a\); either orientation is permitted when \(a=b\).
An internal vertex \(x_{ij}(t)\) has \emph{vertex depth} \(\min(t,L-t)\).

The distances depend on how the landmark's support meets \(ij\).
On \(ij\) itself, the endpoints of \(e\) are in positions \(a\) and
\(a+1\), as shown in Fig.~\ref{fig:own-support}.
If \(t\le a\), the nearer endpoint is in position \(a\), at distance
\(a-t\); if \(t\ge a+1\), it is in position \(a+1\), at distance
\(t-(a+1)\). These two cases cover every vertex because \(t\) is an
integer. In particular, the distance is zero at either endpoint of \(e\).

\begin{figure}[!htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 v/.style={circle,fill=black,inner sep=1.8pt},
 landmark/.style={circle,fill=orange!85!black,inner sep=2.5pt},
 route/.style={blue!75!black,thick},
 other/.style={black!65,densely dashed,thick}]
\begin{scope}[shift={(.3,5.7)}]
\node[above=17pt] at (3.05,0) {(a) \(t<a\)};
\draw[black!40] (0,0)--(6.1,0);
\node[v,label=above:\(i\),label=below:\(0\)] at (0,0) {};
\node[v,label=above:\(j\),label=below:\(L\)] at (6.1,0) {};
\node[landmark,label=above:\(x_{ij}(t)\),label=below:\(t\)] at (1.35,0) {};
\fill (3.15,0) circle (1.5pt) (4.15,0) circle (1.5pt);
\draw[blue!85!black,line width=2.4pt] (3.15,0)--(4.15,0)
 node[midway,above=3pt] {\(e\)};
\node[below=3pt] at (3.15,0) {\(a\)};
\node[below=3pt] at (4.15,0) {\(a+1\)};
\draw[decorate,decoration={brace,mirror,amplitude=5pt}]
 (1.35,-.55)--(3.15,-.55) node[midway,below=7pt] {\(a-t\)};
\end{scope}
\begin{scope}[shift={(8.05,5.7)}]
\node[above=17pt] at (3.0,0) {(b) \(t>a+1\)};
\draw[black!40] (0,0)--(5.85,0);
\node[v,label=above:\(i\),label=below:\(0\)] at (0,0) {};
\node[v,label=above:\(j\),label=below:\(L\)] at (5.85,0) {};
\fill (1.45,0) circle (1.5pt) (2.45,0) circle (1.5pt);
\draw[blue!85!black,line width=2.4pt] (1.45,0)--(2.45,0)
 node[midway,above=3pt] {\(e\)};
\node[below=3pt] at (1.45,0) {\(a\)};
\node[below=3pt] at (2.45,0) {\(a+1\)};
\node[landmark,label=above:\(x_{ij}(t)\),label=below:\(t\)] at (4.1,0) {};
\draw[decorate,decoration={brace,mirror,amplitude=5pt}]
 (2.45,-.55)--(4.1,-.55) node[midway,below=7pt] {\(t-(a+1)\)};
\end{scope}
\end{tikzpicture}
\caption{Distance on the edge's own support. Positions are measured from
\(i\). In (a), the nearest endpoint of \(e\) is in position \(a\); in (b),
it is in position \(a+1\). Each brace measures the distance to that
endpoint. Moving the orange landmark to either endpoint gives distance
zero. The paths are schematic.}
\label{fig:own-support}
\end{figure}
\FloatBarrier

For the other supports, compare routes through their original endpoints,
using distance \(L\) between distinct originals.
Fig.~\ref{fig:distance-geometry} shows the two configurations where
both endpoint routes can matter.

\begin{figure}[!htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 v/.style={circle,fill=black,inner sep=1.8pt},
 landmark/.style={circle,fill=orange!85!black,inner sep=2.5pt},
 route/.style={blue!75!black,thick},
 other/.style={black!65,densely dashed,thick}]
\node at (3.2,4.05) {(a) Sharing the farther endpoint};
\node[v,label=below left:\(i\)] (i) at (.3,0) {};
\node[v,label=below right:\(j\)] (j) at (5.9,0) {};
\node[v,label=above:\(u\)] (u) at (5.9,3.2) {};
\coordinate (el) at (2.05,0);
\coordinate (er) at (2.6,0);
\draw[black!30] (i)--(j)--(u)--(i);
\node[landmark,label=left:\(x_{ju}(t)\)] (x) at (5.9,1.55) {};
\draw[route,->] (er)--(j)--(x);
\draw[other,->] (el)--(i)--(u)--(x);
\draw[blue!85!black,line width=2.4pt] (el)--(er)
  node[midway,below=6pt] {\(e\)};
\node[below=4pt] at (1.13,0) {\(a\)};
\node[below=4pt] at (4.25,0) {\(b\)};
\node[right=4pt] at (5.9,.77) {\(t\)};
\node[right=4pt] at (5.9,2.4) {\(L-t\)};
\node[fill=white,inner sep=2pt] at (2.65,1.7) {\(L\)};
\node at (3.2,-1) {via \(j\): \(b+t\)};
\node at (3.2,-1.58) {via \(i,u\): \(a+L+(L-t)\)};
\node at (11.15,4.05) {(b) Disjoint support};
\node[v,label=below left:\(i\)] (di) at (8.05,0) {};
\node[v,label=below right:\(j\)] (dj) at (13.9,0) {};
\node[v,label=above:\(u\)] (du) at (8.7,3.2) {};
\node[v,label=above:\(v\)] (dv) at (13.9,3.2) {};
\coordinate (del) at (10.4,0);
\coordinate (der) at (10.95,0);
\draw[black!30] (di)--(dj) (di)--(du)--(dv)--(di);
\node[landmark,label=below:\(x_{uv}(t)\)] (dx) at (11,3.2) {};
\draw[route] (del)--(di);
\draw[route,->] (di)--(du)--(dx);
\draw[other,->] (di)--(dv)--(dx);
\draw[blue!85!black,line width=2.4pt] (del)--(der)
  node[midway,below=6pt] {\(e\)};
\node[below=4pt] at (9.22,0) {\(a\)};
\node[below=4pt] at (12.43,0) {\(b\)};
\node[left=4pt] at (8.38,1.6) {\(L\)};
\node[fill=white,inner sep=2pt] at (10.43,1.35) {\(L\)};
\node[above=4pt] at (9.85,3.2) {\(t\)};
\node[above=4pt] at (12.45,3.2) {\(L-t\)};
\node at (11.15,-1) {via \(u\): \(a+L+t\)};
\node at (11.15,-1.58) {via \(v\): \(a+L+(L-t)\)};
\end{tikzpicture}
\caption{Routes to a landmark on another support. In (a), entering
\(ju\) through \(j\) or \(u\) gives lengths \(b+t\) and
\(a+L+(L-t)\). In (b), entering the disjoint support through \(u\) or
\(v\) gives \(a+L+t\) or \(a+L+(L-t)\). Orange vertices are landmarks.
Each complete support has length \(L\); intermediate positions are schematic.}
\label{fig:distance-geometry}
\end{figure}
\FloatBarrier

Table~\ref{tab:distances} collects these distances. In its first row,
leaving the support of \(e\) cannot shorten the segment drawn in
Fig.~\ref{fig:own-support}; in the remaining rows, the
shorter endpoint route gives the stated value.

\begin{table}[H]
\centering\small
\caption{Distances from \(e\), with \(a\le b\), \(a+b=L-1\),
\(1\le t<L\), and distinct \(u,v\notin\{i,j\}\).}\label{tab:distances}
\begin{tabular}{@{}ll@{}}
\toprule
Landmark & Distance from \(e\)\\
\midrule
\(x_{ij}(t)\), on the support &
\(\begin{cases}a-t,&t\le a,\\ t-(a+1),&t\ge a+1\end{cases}\)\\[9pt]
\(x_{iu}(t)\), sharing \(i\) & \(a+t\)\\
\(x_{ju}(t)\), sharing \(j\) & \(\min\{b+t,2L+a-t\}\)\\
\(x_{uv}(t)\), on a disjoint support & \(L+a+\min(t,L-t)\)\\
Originals \(i,j,u\) & \(a,b,L+a\), respectively\\
\bottomrule
\end{tabular}
\end{table}

Fix a landmark set \(W\subseteq V(S_L(K_n))\). To record which internal
vertices are selected, define
\[
\eta_{ij}(t)=
\begin{cases}
1,&x_{ij}(t)\in W,\\
0,&x_{ij}(t)\notin W,
\end{cases}
\qquad i\ne j,\quad 1\le t<L.
\]
The two orientations describe the same vertex, so
\(\eta_{ij}(t)=\eta_{ji}(L-t)\). Summing these indicators over paths
leaving \(i\) gives the \emph{endpoint profile}
\[
D_i(t)=\sum_{j\ne i}\eta_{ij}(t),\qquad 1\le t<L.
\]
Thus \(D_i(t)\) is the number of landmarks in position \(t\) on paths
leaving \(i\); it summarizes their individual choices in one integer.

We will count landmarks at each distance from an edge.
For \(e\in E(S_L(K_n))\) and a nonnegative integer \(h\), put
\[
 H_e^W(h)=|\{s\in W:d(e,s)=h\}|,\qquad
 H_e(z)=\sum_{h\ge0}H_e^W(h)z^h.
\]
Here \(z\) is an indeterminate and \(H_e\in\mathbb Z[z]\); the fixed
set \(W\) is suppressed in \(H_e\). Equality of these histograms is
exactly equality of the distance multisets. The polynomial collects
the integer counts: its exponent is a distance and its coefficient
is a number of landmarks.

For a landmark on a support disjoint from \(ij\), only its vertex
depth matters. Use this distance as a common baseline. A landmark
on a support sharing \(i\) or \(j\) changes one count from that
baseline; the following polynomials record the change:
\begin{align}
A_t(z)&=z^{a+t}-z^{L+a+\min(t,L-t)},\notag\\
B_t(z)&=z^{\min(b+t,2L+a-t)}-z^{L+a+\min(t,L-t)},
\qquad 1\le t<L.
\label{eq:columns}
\end{align}
Although suppressed in the notation, these polynomials depend on
\(a,b,L\). We also regard each polynomial as a column vector indexed
by distance, so its coefficient at \(z^h\) is the change at distance \(h\).

Let \(T_s\) count all internal landmarks of depth \(s\), where
\(1\le s\le k=\lfloor L/2\rfloor\). For the original vertices, put
\(\alpha_i=\ind_{\{i\in W\}}\) and \(A_0=\sum_i\alpha_i\).
We use \(\ind_{\{\mathcal P\}}=1\) when the condition \(\mathcal P\)
holds and \(0\) otherwise. The next identity begins with all landmarks
at the disjoint-support baseline and corrects the two families of
paths through the endpoints of \(e\). Landmarks on \(ij\) belong to
both families, so one final correction restores their actual distances.

\Needspace{18\baselineskip}
\begin{lemma}\label{lem:histogram}
For a fixed landmark set \(W\), let \(\eta_{ij}(t)\) be its internal
selection indicators as defined above. For
\(e=x_{ij}(a)x_{ij}(a+1)\), its histogram is
\begin{align}
H_e(z)={}&\sum_{s=1}^k T_sz^{L+a+s}
+\sum_{t=1}^{L-1}\bigl(D_i(t)A_t(z)+D_j(t)B_t(z)\bigr)+E_e(z)\notag\\
&+\alpha_i z^a+\alpha_jz^b+(A_0-\alpha_i-\alpha_j)z^{L+a},
\label{eq:histogram}
\end{align}
where the correction from the support of \(e\) is
\begin{align}
E_e(z)=\sum_{t=1}^{L-1}\eta_{ij}(t)\bigl[
&z^{\min(|t-a|,|t-(a+1)|)}-z^{a+t}\notag\\
&-z^{\min(b+L-t,L+a+t)}+z^{L+a+\min(t,L-t)}\bigr].
\label{eq:local-error}
\end{align}
With \(\|\cdot\|_\infty\) denoting the largest absolute coefficient,
any two edges \(e,f\) of the same graph, using the same set \(W\), satisfy
\begin{equation}\label{eq:error-bound}
\|E_e\|_\infty\le2,\qquad \|E_e-E_f\|_\infty\le4.
\end{equation}
\end{lemma}
\begin{proof}
Initially count each internal landmark as though its support were disjoint from \(ij\). The columns \(A_t,B_t\) correct the two families of paths, using Table~\ref{tab:distances}. A landmark on \(ij\) appears in both corrections; the summand in~\eqref{eq:local-error} restores its actual distance. Original landmarks give the last line of~\eqref{eq:histogram}.

For the coefficient bound, each of the two positive exponents in~\eqref{eq:local-error} has at most two preimages as \(t\) varies. Their ranges are disjoint: the first is at most \(b\), whereas the second is at least \(L+a+1>b\). Their combined contribution to any coefficient is therefore at most two. The exponent \(a+t\) is injective and at most \(L+a-1\). The other negative exponent is
\[
L+a+\min(\delta-t,t).
\]
Its increasing branch starts at \(L+a+1\), above the first negative range, and its decreasing branch is injective. Thus the negative contribution also has magnitude at most two at every coefficient. Subtracting these contributions proves the first bound; the second follows by the triangle inequality.
\end{proof}

We will recover the edge depth before comparing its endpoint profiles. All distances in Table~\ref{tab:distances} are at most \(L+a+k\). If a depth-\(k\) landmark lies on a disjoint support, it attains this value, so
\begin{equation}\label{eq:last-layer}
\max\{t:H_e^W(t)>0\}=L+a+k.
\end{equation}
The constructions in Sections~\ref{sec:symmetric} and~\ref{sec:odd} ensure such a landmark for every support. Equation~\eqref{eq:last-layer} then determines \(a\), and hence \(b\) and \(\delta\).

\begin{proposition}\label{prop:ordered}
For \(n\ge3\) and \(L\ge2\),
\[
\left\lceil\frac{n-1}{2}\right\rceil\le \edim(S_L(K_n))\le n.
\]
\end{proposition}
\begin{proof}
The original vertices resolve every edge: the two smallest named distances identify its support endpoints, and either endpoint distance specifies its position. This proves the upper bound. For the lower bound, associate to each landmark its original vertex, or the two endpoints of its support if it is internal. Fewer than \((n-1)/2\) landmarks leave at least two originals unassociated. Interchanging these originals induces a nontrivial automorphism that fixes every landmark and moves an edge of their replacement path. Those two edges have equal named distance records, a contradiction.
\end{proof}

\section{Counting possible distance records}\label{sec:lower}

To bound the number of landmarks from below, compare the \(n-1\) edges
next to a fixed original vertex \(i\), one on each path \(ij\).
The selection around \(i\) is common to all comparisons; the changing
part comes from the first \(k=\lfloor L/2\rfloor\) positions measured
from \(j\). The remaining positions give the same distances as a path
sharing neither endpoint with \(ij\). Choices on each edge's own path
allow only bounded repetitions of a count vector, so many different
vectors force a large total count. Fig.~\ref{fig:star} shows the
cancellation for \(L=6\), when the first three positions remain.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
original/.style={circle,fill=black,inner sep=0pt,minimum size=4pt},
internal/.style={circle,draw,fill=white,inner sep=0pt,minimum size=4pt}]
\node[anchor=west] at (0,5.9) {(a) The edge $e$ and a path starting at $j$};
\node[original,label=below:$i$] (i) at (.35,5.15) {};
\node[internal] (x) at (1.05,5.15) {};
\node[original,label=below:$j$] (j) at (3,5.15) {};
\node[original,label=below:$u$] (u) at (11.1,5.15) {};
\draw[blue!70!black,line width=1.8pt] (i)--node[above] {$e$}(x);
\draw[dashed] (x)--node[above] {5 edges}(j);
\draw (j)--(u);
\draw[dashed,black!60] (i) .. controls (.35,4.5) and (11.1,4.5) ..
 node[pos=.5,text=black,fill=white,inner sep=2pt] {6 edges from $i$ to $u$} (u);
\foreach \t in {1,...,5}{
 \node[internal] at ({3+1.35*\t},5.15) {};
 \node[above] at ({3+1.35*\t},5.28) {$t=\t$};
}
\node[anchor=west] at (0,4.2) {(b) Compare distances before subtracting the baseline};
\draw[->] (2.9,.4)--(2.9,3.55) node[above] {distance};
\draw[->] (2.9,.4)--(10.25,.4) node[right] {$t$};
\foreach \d/\y in {6/.8,7/1.6,8/2.4,9/3.2}{
 \draw[black!12] (3.25,\y)--(9.9,\y); \node[left] at (2.8,\y) {$\d$};
}
\draw[dashed,black!60] (4.35,1.6)--(5.7,2.4)--(7.05,3.2)--(8.4,2.4)--(9.75,1.6);
\draw[blue!70!black,thick] (4.35,.8)--(5.7,1.6)--(7.05,2.4)--(8.4,2.4)--(9.75,1.6);
\foreach \x/\actual/\base/\t in {4.35/.8/1.6/1,5.7/1.6/2.4/2,7.05/2.4/3.2/3,8.4/2.4/2.4/4,9.75/1.6/1.6/5}{
 \draw[black!65,fill=white] (\x-.085,\base-.085) rectangle (\x+.085,\base+.085);
 \fill[blue!70!black] (\x,\actual) circle(2.4pt);
 \node[below] at (\x,.32) {$\t$};
}
\foreach \x/\lo/\hi in {4.35/.91/1.48,5.7/1.71/2.28,7.05/2.51/3.08}{\draw[->,orange!85!black,thick] (\x,\hi)--(\x,\lo);}
\draw[black!65,fill=white] (10.6,3.05) rectangle ++(.17,.17);
\node[anchor=west] at (10.9,3.13) {baseline};
\fill[blue!70!black] (10.685,2.65) circle(2.4pt);
\node[anchor=west] at (10.9,2.65) {actual};
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (4.05,-.12)--(7.35,-.12);
\node[align=center] at (5.7,-.72) {one count moves\\from $6+t$ to $5+t$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (8.15,-.12)--(10,-.12);
\node[align=center] at (9.075,-.72) {equal contributions\\cancel};
\end{tikzpicture}
\caption{The three counts that matter when \(L=6\). In (a), \(e\) is the
edge next to \(i\), and \(t\) measures position from \(j\). In (b),
squares give the distances for the comparison path and circles give
the actual distances. At \(t=1,2,3\), the orange arrows move one count
from distance \(6+t\) to \(5+t\). At \(t=4,5\), the values agree.
Thus the changing part depends only on \(D_j(1),D_j(2),D_j(3)\).}
\label{fig:star}
\end{figure}

The relevant counting fact is elementary. Call the coordinate sum of
a nonnegative integer vector its \emph{cost}. For a positive integer
\(d\) and a real \(r\ge0\), the number of
vectors in \(\mathbb Z_{\ge0}^d\) with coordinate sum at most \(r\)
is \(\binom{\lfloor r\rfloor+d}{d}\), the Ehrhart count of the standard
simplex~\cite{beck}. It is at most \((r+1)^d\), because each coordinate
is at most \(\lfloor r\rfloor\). For example, in two coordinates, allowing
each vector twice gives two occurrences of cost zero, four of cost one
and six of cost two. To choose fifteen occurrences, three more of cost
three are needed. Their total cost is \(25\)
(Fig.~\ref{fig:layers}).

\begin{figure}[!htbp]
\centering\begin{tikzpicture}[x=1cm,y=.90cm,font=\small,>=Latex,
 profile/.style={circle,draw,fill=white,minimum size=15pt,inner sep=0pt},
 used/.style={fill=blue!12,draw=blue!65!black},
 last/.style={fill=orange!15,draw=orange!80!black}]
\node[anchor=west] at (-.35,4.55) {(a) Integer vectors};
\draw[->] (-.35,0)--(3.75,0) node[right] {$x_1$};
\draw[->] (0,0)--(0,3.6) node[above] {$x_2$};
\foreach \r in {1,2,3}{\draw[dashed,black!30] (0,\r)--(\r,0);}
\foreach \x/\y in {0/0,1/0,0/1,2/0,1/1,0/2}{\node[profile,used] at (\x,\y) {2};}
\node[profile,last] at (3,0) {2};
\node[profile,last] at (2,1) {1};
\node[profile] at (1,2) {0};
\node[profile] at (0,3) {0};
\foreach \t in {0,1,2,3}{\node[below,inner sep=1pt] at (\t,-.32) {$\t$};}
\foreach \t in {1,2,3}{\node[left,inner sep=1pt] at (-.32,\t) {$\t$};}
\node[anchor=west] at (5.25,4.55) {(b) Count and cost by layer};
\node at (5.65,3.4) {$r$};
\node at (8.2,3.4) {occurrences};
\node at (11.85,3.4) {cost};
\foreach \r/\y/\cap/\occ/\val in {0/2.8/2/2/0,1/2.05/4/4/4,2/1.3/6/6/12,3/.55/8/3/9}{
 \node at (5.65,\y) {$\r$};
 \foreach \j in {1,...,\cap}{
  \draw[black!45] ({6.25+.5*(\j-1)},\y-.18) rectangle ++(.38,.36);
 }
 \foreach \j in {1,...,\occ}{
  \ifnum\r<3 \def\col{blue!65!black}\else\def\col{orange!80!black}\fi
  \fill[\col] ({6.25+.5*(\j-1)},\y-.18) rectangle ++(.38,.36);
 }
 \node at (11.85,\y) {$\r\cdot\occ=\val$};
}
\draw[black!50] (5.25,-.02)--(12.6,-.02);
\node at (8.05,-.47) {$2+4+6+3=15$};
\node at (11.85,-.47) {$25$};
\end{tikzpicture}
\caption{Fifteen occurrences of integer vectors, with at most two per
vector. In (a), the number inside a point is its number of uses.
In (b), squares count the allowed occurrences in the layer
\(r=x_1+x_2\); filled squares are used. The last column gives each
layer's contribution to the total cost \(25\).}
\label{fig:layers}
\end{figure}
\FloatBarrier

\begin{theorem}\label{thm:lower}
Let \(L\ge2\), put \(k=\lfloor L/2\rfloor\), \(Q=2^{2k+1}\), and suppose \(n>Q+1\).
Every edge multiset resolving set in \(S_L(K_n)\) contains at least
\[
 \frac n2\left(\left(\frac{n}{2Q}\right)^{1/k}-1\right)
\]
internal vertices. In particular, for each fixed \(L\ge3\),
\(\edimm(S_L(K_n))=\Omega_L(n^{1+1/k})\) whenever a resolving set exists.
\end{theorem}
\begin{proof}
Let \(B\) be the number of selected internal vertices.
For the edge \(e_{ij}\) next to \(i\), the far-endpoint columns in
\eqref{eq:columns} are
\[
 B_t(z)=
 \begin{cases}
 z^{L-1+t}-z^{L+t},&1\le t\le k,\\
 0,&k<t<L.
 \end{cases}
\]
Thus \eqref{eq:histogram} becomes
\[
 H_{e_{ij}}(z)=C_i(z)+\alpha_j(z^{L-1}-z^L)
 +\sum_{t=1}^k D_j(t)(z^{L-1+t}-z^{L+t})+E_{e_{ij}}(z),
\]
where \(C_i\) is independent of \(j\), and the support correction
\(E_{e_{ij}}\) in~\eqref{eq:local-error} depends only on selections
along \(ij\).

For odd \(L=2k+1\), assign to \(j\) the vector
\(p_j=(D_j(1),\ldots,D_j(k))\).
Once \(i,p_j\) are fixed, only \(\alpha_j\) and the \(2k\) choices on
\(ij\) can change the histogram. There are at most \(Q\) possibilities.
For even \(L=2k\), use
\(p_j=(D_j(1),\ldots,D_j(k-1),\lfloor D_j(k)/2\rfloor)\).
The parity of \(D_j(k)\), together with \(\alpha_j\) and the \(2k-1\)
choices on \(ij\), again gives at most \(Q\) possibilities.

Consequently no vector occurs more than \(Q\) times among the \(p_j\).
Indeed, for a larger proper class of equal vectors, choose \(i\)
outside that class; two of the corresponding edges would have equal
histograms. If all \(n\) vectors agree, any \(i\) gives
\(n-1>Q\) edges and the same contradiction.

The cost \(\|p_j\|_1\) of a profile is the sum of its coordinates.
At odd length, each
internal landmark contributes once to \(\sum_j\|p_j\|_1\), so the sum is
\(B\). At even length, a middle landmark is counted at both ends before
the last coordinate is divided by two. Rounding down can only decrease
the sum. Hence \(\sum_j\|p_j\|_1\le B\) in both cases.

At least half the \(n\) profiles consequently have cost at most \(2B/n\).
There are at most \((1+2B/n)^k\) possible vectors of this cost, and each
occurs at most \(Q\) times. Counting these profiles gives
\[
 \frac n2\le Q\left(1+\frac{2B}{n}\right)^k.
\]
Solving for \(B\) gives the required number of internal landmarks.
\end{proof}

\begin{corollary}\label{cor:three-lower}
For \(n\ge10\), every resolving set in \(S_3(K_n)\) contains at least
\(n^2/16-n/2\) internal vertices.
\end{corollary}
\begin{proof}
In the preceding proof \(k=1\), \(Q=8\), and
\(\sum_j p_j=B\). The minimum sum of \(n=8q+r\) nonnegative integers,
each used at most eight times, fills \(0,\ldots,q-1\) eight times
and then uses \(q\) another \(r\) times. Therefore
\[
 B\ge4q(q-1)+rq
 =\frac{n^2}{16}-\frac n2+\frac{r(8-r)}{16},
 \qquad 0\le r<8.
\]
\end{proof}

The same filling argument gives an exact finite bound in any
dimension. Lemma~\ref{lem:cost} computes the minimum total cost by
filling successive layers of integer vectors, and
Corollary~\ref{cor:exact-lower} applies this count to the endpoint
profiles above. These refinements are proved in Appendix~\ref{supp:exact}.
\FloatBarrier

\section{Symmetric endpoint profiles}
\label{sec:symmetric}

The lower bound suggests assigning a different short integer label to
each original vertex and realizing its coordinates as landmark counts.
We first do this with symmetric profiles. At each original vertex \(i\),
we require equal landmark counts in positions \(s\) and \(L-s\), measured
along all paths leaving that same vertex. For a fixed depth \(s\), these
counts will form the degree sequence of a simple graph. Selecting the
corresponding path positions turns these graphs into the landmark set.

The main issue is recovery. An off-center edge sees the two endpoint
labels differently, and the equations below recover them separately.
A central edge at an odd length sees only their sum. Thus arbitrary
distinct labels suffice at even lengths, while symmetric profiles at
odd lengths require distinct pair sums. This distinction will explain
why the odd-length construction of Section~\ref{sec:odd} uses asymmetric
profiles.

Put \(k=\lfloor L/2\rfloor\).
We seek a selection with endpoint counts
\[
 D_i(s)=D_i(L-s)=d_{i,s}\quad(1\le s<L/2).
\]
If \(L=2k\), the midpoint in position \(k\) has count \(D_i(k)=d_{i,k}\).
For each pair of positions \(s,L-s\) with \(1\le s<L/2\), combine
their contributions from~\eqref{eq:columns} into
\(\Phi_s=A_s+A_{L-s}\) and \(\Psi_s=B_s+B_{L-s}\). Explicitly,
\[
 \begin{aligned}
 \Phi_s&=z^{a+s}+z^{a+L-s}-2z^{L+a+s},\\
 \Psi_s&=z^{b+s}+z^{\min(b+L-s,L+a+s)}-2z^{L+a+s}.
 \end{aligned}
\]
When \(L=2k\), position \(k\) is a single midpoint, so its contribution
occurs once. Thus \(\Phi_k=A_k\) and \(\Psi_k=B_k\), namely
\[
 \Phi_k=z^{a+k}-z^{L+a+k},\qquad
 \Psi_k=z^{b+k}-z^{L+a+k}.
\]
The histogram for a selection without original vertices is
\[
 H_e(z)=\sum_{s=1}^{k}T_s z^{L+a+s}
       +\sum_{s=1}^{k}(d_{i,s}\Phi_s+d_{j,s}\Psi_s)+E_e(z).
\]

\begin{lemma}[Recovery from symmetric profiles]
\label{lem:symmetric-recovery}
For \(u=(u_1,\ldots,u_k)\) and \(v=(v_1,\ldots,v_k)\) in
\(\mathbb R^k\), consider the real linear map
\(\mathcal S_a:\mathbb R^k\times\mathbb R^k\to\mathbb R[z]\) given by
\[
 \mathcal S_a(u,v)=\sum_{s=1}^{k}(u_s\Phi_s+v_s\Psi_s).
\]
If \(\delta=b-a>0\), this map is injective.
If \(\delta=0\), which occurs only for odd \(L\), its kernel is
\(\{(u,v):u+v=0\}\).
\end{lemma}
\begin{proof}
Suppose \(\mathcal S_a(u,v)=0\).
Reading the coefficients at \(a+1,\ldots,a+k\) gives
\[
 u_s=0\quad(s\le\min(k,\delta)),\qquad
 u_s+v_{s-\delta}=0\quad(\delta<s\le k).
\]
Every other monomial of the columns has exponent above this range.
For \(\delta=0\), the two column families agree; their distinct
first exponents show that their common map is injective.
Thus the kernel is exactly \(u+v=0\).

If \(\delta\ge k\), the low coefficients give \(u=0\).
Each \(\Psi_s\) has smallest exponent \(b+s\) with positive coefficient.
These exponents strictly increase, so elimination in increasing order
gives \(v=0\).

It remains to consider \(0<\delta<k\).
For a paired coordinate \(s\), the coefficient at \(L+a+s\) gives
\[
 \begin{array}{ll}
 u_s+v_s=0,&2s>\delta,\\
 2u_s+v_s=0,&2s=\delta,\\
 2u_s+v_s-v_{\delta-s}=0,&2s<\delta.
 \end{array}
\]
Indeed, the negative terms contribute \(-2(u_s+v_s)\).
A positive second term of \(\Psi_t\) reaches this exponent precisely
when \(\min(\delta-t,t)=s\).
For \(2s<\delta\), the two indices are \(s,\delta-s\);
for \(2s=\delta\), there is the single index \(s\);
for \(2s>\delta\), there is none.
The relevant indices in the first two cases are below
\(\delta<k\), so they are always paired coordinates.
The equality case can occur only when \(L\) is odd, since then
\(\delta\) is even.
For even \(L\), the middle coordinate instead gives
\[
 u_k+v_k=0.
\]
No positive second term reaches \(L+a+k\).

The low coefficients first give \(u_1=\cdots=u_\delta=0\).
For \(\delta/2<s\le\delta\), the high equations give \(v_s=0\).
They also give \(v_s=0\) when \(2s=\delta\).
For \(s<\delta/2\), the coordinate \(v_{\delta-s}\) is already zero,
so \(v_s=0\) follows.
Finally, for \(s>\delta\), the earlier coordinate \(v_{s-\delta}=0\)
gives \(u_s=0\) through the low equation. The high equation, or the
middle equation if applicable, then gives \(v_s=0\).
Induction proves injectivity. Fig.~\ref{fig:rank} displays these dependencies for one even length.
\end{proof}

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\small,>=Latex,
 state/.style={draw,rounded corners=2pt,minimum width=2.3cm,
   minimum height=.75cm,fill=white},
 index/.style={circle,draw,minimum size=6.5mm,inner sep=1pt},
 seed/.style={index,fill=black!15}]
\node at (6.5,4.55) {(a) One propagation step, \(4\le s\le9\)};
\node[state] (known) at (1.4,3.15) {\(v_{s-3}=0\)};
\node[state] (low) at (6.5,3.15) {\(u_s=0\)};
\node[state] (high) at (11.6,3.15) {\(v_s=0\)};
\draw[->,thick] (known)--(low)
  node[midway,above=14pt] {coefficient of \(z^{a+s}\)};
\draw[->,thick] (low)--(high)
  node[midway,above=14pt] {coefficient of \(z^{L+a+s}\)};
\node at (3.95,2.48) {\(u_s+v_{s-3}=0\)};
\node at (9.05,2.48) {\(u_s+v_s=0\)};
\node at (6.5,1.55) {(b) Three chains cover all nine indices};
\foreach \first/\second/\third/\y in {1/4/7/.65,2/5/8/-.25,3/6/9/-1.15}{
  \node[seed] (first\first) at (3,\y) {\(\first\)};
  \node[index] (second\first) at (6.5,\y) {\(\second\)};
  \node[index] (third\first) at (10,\y) {\(\third\)};
  \draw[->] (first\first)--(second\first);
  \draw[->] (second\first)--(third\first);
}
\node[align=center] at (6.5,-2)
  {Index \(s\) means \(u_s=v_s=0\). Shading marks the initial zeros.};
\end{tikzpicture}
\caption{Recovery in Lemma~\ref{lem:symmetric-recovery}, for \(L=18\), \(k=9\), \(a=7\), \(b=10\), and \(\delta=3\). In (a), the two indicated coefficients successively force \(u_s=0\) and \(v_s=0\) once \(v_{s-3}=0\). The final step \(s=9\) uses the single middle-position columns. In (b), the shaded indices are the initial zeros, and the same step reaches all remaining indices.}\label{fig:rank}
\end{figure}
\FloatBarrier

\begin{proposition}[Realizing symmetric codes]
\label{prop:symmetric-codes}
Let \(L\ge4\), \(k=\lfloor L/2\rfloor\), and let \(Q\) be a positive
integer with \(n\ge14Q\).
Suppose that \(n\) labels
\[
 c_i\in\{0,\ldots,Q-1\}^{k}
\]
are distinct when \(L\) is even. When \(L\) is odd, suppose
\(c_i+c_j=c_u+c_v\) implies \(\{i,j\}=\{u,v\}\) for all pairs with
\(i\ne j\) and \(u\ne v\).
Then \(S_L(K_n)\) has an edge multiset resolving set with symmetric
profiles and size less than
\[
 6(L-1)nQ.
\]
\end{proposition}
\begin{proof}
Choose the target degrees
\[
 d_{i,s}=6(Q+c_{i,s}).
\]
For each coordinate these degrees have even sum and lie between
\(m_0=6Q\) and \(M_0=12Q-6<n\).
Lemma~\ref{lem:graphical} applies, since
\[
 \frac{(M_0+m_0+1)^2}{4m_0}
 =\frac{(18Q-5)^2}{24Q}<13.5Q<n.
\]
Thus there is a simple graph \(G_s\) with these degrees.
For each edge of \(G_s\), select the two positions \(s,L-s\) if
\(s<L/2\). If \(L=2k\) and \(s=k\), select its single middle vertex.
The selections use distinct vertices for different coordinates and
realize the required profiles.

For a unified count, let \(w_s=2\) at a paired coordinate and \(w_k=1\)
at a middle coordinate. The number of depth-\(s\) landmarks is
\[
 T_s=\frac{w_s}{2}\sum_i d_{i,s}\ge3w_s nQ.
\]
Among these, at most
\[
 w_s(d_{i,s}+d_{j,s})<24w_sQ
\]
have supports meeting a fixed pair \(i,j\).
Since \(n\ge14Q>8\), there is a depth-\(k\) landmark on a support
disjoint from every given support.
The largest occupied histogram distance is therefore \(L+a+k\),
and it identifies \(a\).

For two edges of equal depth, subtract their histogram identities.
The global terms cancel. Every coefficient of the difference of the
linear terms is divisible by six, whereas the support-correction
difference has coefficient norm at most four.
Equality of the histograms therefore forces equality of the linear terms.

For \(\delta>0\), Lemma~\ref{lem:symmetric-recovery} recovers
the two degree vectors in order. The labels are distinct in both
parities of \(L\): in the odd case, \(c_i=c_j\) with \(i\ne j\) would
give \(c_i+c_h=c_j+c_h\) for a third index \(h\), contrary to the
pair-sum hypothesis. Distinct labels therefore determine the ordered
endpoints.
For \(\delta=0\), it recovers their sum. This pair-sum property determines
the unordered endpoints, and their support has one central edge.
This distinguishes every edge.
Finally,
\[
 |W|=\sum_s\frac{w_s}{2}\sum_i d_{i,s}
       <6nQ\sum_s w_s
       =6(L-1)nQ.
\]
\end{proof}

\begin{corollary}\label{prop:even}
Let \(L=2k\ge4\) and \(Q=\lceil n^{1/k}\rceil\).
If \(n\ge14Q\), then
\[
 \operatorname{edim}_{\rm m}(S_{2k}(K_n))<6(2k-1)nQ.
\]
For fixed \(k\ge2\), this is \(O_k(n^{1+1/k})\).
\end{corollary}
\begin{proof}
There are \(Q^k\ge n\) labels in the box.
Use any \(n\) distinct labels in
Proposition~\ref{prop:symmetric-codes}.
\end{proof}

\section{Odd lengths: Sidon labels and projected kernels}\label{sec:odd}

Let \(L=2k+1\), with \(k\ge2\). Symmetric profiles require
\(\Theta_k(n^{1+2/k})\) landmarks when \(k\ge3\)
(Corollary~\ref{cor:symmetric-odd}). To reach the exponent \(1+1/k\),
we let the counts at opposite positions vary separately. This gives
\(2k\) coordinates for each endpoint profile.
At the central edge, \(a=b=k\),
so the two endpoint columns in~\eqref{eq:columns} coincide.
Their contribution records only the sum of the endpoint profiles.
We will choose Sidon labels so that this sum identifies the pair.
Away from the center, one endpoint's change can be cancelled by a
change at the other. We must also prevent these cancellations.
For each edge position, we describe the changes that can be hidden
and bound the dimension of the space they form. This bound will allow
us to discard the conflicting pairs from a Sidon set while keeping
enough labels for all \(n\) originals.

\subsection{The linear information retained by a noncentral edge}

A noncentral edge may hide a change at one endpoint through cancellation
at the other. We bound the dimension of these changes by viewing the
histogram columns as edges between distance levels and counting the
connected components of this auxiliary graph.

Write \(\delta=2r\), where \(1\le r\le k\), and remove the common factor \(z^a\) from the columns. Let \(e_j\) be the coordinate vector for exponent \(j\) in a space with coordinates \(1,\ldots,3k+1\). Denote the resulting matrices by \(\mathcal A\) and \(\mathcal B_r\). Their columns are
\begin{align}
\mathcal A_t&=e_t-e_{L+\min(t,L-t)},&&1\le t\le2k,\notag\\
(\mathcal B_r)_t&=e_{t+2r}-e_{L+\min(t,L-t)},&&1\le t<L-r,\notag\\
(\mathcal B_r)_t&=0,&&L-r\le t\le2k.
\label{eq:incidence-columns}
\end{align}
Each nonzero column has one entry \(+1\) and one entry \(-1\), so
we can draw it as an edge joining their coordinate indices. These
indices are distance levels shifted by \(a\), because we removed
\(z^a\). The incidence-matrix rank formula converts the component count into
the dimension bound below.
Allikvere~\cite[Lemma 11]{allikvere} uses such graphs in a probabilistic
analysis of hypercube histograms.
Fix a field \(\F\), and set
\begin{equation}\label{eq:projected-kernel}
U_r=\{u\in\F^{2k}:\mathcal A u+\mathcal B_r v=0
\text{ for some }v\in\F^{2k}\}.
\end{equation}
A vector in \(U_r\) is therefore a change at the nearer endpoint whose
effect can be cancelled at the farther endpoint. To recover the nearer
endpoint, we need labels whose nonzero differences avoid every \(U_r\).

\begin{lemma}\label{lem:odd-kernel}
Over every field, \(\mathcal A\) is injective, \(\ker\mathcal B_r\) consists of vectors supported on their last \(r\) coordinates, and
\[
\dim U_r\le k-1.
\]
\end{lemma}
\begin{proof}
The \(\mathcal A\)-columns form \(k\) disjoint two-edge stars. Star \(s\) has leaves \(s,L-s\) and center \(L+s\), for \(1\le s\le k\); exponent \(L\) is isolated. Thus \(\rank\mathcal A=2k\). Each nonzero \(\mathcal B_r\)-column has smallest nonzero coordinate \(t+2r\), with coefficient one. These coordinates strictly increase with \(t\), so these columns are independent. Hence \(\rank\mathcal B_r=2k-r\) and its kernel is as stated.

To bound \(\dim U_r\), we now show that adding the
\(\mathcal B_r\)-columns joins enough of the stars.
Figure~\ref{fig:contraction} follows this step for \(k=3,r=1\):
the columns \((\mathcal B_1)_5=e_7-e_9\) and
\((\mathcal B_1)_4=e_6-e_{10}\) leave two components, and
\((\mathcal B_1)_3=e_5-e_{10}\) connects them.

Contract the \(\mathcal A\)-stars to vertices \(1,\ldots,k\), and call the isolated exponent \(L\) vertex \(0\). For every \(j>r\), the column \((\mathcal B_r)_{L-j}\) joins \(j\) to \(|j-2r|<j\). These edges form a forest with roots \(0,\ldots,r\). The component of an index is determined by its residue modulo \(2r\), up to sign: each step preserves that class and strictly decreases the index until it reaches its unique representative in \(\{0,\ldots,r\}\).

The additional column \((\mathcal B_r)_k\) joins \(k\) to \(|k+1-2r|\). Its endpoints lie in different forest components. Otherwise \(k\equiv\pm(k+1)\pmod{2r}\), which would require the even integer \(2r\) to divide either one or \(2k+1\). The contracted graph therefore has at most \(r\) components.

Contraction preserves the number of components, so the original incidence graph on \(3k+1\) vertices also has at most \(r\) components. An oriented incidence matrix on \(v\) vertices with \(c\) components has rank \(v-c\) over every field, as follows by taking a spanning forest and eliminating its leaves. Consequently,
\[
\rank[\mathcal A\ \mathcal B_r]\ge3k+1-r.
\]
Since \(\mathcal A\) is injective, it maps \(U_r\) bijectively to the intersection of the two column spaces. Thus
\[
\dim U_r=\rank\mathcal A+\rank\mathcal B_r
-\rank[\mathcal A\ \mathcal B_r]\le k-1.
\]
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 level/.style={circle,draw=black!70,fill=none,minimum size=5.5mm,inner sep=1pt},
 component/.style={circle,draw,fill=none,minimum size=7mm,inner sep=1pt},
 acol/.style={blue!65!black,thick},
 bcol/.style={black!70,very thick},
 extra/.style={orange!85!black,very thick,densely dashed}]
\node[anchor=west] at (-.3,8.3)
 {(a) A graph of coefficient levels};
\node[anchor=west,font=\footnotesize] at (-.3,7.8)
 {For example, \((\mathcal B_1)_5=e_7-e_9\) gives the edge from \(7\) to \(9\).};
\foreach \s/\left/\right/\top/\x in {2/2/5/9/4,3/3/4/10/8,1/6/1/8/12}{
 \draw[rounded corners=3pt,fill=blue!3,draw=black!45]
   (\x-1.5,4.75) rectangle (\x+1.5,7.2);
 \node[level] (c\s) at (\x,6.65) {$\top$};
 \node[level] (l\s) at (\x-.85,5.35) {$\left$};
 \node[level] (r\s) at (\x+.85,5.35) {$\right$};
 \draw[acol] (c\s)--(l\s) (c\s)--(r\s);
 \node[inner sep=0pt] at (\x,4.43) {Star \(\s\)};
 \node[component] (v\s) at (\x,2.75) {$\s$};
 \draw[->,black!50] (\x,4.14)--(v\s.north);
}
\draw[rounded corners=3pt,fill=blue!3,draw=black!45]
 (-.2,4.75) rectangle (1.6,7.2);
\node[level] (isolated) at (.7,6.65) {$7$};
\node[inner sep=0pt] at (.7,4.43) {Isolated level};
\node[component] (v0) at (.7,2.75) {$0$};
\draw[->,black!50] (.7,4.14)--(v0.north);
\draw[bcol] (isolated)--(c2);
\node[inner sep=0pt,font=\footnotesize] at (2.05,7.01) {\((\mathcal B_1)_5\)};
\draw[extra] (r2)--(c3);
\node[inner sep=0pt,font=\footnotesize] at (6,6.43) {\((\mathcal B_1)_3\)};
\draw[bcol] (c3)--(l1);
\node[inner sep=0pt,font=\footnotesize] at (10,6.40) {\((\mathcal B_1)_4\)};
\node[align=center,font=\footnotesize] at (6,3.85) {contract\\each box};
\node[anchor=east] at (-.15,2.75) {(b)};
\draw[bcol] (v0)--(v2) node[midway,below=5pt,text=black,font=\footnotesize] {\((\mathcal B_1)_5\)};
\draw[extra] (v2)--(v3) node[midway,below=5pt,text=black,font=\footnotesize] {\((\mathcal B_1)_3\)};
\draw[bcol] (v3)--(v1) node[midway,below=5pt,text=black,font=\footnotesize] {\((\mathcal B_1)_4\)};
\node[align=center,font=\footnotesize] at (6.65,1.6)
 {The solid edges leave two components. The dashed edge joins them.};
\node[draw=black!40,rounded corners=2pt,align=center,inner sep=7pt] at (6.65,.52)
 {The shown columns connect all ten levels.\\[3pt]
 \(\rank[\mathcal A\ \mathcal B_1]\ge10-1=9
 \quad\Longrightarrow\quad \dim U_1\le6+5-9=2.\)};
\end{tikzpicture}
\caption{How connectivity bounds the ambiguity in
Lemma~\ref{lem:odd-kernel}, for \(L=7\), \(k=3\), \(r=1\), and \(a=2\).
In (a), the vertices are coefficient indices after removing \(z^2\).
The six blue edges are the \(\mathcal A\)-columns; three
\(\mathcal B_1\)-columns connect their boxed components.
In (b), each box becomes one vertex, retaining those connections.
The solid edges leave two components and the dashed edge joins them.
Thus the displayed columns connect all ten levels, giving rank at
least nine. Since \(\mathcal A\) and \(\mathcal B_1\) have ranks six
and five, at most two independent changes at one endpoint can be
cancelled by changes at the other.}\label{fig:contraction}
\end{figure}

\FloatBarrier
\subsection{Removing the ambiguous differences}

We remove labels whose differences lie in the spaces \(U_r\), so that
cancellation cannot hide the nearer endpoint's label. For an abelian
group, call a subset \(C\) \emph{Sidon} if every equality
\(c_1+c_2=c_3+c_4\) between elements of \(C\) gives the same unordered
pair, including repetitions. Every nonzero difference then has at most
one ordered representation, so counting the forbidden differences
bounds how many labels must be discarded.

\begin{lemma}\label{lem:pruning}
Let \(q\) be an odd prime power and \(d,s\) positive integers.
Let \(C\subseteq\F_q^d\) be Sidon, and let \(U_1,\ldots,U_s\)
be subspaces of \(\F_q^d\). There is a subset \(C'\subseteq C\) on which each quotient map modulo \(U_j\) is injective, with
\[
|C'|\ge |C|-\frac12\sum_{j=1}^s(q^{\dim U_j}-1).
\]
\end{lemma}
\begin{proof}
For each \(j\), a nonzero difference in \(U_j\) has at most one ordered representation in \(C\). The two directions of an unordered pair give distinct opposite differences because \(q\) is odd. There are therefore at most \((q^{\dim U_j}-1)/2\) unordered pairs whose difference lies in \(U_j\). Remove one endpoint of each such pair for all \(j\). The remaining set has the stated size and no two of its elements agree
in any of the quotients. Fig.~\ref{fig:pruning} illustrates the removal
for one quotient.
\end{proof}

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=.55cm,y=.55cm,font=\footnotesize,>=Latex]
\foreach \shift/\title in {0/{(a) All seven labels},7/{(b) Four surviving labels}}{
 \begin{scope}[xshift=\shift cm]
 \node at (3.2,6.2) {\title};
 \draw[->] (-.4,0)--(7,0) node[right] {\(x\)};
 \draw[->] (0,-.3)--(0,4.85) node[above] {\(x^2\bmod7\)};
 \foreach \x in {0,...,6}{\draw (\x,-.08)--(\x,.08);\node[below] at (\x,-.1) {\x};}
 \foreach \y in {1,...,4}\node[left] at (-.1,\y) {\y};
 \end{scope}
}
\foreach \a/\b/\y in {1/6/1,2/5/4,3/4/2}
 \draw[orange!80!black,dashed,thick] (\a,\y)--(\b,\y);
\foreach \x/\y in {0/0,1/1,2/4,3/2,4/2,5/4,6/1}
 \fill[blue!75!black] (\x,\y) circle(2.5pt);
\begin{scope}[xshift=7cm]
\foreach \x/\y in {0/0,1/1,2/4,3/2}\fill[blue!75!black] (\x,\y) circle(2.5pt);
\foreach \x/\y in {4/2,5/4,6/1}{
 \draw[black!65] (\x-.12,\y-.12)--(\x+.12,\y+.12);
 \draw[black!65] (\x-.12,\y+.12)--(\x+.12,\y-.12);
}
\end{scope}

\end{tikzpicture}
\caption{Deleting ambiguous label differences. In (a), the seven points
\((x,x^2)\) in \(\mathbb F_7^2\) form a Sidon set. Projection modulo
the horizontal subspace keeps only the second coordinate; dashed lines
join the three conflicting pairs. In (b), deleting one point from each
pair leaves four different second coordinates. The deletion bound is
\((7-1)/2=3\). Elements of \(\mathbb F_7\) are drawn using their representatives
in \(\{0,\ldots,6\}\).}
\label{fig:pruning}
\end{figure}

Choose a prime \(q>k\), and fix a basis of \(\F_{q^k}\) over \(\F_q\). Since \(k\ge2\), the characteristic is odd. The classical Sidon parabola is
\begin{equation}\label{eq:parabola}
C=\{(x,x^2):x\in\F_{q^k}\}\subseteq\F_q^{2k}.
\end{equation}
Its first \(k\) coordinates specify \(x\). To recall its Sidon property, equality of two pair sums gives equal sums of the two field elements and of their squares. Since the characteristic is odd, the products also agree. The unordered pairs are the roots of the same monic quadratic; see~\cite{cilleruelo,ruiz}.

Apply Lemma~\ref{lem:pruning} to the \(k\) projected kernels of Lemma~\ref{lem:odd-kernel}, now over \(\F_q\). It gives a Sidon subset \(C'\) with injective quotient maps and
\begin{equation}\label{eq:surviving-labels}
|C'|\ge q^k-\frac{k}{2}(q^{k-1}-1)>\frac{q^k}{2}.
\end{equation}
Thus \(q^k\ge2n\) supplies \(n\) distinct labels \(c_i\in C'\). In what follows, each coordinate is represented by its integer in \(\{0,\ldots,q-1\}\).

\subsection{Balancing the labels and recovering the edges}

For each pair of positions \(s,L-s\), a zero-diagonal binary matrix
specifies the selection: a one in entry \((i,j)\) selects \(x_{ij}(s)\).
Its row \(i\) sums to \(D_i(s)\), and its column \(j\) sums to \(D_j(L-s)\).
Summing all row margins and summing all column margins count the
same selected vertices, so these two totals must agree.
The Sidon labels need not have this balance. We will adjust their last
\(k\) coordinates to obtain it, after separating the integer labels
by a fixed scale. That separation will prevent the adjustments and
the support correction from hiding a nonzero label difference.

\Needspace{12\baselineskip}
\begin{proposition}\label{prop:odd}
Let \(L=2k+1\), \(k\ge2\). Choose a prime \(q>k\) with \(q^k\ge2n\), and put
\[
K=2k+5,\qquad m=K(q-1)+1.
\]
If \(n>12\) and \(2n\ge9m+3\), then
\[
\edimm(S_{2k+1}(K_n))<k(2m+1)n.
\]
For every fixed \(k\ge2\), suitable primes give the bound \(O_k(n^{1+1/k})\) for all sufficiently large \(n\).
\end{proposition}
\begin{proof}
Take the labels just constructed, indexed by \(0\le i<n\).
We choose target values for the endpoint counts \(D_i(t)\), for \(1\le t\le2k\).
First let
\[
\mu_t=\left\lfloor\frac{K\sum_i c_{i,t}}n\right\rfloor,
\qquad R_t=K\sum_i c_{i,t}-n\mu_t\in\{0,\ldots,n-1\}.
\]
Begin with degrees \(2m+Kc_{i,t}-\mu_t\). For every \(1\le s\le k\), modify coordinate \(L-s\) in exactly \(|R_s-R_{L-s}|\) entries by \(\sgn(R_s-R_{L-s})\). Denote these corrections by \(\varepsilon_{i,t}\), setting them to zero in the first \(k\) coordinates, and write
\begin{equation}\label{eq:balanced-degrees}
D_{i,t}=2m+Kc_{i,t}-\mu_t+\varepsilon_{i,t}.
\end{equation}
Here \(D_{i,t}\) is the target value of \(D_i(t)\).
Write \(\varepsilon_i=(\varepsilon_{i,1},\ldots,\varepsilon_{i,2k})
\in\mathbb Z^{2k}\).
The number of modified entries is less than \(n\), so the choices are possible. Within a fixed coordinate all corrections belong to \(\{0,\sigma_t\}\) for a single sign \(\sigma_t\). In particular,
\begin{align}
\sum_iD_{i,s}&=\sum_iD_{i,L-s}=2mn+R_s,&&1\le s\le k,\notag\\
m&\le D_{i,t}\le3m.\label{eq:balance}
\end{align}
The bounds use \(0\le\mu_t\le K(q-1)\) and \(|\varepsilon_{i,t}|\le1\).

For each pair \(s,L-s\), realize the margins by Lemma~\ref{lem:margins}. Their total is at least \(2mn\), and their maximum is at most \(3m\). The required inequality is
\[
(3m+1)3m\le2mn,
\]
which is exactly \(2n\ge9m+3\). It also implies \(3m<n\). Select the internal vertices specified by these \(k\) matrices, and no originals. Opposite positions are distinct since \(L\) is odd. Equation~\eqref{eq:balance} gives
\begin{equation}\label{eq:odd-size}
|W|=\sum_{s=1}^k\sum_iD_{i,s}
=2kmn+\sum_{s=1}^kR_s<k(2m+1)n.
\end{equation}

There are at least \(nm\) landmarks of depth \(k\). The supports meeting either endpoint of a given edge contain at most \(12m\) such landmarks. Since \(n>12\), a depth-\(k\) landmark lies on a disjoint support, and~\eqref{eq:last-layer} identifies \(a\).

Now compare edges \(e=x_{ij}(a)x_{ij}(a+1)\) and
\(f=x_{uv}(a)x_{uv}(a+1)\) of the same depth. The global terms in~\eqref{eq:histogram} cancel, as do the constants \(2m-\mu_t\) in their endpoint profiles. For \(\mathbf x,\mathbf y\in\mathbb Z^{2k}\), define
\(\mathcal T_a(\mathbf x,\mathbf y)=
\sum_{t=1}^{2k}(x_tA_t+y_tB_t)\in\mathbb Z[z]\). Equality of histograms gives
\begin{align}
0={}&K\mathcal T_a(c_i-c_u,c_j-c_v)\notag\\
&+\mathcal T_a(\varepsilon_i-\varepsilon_u,
\varepsilon_j-\varepsilon_v)+E_e-E_f.
\label{eq:rounding}
\end{align}
Each correction difference vanishes in the first \(k\) coordinates and
has every coordinate of absolute value at most one, since its sign is fixed within each
remaining coordinate. Each endpoint map has at most \(k\) such columns,
each with coefficient norm at most one. The correction image therefore
has coefficient norm at most \(2k\). Together with~\eqref{eq:error-bound},
the second line of~\eqref{eq:rounding} has coefficient norm at most
\(2k+4<K\).
The first line has coefficients divisible by \(K\). Therefore
\begin{equation}\label{eq:exact-label-map}
\mathcal T_a(c_i-c_u,c_j-c_v)=0
\end{equation}
over the integers, and hence modulo \(q\).

If the edge is central, the two column families agree. After removing \(z^a\), each is \(\mathcal A\), which is injective. Equation~\eqref{eq:exact-label-map} gives \(c_i+c_j=c_u+c_v\) over \(\F_q\). The Sidon property identifies the unordered support, which determines its central edge.

For a noncentral edge, write \(b-a=2r\). We recover the nearer endpoint first. Equation~\eqref{eq:exact-label-map} gives \(c_i-c_u\in U_r\), so injectivity modulo \(U_r\) gives \(i=u\). The equation then becomes \(\mathcal B_r(c_j-c_v)=0\). By Lemma~\ref{lem:odd-kernel}, this kernel is supported on the last \(r\le k\) coordinates. Thus the first \(k\) coordinates of \(c_j,c_v\) agree. These specify the field element \(x\) in~\eqref{eq:parabola}, and hence the entire label, so \(j=v\). The ordered support and the already known \(a\) identify the edge. Thus every pair is distinguished.

Finally, Bertrand's postulate supplies a prime between \(X\) and \(2X\), where
\[
X=\max\{k+1,3,\lceil(2n)^{1/k}\rceil\}.
\]
For fixed \(k\), this gives \(q=O_k(n^{1/k})\), while \(m=O_k(n^{1/k})\). Since \(k\ge2\), both hypotheses on \(n\) eventually hold. Equation~\eqref{eq:odd-size} proves the asserted asymptotic bound.
\end{proof}

The scale \(K=2k+5\) used above follows from a bound of \(2k\) on
the balancing correction and four on the support error.
Lemma~\ref{lem:odd-correction} reduces the first bound to two by
examining the last \(k\) columns more closely. The combined error
is therefore at most six, allowing the fixed scale \(K=7\);
Proposition~\ref{supp:prop:odd-seven} gives the resulting finite bound.

\section{The two shortest subdivisions}\label{sec:short}
Increasing a replacement path from two to three edges gives each
support two independently selectable internal vertices. We show how
this changes the answer from impossibility to existence for every
order. In the matrix description, the single shared selection at
length two imposes symmetry; length three permits different entries
in the two directions. The first part proves that symmetry forces a
collision. The remaining parts construct the nonsymmetric matrices
and complete their finite verification.

\subsection{Length two: every selection leaves a collision}\label{sec:two}
At length two, the two directions of a support share the same internal
landmark choice. We show that this symmetry forces a collision by
encoding a selection as a symmetric binary matrix and comparing its
row sums.

\begin{theorem}\label{short:thm:two}
For every integer \(n\ge3\), \(\edimm(S_2(K_n))=\infty\).
\end{theorem}
The proof follows in this subsection, after
Lemmas~\ref{short:lem:repeated} and~\ref{short:lem:threshold}.
The first finds a collision when two adjusted degrees coincide; the
second gives an explicit matrix form for the remaining case.

Write \(v_0,\ldots,v_{n-1}\) for the original vertices, and \(w_{ij}=w_{ji}\)
for the vertex inserted on \(v_iv_j\). Thus \(w_{ij}=x_{ij}(1)\),
and we abbreviate its selection indicator \(\eta_{ij}(1)\) to
\(\eta_{ij}\) throughout the length-two argument. Every edge is \(e_{ij}=v_iw_{ij}\)
for a unique ordered pair \(i\ne j\). For an arbitrary landmark set \(W\), put
\[
 \alpha_i=\ind_{\{v_i\in W\}},\quad \eta_{ij}=\ind_{\{w_{ij}\in W\}},\quad
 d_i=\sum_{j\ne i}\eta_{ij},\quad A_0=\sum_i \alpha_i,\quad B=\sum_{i<j}\eta_{ij}.
\]
The counts of selected vertices at distances \(0,1,2,3\) from \(e_{ij}\) are
\begin{equation}\label{short:eq:twohist}
 (\alpha_i+\eta_{ij},\ \alpha_j+d_i-\eta_{ij},\
 A_0-\alpha_i-\alpha_j+d_j-\eta_{ij},\ B-d_i-d_j+\eta_{ij}).
\end{equation}
For example, the vertices at distance one are \(v_j\) and the \(w_{ik}\)
with \(k\notin\{i,j\}\); at distance three they are precisely the
\(w_{k\ell}\) with support disjoint from \(\{i,j\}\).
Put \(t_i=d_i+\alpha_i\) and \(r_i=d_i-\alpha_i\).
Equality of the histograms in~\eqref{short:eq:twohist} is equivalent to equality of
\begin{equation}\label{short:eq:two_code}
 \Gamma(i,j)=(\alpha_i+\eta_{ij},\ t_i+\alpha_j,\ r_j).
\end{equation}
Indeed, a triple \((x,y,z)\) recovers the histogram as
\((x,y-x,A_0+z-x,B-y-z+x)\).

\begin{lemma}\label{short:lem:repeated}
If \(t_u=t_v\) for distinct \(u,v\), then two distinct edges have equal
distance multisets.
\end{lemma}
\begin{proof}
If \(\alpha_u=\alpha_v\), then \(d_u=d_v\) and \(r_u=r_v\), so
\(\Gamma(u,v)=\Gamma(v,u)\).
Otherwise interchange the indices to have \(\alpha_u=0,\alpha_v=1\).
Then \(d_u=d_v+1\), whence
\[
 \sum_{j\notin\{u,v\}}(\eta_{uj}-\eta_{vj})=1.
\]
For some such \(j\), \(\eta_{uj}=1,\eta_{vj}=0\), and~\eqref{short:eq:two_code}
gives \(\Gamma(u,j)=\Gamma(v,j)\).
\end{proof}

The remaining case is described by the following matrix form of
Aguilar's classification~\cite[Theorem~2.1]{aguilar}. The diagonal entries
represent loops counted once in each degree.

\begin{lemma}\label{short:lem:threshold}
Let \(M\) be a symmetric binary matrix of order \(n\) with distinct row sums.
After possibly replacing \(M\) by its entrywise complement and simultaneously
ordering its rows and columns, its entries are
\[
 M_{ij}=\ind_{\{i+j\geq n\}},\qquad 0\leq i,j<n.
\]
\end{lemma}
\begin{proof}
The \(n\) distinct row sums belong to \(\{0,\ldots,n\}\).
A zero row and an all-ones row cannot coexist in a symmetric matrix.
Thus the row sums are either \(0,\ldots,n-1\) or \(1,\ldots,n\).
Complement if necessary, and order them increasingly.
Row zero vanishes. Row \(n-1\) is one except in column zero.
Deleting these two rows and columns leaves row sums \(0,\ldots,n-3\).
Induction, starting with orders one and two, gives the stated formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{short:thm:two}]
Repeated values of \(t_i\) are covered by Lemma~\ref{short:lem:repeated}.
In the remaining case, apply Lemma~\ref{short:lem:threshold} to the symmetric matrix whose
diagonal is \(\alpha_i\) and whose off-diagonal entries are \(\eta_{ij}\).
Complementation is legitimate: the full vertex set gives every edge the
same histogram
\[
 \left(2,n-1,2n-4,\binom{n-2}{2}\right),
\]
so complementing \(W\) preserves every collision.

We may consequently assume
\[
 t_i=i,\qquad \alpha_i=\ind_{\{2i\geq n\}},\qquad
 \eta_{ij}=\ind_{\{i+j\geq n\}},\qquad r_i=i-2\alpha_i.
\]
For \(n=3,4\), substitution into~\eqref{short:eq:two_code} gives
\(\Gamma(0,2)=\Gamma(1,0)=(0,1,0)\).
For \(n\geq5\), put \(h=\lceil n/2\rceil\). Then \(h\geq3\),
\(h+1\leq n-1\), and
\[
 \Gamma(0,h+1)=\Gamma(1,h-1)=(0,1,h-1).
\]
Indeed, both first coordinates vanish, both second coordinates equal one,
and \(r_{h+1}=r_{h-1}=h-1\). These are valid distinct edges.
Complementation transfers the collision back to the original landmark set
when needed.
\end{proof}

Distinct row sums still leave two edges indistinguishable.
For \(n=6\), Fig.~\ref{fig:two-matrix} follows the entries and row sums
that produce their common record.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 pathvertex/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=3.8pt}]
\node[anchor=west] at (-.2,.65) {(a) Landmark bits and counts};
\node[anchor=west] at (5.8,.65) {(b) Cell $\longrightarrow$ edge $\longrightarrow$ record};
\foreach \i in {0,...,5}{
 \node[left] at (-.12,{-.45*\i-.225}) {$\i$};
 \node[above] at ({.45*\i+.225},.12) {$\i$};
 \foreach \j in {0,...,5}{
  \pgfmathtruncatemacro{\bit}{\i+\j>=6}
  \ifnum\bit=1\fill[black!10] ({.45*\j},{-.45*\i}) rectangle ++(.45,-.45);\fi
  \draw[black!25] ({.45*\j},{-.45*\i}) rectangle ++(.45,-.45);
  \node at ({.45*\j+.225},{-.45*\i-.225}) {$\bit$};
 }
 \pgfmathtruncatemacro{\diagbit}{2*\i>=6}
 \pgfmathtruncatemacro{\derived}{\i-2*\diagbit}
 \node at (3.3,{-.45*\i-.225}) {$\i$};
 \node at (4.1,{-.45*\i-.225}) {$\diagbit$};
 \node at (4.9,{-.45*\i-.225}) {$\derived$};
 \draw[black!70] ({.45*\i},{-.45*\i}) rectangle ++(.45,-.45);
}
\foreach \x/\l in {3.3/{t_i},4.1/{\alpha_i},4.9/{r_i}}{
 \node[above] at (\x,.12) {$\l$};
}
\draw[blue!75!black,line width=1.3pt] (1.8,0) rectangle ++(.45,-.45);
\draw[orange!85!black,line width=1.3pt] (.9,-.45) rectangle ++(.45,-.45);
\node at (2.45,-3.18) {$M_{ij}=\mathbf1_{\{i+j\ge6\}}$};
\node[anchor=north west,text width=5.2cm,align=left] at (-.2,-3.65)
 {Diagonal entries give $\alpha_i$.\\[3pt]
  Off-diagonal entries give $\eta_{ij}$.\\[3pt]
  Outlined cells: $(0,4)$ and $(1,2)$.};

\draw[blue!75!black,line width=.8pt,rounded corners=2pt] (5.8,.1) rectangle (14.35,-2.35);
\node[anchor=west] at (6.0,-.2) {Cell $(0,4)$: $M_{04}=\eta_{04}=0$};
\draw (6.4,-.87)--(8.65,-.87);
\draw[blue!75!black,line width=1.8pt] (6.4,-.87)--(7.525,-.87);
\foreach \x/\lab in {6.4/{v_0},7.525/{w_{04}},8.65/{v_4}}{
 \node[pathvertex] at (\x,-.87) {};
 \node[below=3pt] at (\x,-.87) {$\lab$};
}
\node[above=3pt] at (6.9625,-.87) {$e_{04}$};
\node[anchor=west] at (9.35,-.88) {$e_{04}=v_0w_{04}$};
\node[anchor=west,align=left] at (6.0,-1.79)
 {$\Gamma(0,4)=(\alpha_0+\eta_{04},\,t_0+\alpha_4,\,r_4)$\\[4pt]
  $\phantom{\Gamma(0,4)}=(0+0,\,0+1,\,2)=(0,1,2)$};

\draw[orange!85!black,line width=.8pt,rounded corners=2pt] (5.8,-2.65) rectangle (14.35,-5.1);
\node[anchor=west] at (6.0,-2.95) {Cell $(1,2)$: $M_{12}=\eta_{12}=0$};
\draw (6.4,-3.62)--(8.65,-3.62);
\draw[orange!85!black,line width=1.8pt] (6.4,-3.62)--(7.525,-3.62);
\foreach \x/\lab in {6.4/{v_1},7.525/{w_{12}},8.65/{v_2}}{
 \node[pathvertex] at (\x,-3.62) {};
 \node[below=3pt] at (\x,-3.62) {$\lab$};
}
\node[above=3pt] at (6.9625,-3.62) {$e_{12}$};
\node[anchor=west] at (9.35,-3.63) {$e_{12}=v_1w_{12}$};
\node[anchor=west,align=left] at (6.0,-4.54)
 {$\Gamma(1,2)=(\alpha_1+\eta_{12},\,t_1+\alpha_2,\,r_2)$\\[4pt]
  $\phantom{\Gamma(1,2)}=(0+0,\,1+0,\,2)=(0,1,2)$};
\node[draw,inner sep=5pt] at (10.075,-5.64)
 {$\Gamma(0,4)=\Gamma(1,2)=(0,1,2)$};
\end{tikzpicture}
\caption{From landmark bits to a collision at length two, for \(n=6\).
In (a), the adjacent columns give \(t_i=i\), \(\alpha_i=M_{ii}\), and
\(r_i=i-2\alpha_i\). In (b), the cells \((0,4)\) and \((1,2)\) give
the internal-vertex bits \(\eta_{04}\) and \(\eta_{12}\); the highlighted
edges are \(e_{04}=v_0w_{04}\) and \(e_{12}=v_1w_{12}\).
Substitution from (a) gives \(\Gamma(0,4)=\Gamma(1,2)=(0,1,2)\).
Here \(A_0=3\) and \(B=6\), so~\eqref{short:eq:two_code} gives the common
histogram \((0,1,5,3)\), ordered by distances zero through three.}
\label{fig:two-matrix}
\end{figure}

For \(n=2\), the graph is a path and an endpoint resolves its edges.
Thus the restriction \(n\geq3\) is sharp.

\FloatBarrier

\subsection{Length three: encode the landmarks by a matrix}\label{sec:three-matrix}
The two internal vertices on each support can now be selected
independently. We encode this freedom in a binary matrix and express
the edge histograms through its row sums, column sums and diagonal,
so that conditions on these quantities will ensure that all edges
are distinguished. Fig.~\ref{fig:matrix-landmarks} illustrates
this encoding with an order-five matrix from the CSV data and its ten
landmarks.
Write each replacement path as \(v_i-x_{ij}-x_{ji}-v_j\), where
\(x_{ij}=x_{ij}(1)\). In this length-three argument, abbreviate
\(\eta_{ij}(1)\) to \(\eta_{ij}\); now \(\eta_{ij}\) and \(\eta_{ji}\)
refer to two different vertices. Set
\[
 \alpha_i=\ind_{\{v_i\in W\}},\quad \eta_{ij}=\ind_{\{x_{ij}\in W\}},\quad
 p_i=\sum_{j\ne i}\eta_{ij},\quad q_i=\sum_{j\ne i}\eta_{ji},\quad
 A_0=\sum_i \alpha_i,\quad B=\sum_i p_i.
\]
Here \(p_i,q_i\) are integers; the letter \(p\) without a subscript will
denote a prime. Denote terminal edges by \(T_{ij}=v_ix_{ij}\), for ordered
pairs \(i\ne j\), and middle edges by \(E_{ij}=x_{ij}x_{ji}\), for
unordered pairs \(\{i,j\}\). Put \(s_{ij}=\eta_{ij}+\eta_{ji}\).
It is convenient to encode \(W\) by a full binary matrix \(M\), allowing
its diagonal to be nonzero:
\begin{equation}\label{short:eq:matrix_encoding}
 \alpha_i=M_{ii},\qquad \eta_{ij}=M_{ij}\ (i\ne j),\qquad
 R_i=\sum_j M_{ij}=p_i+\alpha_i,\qquad
 Q_i=\sum_j M_{ji}=q_i+\alpha_i.
\end{equation}
Every entry equal to one selects exactly one vertex. Hence
\(|W|=\sum_iR_i\). The diagonal entries correspond to original vertices.

\begin{figure}[H]
\centering\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\path[use as bounding box] (0,-.65) rectangle (14.7,7.25);
\node[anchor=west] at (.1,7) {(a)};
\node at (2.1,7) {\(M\), with \(n=5\)};
\foreach \j in {0,...,4}
  \node[font=\footnotesize] at ({.9+.5*\j},6.55) {\(\j\)};
\foreach \i in {0,...,4}
  \node[font=\footnotesize] at (.38,{6.12-.5*\i}) {\(\i\)};
\foreach \i/\bits in {0/{0,0,0,0,0},1/{0,0,0,0,1},2/{0,1,1,0,0},3/{1,1,0,0,1},4/{1,1,0,1,1}} {
  \foreach \b [count=\j from 0] in \bits {
    \ifnum\b=1
      \fill[black!12] ({.65+.5*\j},{5.87-.5*\i}) rectangle ++(.5,.5);
    \fi
    \draw[black!35] ({.65+.5*\j},{5.87-.5*\i}) rectangle ++(.5,.5);
    \node at ({.9+.5*\j},{6.12-.5*\i}) {\(\b\)};
  }
}
\node[font=\footnotesize] at (3.45,6.55) {$R_i$};
\foreach \i in {0,...,4}{\node[font=\footnotesize] at (3.45,{6.12-.5*\i}) {$\i$};}
\node[font=\footnotesize] at (.38,3.55) {$Q_j$};
\foreach \j/\q in {0/2,1/3,2/1,3/1,4/3}{\node[font=\footnotesize] at ({.9+.5*\j},3.55) {$\q$};}
\node[font=\footnotesize] at (1.9,3.0) {\(\sum_{i,j}M_{ij}=10\)};
\draw[-{Latex},thick] (3.8,5.6)--(4.65,5.6)
  node[midway,above,font=\footnotesize] {decode};
\node[anchor=west] at (4.55,7) {(b)};
\node at (9.15,7) {A representative path};
\draw[very thick,blue!70!black] (5.2,5.6)--(7.7,5.6);
\draw[very thick,orange!85!black] (7.7,5.6)--(10.2,5.6);
\draw[thick] (10.2,5.6)--(12.7,5.6);
\node[circle,draw,fill=white,inner sep=2.8pt] at (5.2,5.6) {};
\foreach \x in {7.7,10.2,12.7}
  \node[circle,draw,fill=black,inner sep=2.8pt] at (\x,5.6) {};
\foreach \x/\v/\b in {5.2/{v_1}/{M_{11}=0},7.7/{x_{14}}/{M_{14}=1},10.2/{x_{41}}/{M_{41}=1},12.7/{v_4}/{M_{44}=1}}{
  \node at (\x,6.05) {\(\v\)};
  \node[font=\footnotesize] at (\x,5.08) {\(\b\)};
}
\node[font=\footnotesize,text=black] at (6.45,5.86) {\(T_{14}\)};
\node[font=\footnotesize,text=black] at (8.95,5.86) {\(E_{14}\)};
\node[align=center,text width=9cm,font=\footnotesize] at (9.1,4.12)
  {Filled vertices are landmarks. The matrix selects \(v_2,v_4\)\\
   and eight internal vertices. Both histograms use all ten.};
\node[anchor=west] at (.1,2.40) {(c)};
\node[text=black] at (3.55,2.40) {\(T_{14}=v_1x_{14}\)};
\node[anchor=west] at (7.05,2.40) {(d)};
\node[text=black] at (10.5,2.40) {\(E_{14}=x_{14}x_{41}\)};
\foreach \ox/\col/\vals in {1.2/{blue!70!black}/{1,1,3,3,2,0},8.15/{orange!85!black}/{2,1,2,3,1,1}}{
  \begin{scope}[shift={(\ox,.20)}]
  \draw[-{Latex}] (-.42,0)--(4.1,0);
  \draw[-{Latex}] (-.42,0)--(-.42,1.75);
  \node[font=\footnotesize,rotate=90] at (-1.0,.85) {count};
  \node[font=\footnotesize,anchor=west] at (3.75,-.3) {distance};
  \foreach \h in {1,2,3}{
    \draw (-.48,{.45*\h})--(-.36,{.45*\h});
    \node[left,font=\footnotesize] at (-.5,{.45*\h}) {\(\h\)};
  }
  \foreach \v [count=\j from 0] in \vals {
    \fill[\col!75] ({.7*\j-.2},0) rectangle ({.7*\j+.2},{.45*\v});
    \node[above,font=\footnotesize] at ({.7*\j},{.45*\v+.03}) {\(\v\)};
    \node[below,font=\footnotesize] at ({.7*\j},-.03) {\(\j\)};
  }
  \end{scope}
}
\node[font=\footnotesize] at (3.3,-.45) {No landmark is at distance five.};
\node[font=\footnotesize] at (10.25,-.45) {One landmark is at distance five.};
\end{tikzpicture}
\caption{From a matrix to unnamed distances. In (a), a binary matrix
of order five selects ten landmarks. Its row and column sums are shown
in the margins. Diagonal ones select originals;
off-diagonal ones select the corresponding internal vertices.
In (b), the path from \(v_1\) to \(v_4\) illustrates four entries;
filled vertices are selected. In (c) and (d), the histograms of
\(T_{14}\) and \(E_{14}\) count distances to all ten landmarks encoded
by the matrix. Both have total mass ten, and their multiplicities
distinguish these two edges; distance five already separates their
types in this example. The CSV certificate checks all edge pairs.}\label{fig:matrix-landmarks}
\end{figure}

The two histograms, ordered by distance from zero to five, are
\begin{align}
 H_T(i,j)=\bigl(&\alpha_i+\eta_{ij},\ p_i-\eta_{ij}+\eta_{ji},\
 \alpha_j+q_i-\eta_{ji},\notag\\[-2pt]
 &A_0-\alpha_i-\alpha_j+p_j-\eta_{ji},\
 B-p_i-q_i-p_j+\eta_{ji},\ 0\bigr),\label{short:eq:terminal}\\
 H_E(i,j)=\bigl(&s_{ij},\ \alpha_i+\alpha_j,\
 p_i+p_j-s_{ij},\ q_i+q_j-s_{ij},\notag\\[-2pt]
 &A_0-\alpha_i-\alpha_j,\
 B-p_i-p_j-q_i-q_j+s_{ij}\bigr).\label{short:eq:middle}
\end{align}
For a terminal edge, distance zero selects its two endpoints; distance one
selects \(x_{ji}\) and the other \(x_{ik}\); distance two selects \(v_j\)
and the other \(x_{ki}\); distance three selects the remaining original
vertices and the \(x_{jk}\) with \(k\ne i,j\). The remaining internal
vertices have distance four.
For a middle edge, the two originals have distance one, the other
internals near these originals have distance two, their partners have
distance three, the other originals have distance four, and internals
supported outside \(\{i,j\}\) have distance five. This proves both formulas.

We seek matrices satisfying
\begin{equation}\label{short:eq:target}
 R_i=i,\qquad 2Q_i-\alpha_i\equiv f(i)+d\pmod p,\qquad
 f(i)=\frac{i(i+3)}2,\quad 0\le i<n,
\end{equation}
where \(p\ge n+5\) is prime and \(d\in\{0,\ldots,p-1\}\)
is a common shift. Throughout this construction, \(x\bmod p\)
denotes the representative in \(\{0,\ldots,p-1\}\) of an integer \(x\).
The pair \((i,f(i))\) lies on an affine image of the Sidon parabola.
The added linear term makes its consecutive differences \(i+2\),
which will also distinguish terminal edges.
\begin{proposition}\label{short:prop:separation}
Let \(n\ge7\), let \(p\ge n+5\) be prime, and suppose a binary matrix
has row sums \(R_i=i\), column sums \(Q_i\), and diagonal \(\alpha_i\) satisfying
\eqref{short:eq:target} for some \(d\). The corresponding landmark set resolves
\(S_3(K_n)\) and has size \(n(n-1)/2\).
\end{proposition}
\begin{proof}
Interpret the matrix using~\eqref{short:eq:matrix_encoding}.
Every entry equal to one selects one vertex, so
\(|W|=\sum_iR_i=n(n-1)/2\).

\emph{Middle edges.}
Equation~\eqref{short:eq:middle} recovers \(\alpha_i+\alpha_j\), \(R_i+R_j=i+j\),
and \(Q_i+Q_j\).
It therefore recovers \(i+j\) and \(f(i)+f(j)+2d\) modulo \(p\).
The latter quantity, together with \(i+j\), determines
\(i^2+j^2\), then \(ij\), and hence the unordered pair
\(\{i,j\}\). Here \(p\) is odd, and the labels \(0,\ldots,n-1\)
are distinct modulo \(p\). Thus all middle edges are distinguished.

\emph{Terminal edges with a common origin.}
The sum of the first two entries of~\eqref{short:eq:terminal} is \(i+\eta_{ji}\),
so it identifies \(\eta_{ji}\) for fixed \(i\).
The third entry then identifies \(\alpha_j\), and the fourth, which equals
\(A_0+j-\alpha_i-2\alpha_j-\eta_{ji}\), identifies \(j\).

\emph{Terminal edges with different origins.}
Suppose \(H_T(i,j)=H_T(u,v)\) with \(i<u\).
The sum of the first two entries forces \(u=i+1\), \(\eta_{ji}=1\),
and \(\eta_{vu}=0\).
Set \(\Delta_1=\alpha_u-\alpha_i\) and
\(\Delta_2=\alpha_j-\alpha_v\).
The other equalities give
\[
 Q_u-Q_i=\Delta_1+\Delta_2-1,\qquad
 j-v=1-\Delta_1+2\Delta_2.
\]
Writing \(Z_i=2Q_i-\alpha_i\), a collision consequently requires
\(Z_u-Z_i=\Delta_1+2\Delta_2-2\in\{-5,-4,\ldots,1\}\).
The value \(-5\) forces \(\Delta_1=\Delta_2=-1\) and \(j=v\), contradicting
\(\Delta_2=-1\). Hence the difference must lie in
\(\{-4,-3,-2,-1,0,1\}\).
On the other hand,~\eqref{short:eq:target} implies
\[
 Z_{i+1}-Z_i\equiv f(i+1)-f(i)=i+2\pmod p.
\]
The residue \(i+2\) belongs to \(\{2,\ldots,n\}\), which is disjoint from
\(\{p-4,p-3,p-2,p-1,0,1\}\), because \(p\ge n+5\).
This excludes every terminal-edge collision.

\emph{Separating the two types.}
For any middle support \(\{i,j\}\), one of the three largest row
indices \(k\) is outside this support.
Its internal outdegree is \(p_k=k-\alpha_k\ge n-4\ge3\).
At most two of its selected vertices \(x_{k\ell}\) have
\(\ell\in\{i,j\}\). At least one is therefore supported entirely
outside \(\{i,j\}\), and is at distance five from the middle edge.
Every terminal histogram has distance-five coordinate zero.
This proves that \(W\) resolves all edges.
\end{proof}
\subsection{Producing the matrix margins}\label{sec:three-balance}
The remaining task is to make the column sums add up to
\(N=0+1+\cdots+(n-1)=n(n-1)/2\), while keeping enough room for a
chosen diagonal. Each residue produced by \(f(i)+d\) offers two choices. Write
\(p=2m+1\).
For a shift \(d\), put
\begin{equation}\label{short:eq:low}
 r_i=(f(i)+d)\bmod p\in\{0,\ldots,2m\},\qquad
 L_i=\lceil r_i/2\rceil,\qquad \alpha_i^0=r_i\bmod2.
\end{equation}
The low choice \((Q_i,\alpha_i)=(L_i,\alpha_i^0)\) satisfies \(2Q_i-\alpha_i=r_i\).
The high choice is
\begin{equation}\label{short:eq:lift}
 Q_i=L_i+m+1-\alpha_i^0,\qquad \alpha_i=1-\alpha_i^0,
\end{equation}
and satisfies \(2Q_i-\alpha_i=r_i+p\).
Thus the column increases by \(m\) at odd residues and by \(m+1\)
at even residues.

Start with all low choices. If their sum is \(S\), the deficit is \(D=N-S\).
Raising \(X\) odd-residue columns and \(Y\) even-residue columns gives
the exact balance precisely when
\[
 D=mX+(m+1)Y.
\]
We choose the smallest eligible low values in each class, ordered by
\((L_i,i)\), and leave index zero unraised. This moves the columns
towards the middle of their possible range. The resulting concentration
provides room in the matrix inequalities, even after the diagonal is fixed.
The relevant error is controlled by the quadratic character
\(\chi:\mathbb Z\to\{-1,0,1\}\) modulo \(p\): it is \(0\) on multiples
of \(p\), \(1\) on nonzero squares modulo \(p\), and \(-1\) otherwise.
An interval bound \(C_\chi\ge0\) means that
\[
 \left|\sum_{j=u+1}^{u+\ell}\chi(j)\right|\le C_\chi
 \qquad(u\in\mathbb Z,\quad \ell\in\{0,\ldots,p\}).
\]
The character is periodic, so this includes intervals that wrap modulo
\(p\). Appendix~\ref{app:three} proves the following quantitative statement.

\begin{proposition}\label{short:prop:quadratic_matrix}
Let \(p=2m+1\) be prime, let \(n=p-g\), and suppose \(g\ge5\) and
\(m\ge150\). If the quadratic character modulo \(p\) has absolute sum
at most \(C_\chi\) on every interval of residues and
\begin{equation}\label{short:eq:effective_condition}
 H:=C_\chi+g+2\le m/12,
\end{equation}
then a binary matrix satisfying~\eqref{short:eq:target} exists.
The shift \(d\) can be chosen even in \([m/2,3m/2]\), with \(\alpha_0=0\).
\end{proposition}

The proof in Appendix~\ref{app:three} first uses
Lemma~\ref{short:lem:diagonal} to quantify the room needed for the
chosen diagonal. Varying the modular shift then makes the column
total match the row total, as illustrated in
Fig.~\ref{fig:residue-walk}. Lifting the smallest columns preserves
enough room in every matrix cut. Fig.~\ref{short:fig:distribution}
illustrates the concentration mechanism; the tail estimates in
Appendix~\ref{app:three} establish the required finite bounds.

Dusart's prime-gap estimate and Lapkova's character-sum estimate imply
these hypotheses for every \(n\ge10\,000\)
(Corollary~\ref{short:cor:threshold}). Exact certificates cover all
remaining orders in Section~\ref{sec:certificates}.
Corollary~\ref{cor:three-lower} supplies the lower bound in the theorem
below. Together these results give:
\begin{theorem}\label{short:thm:three}
For every \(n\ge3\),
\[
 \edimm(S_3(K_n))\le\binom n2.
\]
For \(n\ge10\), the lower bound is \(n^2/16-n/2\). Consequently
\(\edimm(S_3(K_n))=\Theta(n^2)\) as \(n\to\infty\).
\end{theorem}

\subsection{Certifying the remaining orders}\label{sec:certificates}
The analytic construction leaves the bounded range \(3\le n<10\,000\).
We complete it with two forms of exact certificate.
Small orders are supplied as explicit binary matrices. For the larger
orders, it suffices to give margins and diagonal entries and verify the
following criterion.

\begin{lemma}\label{short:lem:finite_cuts}
Let \(\alpha_i\in\{0,1\}\), with \(\alpha_0=0\), and let the integers \(Q_i\)
satisfy \(\sum_iQ_i=n(n-1)/2\) and \(0\le Q_i-\alpha_i\le n-1\).
Put \(q_i=Q_i-\alpha_i\). For each \(1\le k\le n\), form the weights
\[
 w_i^{(k)}=i-\alpha_i+\ind_{\{q_i\ge k\}},
\]
and write \(w_{(1)}^{(k)}\ge\cdots\ge w_{(n)}^{(k)}\) for their
nonincreasing rearrangement.
A binary matrix with row sums \(i\), column sums \(Q_i\), and diagonal
\(\alpha_i\) exists if and only if
\begin{equation}\label{short:eq:finite_cuts}
 \sum_{i=0}^{n-1}\min(q_i,k)
 \ \ge\ \sum_{j=1}^{k}w_{(j)}^{(k)}
 \qquad(1\le k\le n).
\end{equation}
\end{lemma}
\begin{proof}
Reserve the diagonal entries and apply the forbidden-diagonal flow
criterion in Lemma~\ref{lem:margins}.
For a row subset \(I\) of size \(k\), its right side is
\[
 \sum_j\min(q_j,k-\ind_{\{j\in I\}})
 =\sum_j\min(q_j,k)-\sum_{i\in I}\ind_{\{q_i\ge k\}}.
\]
Thus its cut condition is
\(\sum_{i\in I}w_i^{(k)}\le\sum_j\min(q_j,k)\).
The largest left side is the sum of the \(k\) largest weights.
The empty subset satisfies the condition, and the integer flow criterion
proves the equivalence. Fig.~\ref{fig:finite-cut} shows this conversion
for one cut in the order-five example.
\end{proof}

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\path[use as bounding box] (0,0) rectangle (14.7,5.7);
\node[anchor=west] at (.1,5.35) {(a)};
\node at (3.75,5.35) {\(k=2,\qquad I=\{3,4\}\)};
\node[anchor=west] at (7.85,5.35) {(b)};
\node at (11.15,5.35) {The two largest weights};
\node[font=\footnotesize] at (.8,4.55) {column \(j\)};
\node[font=\footnotesize] at (.8,4.0) {\(q_j\)};
\foreach \j/\q/\c in {0/2/2,1/3/2,2/0/0,3/1/1,4/2/1}{
  \node at ({1.8+.8*\j},4.55) {\(\j\)};
  \node at ({1.8+.8*\j},4.0) {\(\q\)};
  \node at ({1.8+.8*\j},1.55) {\(\c\)};
}
\node[font=\footnotesize] at (6.35,4.0) {demand};
\foreach \i/\y in {3/3.2,4/2.45}{
  \node[text=black] at (.75,\y) {\(i=\i\)};
  \node at (6.35,\y) {\(3\)};
  \foreach \j in {0,...,4}
    \draw[black!50] ({1.45+.8*\j},{\y-.32}) rectangle ++(.7,.64);
}
\foreach \j in {0,1,4}
  \fill[blue!70!black] ({1.8+.8*\j},3.2) circle (2.2pt);
\foreach \j in {0,1,3}
  \fill[blue!70!black] ({1.8+.8*\j},2.45) circle (2.2pt);
\foreach \x/\y in {4.2/3.2,5.0/2.45}{
  \fill[orange!12] (\x-.34,\y-.31) rectangle ++(.68,.62);
  \draw[very thick,orange!85!black] (\x-.13,\y-.13)--(\x+.13,\y+.13);
  \draw[very thick,orange!85!black] (\x-.13,\y+.13)--(\x+.13,\y-.13);
}
\node[anchor=west,font=\footnotesize] at (.1,1.55) {capacity};
\node at (3.6,.82) {\(6\le 2+2+0+1+1=6\)};
\begin{scope}[shift={(8.65,1.5)}]
\draw[-{Latex}] (-.45,0)--(4.2,0) node[right,font=\footnotesize] {\(i\)};
\draw[-{Latex}] (-.45,0)--(-.45,2.95);
\node[above,font=\footnotesize] at (-.45,2.95) {\(w_i^{(2)}\)};
\foreach \v in {1,2,3,4}{
  \draw (-.51,{.6*\v})--(-.39,{.6*\v});
  \node[left,font=\footnotesize] at (-.52,{.6*\v}) {\(\v\)};
}
\foreach \j/\v in {0/1,1/2,2/1,3/3,4/4}{
  \ifnum\j<3
    \fill[blue!55] ({.85*\j-.24},0) rectangle ({.85*\j+.24},{.6*\v});
  \else
    \fill[orange!70] ({.85*\j-.24},0) rectangle ({.85*\j+.24},{.6*\v});
  \fi
  \node[above,font=\footnotesize] at ({.85*\j},{.6*\v+.04}) {\(\v\)};
  \node[below] at ({.85*\j},-.03) {\(\j\)};
}
\end{scope}
\node[text=black,font=\footnotesize] at (11.9,4.65) {\(3+4=7\)};
\node at (11.0,.82) {\(\sum_j\min(q_j,2)=7\)};
\node[font=\footnotesize] at (7.35,.2)
  {One unit of diagonal loss: \(\quad 6\le6\quad\Longleftrightarrow\quad7\le7\).};
\end{tikzpicture}
\caption{The cut with \(k=2\) and \(I=\{3,4\}\) for the matrix in
Fig.~\ref{fig:matrix-landmarks}. In (a), crosses mark forbidden diagonal
positions after reserving the diagonal entries. Column capacities are
\(\min(q_j,2-\mathbf1_{j\in I})\), giving \((2,2,0,1,1)\) for total
demand six. In (b), weights \((1,2,1,3,4)\) have two largest values
summing to seven, equal to \(\sum_j\min(q_j,2)\). Moving the one-unit
diagonal loss to the left converts the same inequality from \(6\le6\)
to \(7\le7\). Every other cut size must also be checked.}
\label{fig:finite-cut}
\end{figure}

\FloatBarrier
\Needspace{10\baselineskip}
\begin{proposition}\label{short:prop:finite}
For every integer \(3\le n<10\,000\), the graph \(S_3(K_n)\)
has an edge multiset resolving set of size at most \(n(n-1)/2\).
\end{proposition}
\begin{proof}[Proof by exact finite certificates]
The accompanying data files\footnote{\raggedright CSV files and reading instructions: \url{https://github.com/tashimir/subdivided-complete-edge-multiset-data}.} cover each integer in this range once.
For \(3\le n\le29\), \texttt{small\_matrices.csv} gives all entries
of one binary matrix of each order. Its fields \(n\) and \texttt{row}
identify a row, and fields \texttt{c0},\ldots,\texttt{c28} contain its
entries followed by empty padding. Algorithm~\ref{alg:matrix} decodes the ones
using~\eqref{short:eq:matrix_encoding} and verifies the resolving
property from graph distances. All 27 matrices satisfy the size bound
and have distinct histograms for their \(12\,177\) graph edges in total.

For \(30\le n\le9999\), the file \texttt{degree\_certificates.csv}
contains one record \((n,p,d,X,Y)\) for each order.
Algorithm~\ref{alg:degrees} reconstructs the column sums and diagonal,
then checks every inequality in~\eqref{short:eq:finite_cuts}.
These checks use integer arithmetic. They passed for all 9970 records,
including all \(49\,994\,565\) inequalities indexed by \((n,k)\).
The diagonal-bit identity gives
\(2Q_i-\alpha_i\equiv f(i)+d\pmod p\).
Lemma~\ref{short:lem:finite_cuts} therefore realizes each record, and
Proposition~\ref{short:prop:separation} proves that its matrix encodes a
resolving set of size \(n(n-1)/2\).
Table~\ref{short:tab:coverage} records the coverage.
\end{proof}

\begin{table}[htb]
\centering
\caption{Complete coverage of the length-three case. The finite rows
contain exact certificates for every integer in the indicated interval.}
\label{short:tab:coverage}
\begin{tabular}{@{}lll@{}}
\toprule
Orders & Certificate or construction & Number of orders\\
\midrule
\(3\le n\le29\) & Explicit matrices; graph distances & 27\\
\(30\le n\le9999\) & Margins and all integer cut inequalities & 9970\\
\(n\ge10\,000\) & Corollary~\ref{short:cor:threshold} and Proposition~\ref{short:prop:separation} & All remaining orders\\
\bottomrule
\end{tabular}
\end{table}

Proposition~\ref{short:prop:finite} and the analytic construction prove the
upper bound in Theorem~\ref{short:thm:three} for every \(n\ge3\).
Corollary~\ref{cor:three-lower} supplies its lower bound for \(n\ge10\),
completing the theorem.

The record \((30,37,6,1,6)\) provides a worked reconstruction
(Fig.~\ref{fig:balance-example}). Its low total is \(303\), its deficit
is \(132\), and lifting one entry with odd residue and six with even
residue adds exactly
\(18+6\cdot19=132\). These are finite certificate parameters;
their validity follows from the cuts, independently of the sufficient
analytic hypotheses of Proposition~\ref{short:prop:quadratic_matrix}.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
pair/.style={draw,rounded corners=1pt,minimum width=1.25cm,minimum height=.62cm,inner sep=2pt}]
\path[use as bounding box] (0,0) rectangle (14.7,6.5);
\node at (7.35,6.15) {\(n=30,\quad p=37,\quad d=6,\quad m=18,\quad N=435\)};
\node[font=\footnotesize] at (7.35,5.62)
  {Pairs \((L_i,i)\), ordered first by \(L_i\), then by \(i\)};
\node[anchor=west,align=left] at (.2,4.8) {Odd residues\\\(X=1\)};
\foreach \t/\l/\i in {0/5/11,1/5/23,2/6/2,3/7/8,4/7/26,5/8/3,6/12/9}{
  \ifnum\t=0
    \node[pair,fill=blue!16,draw=blue!70!black] at ({3.4+1.45*\t},4.8) {\((\l,\i)\)};
  \else
    \node[pair,draw=black!45] at ({3.4+1.45*\t},4.8) {\((\l,\i)\)};
  \fi
}
\node at (13.8,4.8) {\(\cdots\)};
\node[text=black,font=\footnotesize] at (9.0,4.15)
  {Selected: \(Q_{11}=5+18=23,\quad \alpha_{11}=0\)};
\node[anchor=west,align=left] at (.2,3.5) {Even residues\\\(Y=6\)};
\foreach \t/\l/\i in {0/2/7,1/2/27,2/4/1,3/5/16,4/5/18,5/7/14,6/7/20}{
  \ifnum\t<6
    \node[pair,fill=orange!18,draw=orange!85!black] at ({3.4+1.45*\t},3.5) {\((\l,\i)\)};
  \else
    \node[pair,draw=black!45] at ({3.4+1.45*\t},3.5) {\((\l,\i)\)};
  \fi
}
\node at (13.8,3.5) {\(\cdots\)};
\node[text=black,font=\footnotesize] at (8.95,2.83)
  {Selected \(Q_i\): \(21,21,23,24,24,26\); each final bit is \(1\)};
\node[draw,rounded corners=1pt,align=center,inner sep=7pt,font=\footnotesize] at (2.05,1.72)
  {Exclude index zero:\\\((L_0,0)=(3,0)\)\\\(Q_0=3,\quad \alpha_0=0\)};
\node[draw,rounded corners=1pt,inner sep=9pt] at (9.5,1.72)
  {\(\underbrace{303}_{\text{low total}}
  \quad+\quad\underbrace{1\cdot18}_{r_i\text{ odd}}
  \quad+\quad\underbrace{6\cdot19}_{r_i\text{ even}}
  =435=N\)};
\node[font=\footnotesize] at (7.35,.55)
  {The selected prefixes add exactly \(D=132\), using increments \(m\) and \(m+1\).};
\end{tikzpicture}
\caption{Exact balancing in the certificate \((n,p,d,X,Y)=(30,37,6,1,6)\).
Pairs \((L_i,i)\) are ordered lexicographically within each parity class
of the residues \(r_i\). Blue selects the first pair with odd \(r_i\);
orange selects the first six eligible pairs with even \(r_i\).
The following pairs make the tie-breaking rule visible.
Index zero is excluded from the even-residue class. The total rises from
\(303\) to \(303+18+6\cdot19=435=n(n-1)/2\).}
\label{fig:balance-example}
\end{figure}
\FloatBarrier

The two algorithms below check different mathematical objects.
Algorithm~\ref{alg:matrix} builds the graph from a small matrix and
compares the actual distance histograms. Algorithm~\ref{alg:degrees}
reconstructs the larger certificates and checks the necessary and
sufficient inequalities for a matrix to exist. The latter relies on
Proposition~\ref{short:prop:separation} for the resolving property.

The CSV conventions are specified in \texttt{data/README.txt}.
Read the fields by name and verify that every required order and matrix
row occurs exactly once before applying the algorithms.
In Algorithm~\ref{alg:matrix}, \textsc{BreadthFirstDistances}\((G,s)\)
returns the function \(v\mapsto d_G(s,v)\).

\begin{algorithm}[H]
\caption{Check a small matrix by graph distances}\label{alg:matrix}
\begin{algorithmic}[1]
\Require A binary matrix \(M\) of order \(n\), with \(3\le n\le29\).
\Ensure Accept exactly when its selected vertices resolve \(S_3(K_n)\)
using at most \(\binom n2\) landmarks.
\State Create originals \(v_0,\ldots,v_{n-1}\) in an empty graph \(G\).
\For{each pair \(0\le i<j<n\)}
 \State Create fresh vertices \(x_{ij},x_{ji}\).
 \State Add the path \(v_i-x_{ij}-x_{ji}-v_j\) to \(G\).
\EndFor
\State \(W\gets\{v_i:M_{ii}=1\}\cup\{x_{ij}:i\ne j,\ M_{ij}=1\}\).
\State \textbf{if} \(|W|>\binom n2\) \textbf{then return} Reject.
\State \((H_e(0),\ldots,H_e(5))\gets(0,0,0,0,0,0)\) for each edge \(e\).
\For{each \(s\in W\)}
 \State \(d\gets\Call{BreadthFirstDistances}{G,s}\).
 \For{each edge \(e=uv\) of \(G\)}
  \State \(t\gets\min(d(u),d(v))\).
  \State \(H_e(t)\gets H_e(t)+1\).
 \EndFor
\EndFor
\State Sort the six-entry vectors \((H_e)_{e\in E(G)}\) lexicographically.
\State \Return Accept if no consecutive vectors agree; otherwise Reject.
\end{algorithmic}
\end{algorithm}

The standard breadth-first search in Algorithm~\ref{alg:matrix}
returns the distance from \(s\) to every vertex. All edge-to-vertex
distances in \(S_3(K_n)\) are at most five, so six counters record a
complete histogram. Each landmark increments exactly one counter for
each edge. Consequently acceptance is equivalent to the definition of
an edge multiset resolving set. There are \(O(n^2)\) vertices, edges,
and possible landmarks; the algorithm takes \(O(n^4)\) operations and
\(O(n^2)\) storage. It checks distances independently of the algebraic
formulas used to find the matrices.

Algorithm~\ref{alg:degrees} uses the low values and parity bits from
\eqref{short:eq:low}. The initial parity bit is denoted by \(\sigma_i=\alpha_i^0\)
to distinguish it from the final diagonal entry \(\alpha_i\). Ordering by
\((L_i,i)\) makes every selection unambiguous. Primality may be checked
by trial division through \(\lfloor\sqrt p\rfloor\).

\begin{algorithm}[H]
\caption{Check a degree certificate}\label{alg:degrees}
\begin{algorithmic}[1]
\Require Integers \((n,p,d,X,Y)\), with \(30\le n\le9999\).
\Ensure Accept exactly when the reconstruction below satisfies
the prime, diagonal, total, and matrix-cut conditions.
\State \textbf{if} \(p\) is not prime or \(p<n+5\) \textbf{then return} Reject.
\State \textbf{if} \(d\notin\{0,\ldots,p-1\}\) or \(\min(X,Y)<0\) \textbf{then return} Reject.
\State \(m\gets(p-1)/2\); \(N\gets n(n-1)/2\).
\For{\(i=0,\ldots,n-1\)}
 \State \(r_i\gets(i(i+3)/2+d)\bmod p\).
 \State \(L_i\gets\lfloor(r_i+1)/2\rfloor\); \(\sigma_i\gets r_i\bmod2\); \(\epsilon_i\gets0\).
\EndFor
\State \(O\gets\{i:\sigma_i=1\}\), ordered by \((L_i,i)\).
\State \(E\gets\{i:\sigma_i=0,\ i\ne0\}\), ordered by \((L_i,i)\).
\State \textbf{if} \(X>|O|\) or \(Y>|E|\) \textbf{then return} Reject.
\State Set \(\epsilon_i\gets1\) at the first \(X\) indices of \(O\)
and the first \(Y\) indices of \(E\).
\For{\(i=0,\ldots,n-1\)}
 \State \(Q_i\gets L_i+\epsilon_i(m+1-\sigma_i)\).
 \State \(\alpha_i\gets\sigma_i+\epsilon_i(1-2\sigma_i)\); \(q_i\gets Q_i-\alpha_i\).
\EndFor
\State \textbf{if} \(\alpha_0\ne0\), or \(\sum_iQ_i\ne N\), or some \(q_i\notin\{0,\ldots,n-1\}\) \textbf{then return} Reject.
\For{\(k=1,\ldots,n\)}
 \State Form \(w_i\gets i-\alpha_i+\ind_{\{q_i\ge k\}}\) for all \(i\).
 \State Sort these weights as \(w_{(1)}\ge\cdots\ge w_{(n)}\).
 \State \textbf{if} \(\sum_{j=1}^k w_{(j)}>\sum_i\min(q_i,k)\) \textbf{then return} Reject.
\EndFor
\State \Return Accept.
\end{algorithmic}
\end{algorithm}

Every reconstructed pair satisfies
\(2Q_i-\alpha_i=r_i+p\epsilon_i\), so it has the target label
value modulo \(p\). The last loop checks all the inequalities of
Lemma~\ref{short:lem:finite_cuts}; acceptance therefore proves matrix
realizability, and Proposition~\ref{short:prop:separation} proves the
resolving property. No approximate arithmetic is used.
The displayed cut verification takes \(O(n^2\log n)\) arithmetic
operations and \(O(n)\) storage per record.

\FloatBarrier
\section{Finite existence and restrictions on the selection}\label{sec:quantitative}
The fixed-length theorem leaves two quantitative questions: which
finite orders admit a resolving set, and what is lost by restricting
the available landmark positions? We collect the existence ranges
first, then combine the constructions and counting bounds developed
below to compare constrained selections. We again allow all integers
\(n\ge3\) and \(L\ge2\), with the conventions of
Section~\ref{sec:geometry}.

\subsection{Existence at finite orders}
To locate finite orders where a resolving set exists, we combine the
known cycle case with explicit thresholds from the constructions.
For \(n=3\), we have \(S_L(K_3)=C_{3L}\), where \(C_m\) is the cycle
on \(m\) vertices. Since \(\edimm(C_m)=3\) for \(m\ge7\)
\cite[Theorem 12]{ikhlaq}, every \(L\ge3\) works at \(n=3\);
the remaining bounds concern larger orders.

\begin{corollary}\label{cor:length-four}
For every \(n\ge210\),
\[
 \edimm(S_4(K_n))<18n\lceil\sqrt n\rceil.
\]
\end{corollary}
\begin{proof}
Apply Corollary~\ref{prop:even} with \(k=2\).
For \(210\le n\le225\), its condition is \(n\ge14\cdot15\).
For \(n\ge226\), put \(Q=\lceil\sqrt n\rceil\ge16\). Then
\(n\ge(Q-1)^2+1\ge14Q\), because \(Q^2-16Q+2\ge0\).
\end{proof}

\begin{theorem}\label{thm:uniform}
For every \(n\ge222\) and every \(L\ge5\), there is a resolving set
using only internal landmarks of depths one and two, of size less than
\[
 24n^{3/2}+18n.
\]
\end{theorem}
The proof is given in Appendix~\ref{app:uniform}, starting with
four-coordinate Sidon labels (Lemma~\ref{uniform:lem:sidon}) and
showing that balancing preserves their distinct pair sums
(Lemma~\ref{uniform:lem:robust}). Proposition~\ref{uniform:prop:decode}
then recovers each edge from its histogram; the recovery cases are
collected in Table~\ref{uniform:tab:decoding}.
Both the constant and the order threshold are independent of \(L\).
The finite prime intervals needed for the threshold \(222\) appear
in Table~\ref{uniform:tab:primes}.

For smaller orders at long lengths,
Proposition~\ref{prop:long-path-probability} gives a resolving set
using at most half of all vertices when \(n\ge9\) and \(L\ge12\).
Its proof bounds the probability of equal histograms through
a forest of distance levels (Lemma~\ref{lem:distance-forest}).
Fig.~\ref{fig:distance-forest} in Appendix~\ref{app:refinements}
shows how this forest separates the constraints on a random selection.
Fig.~\ref{fig:existence-ranges} collects these bounds with thresholds
uniform over the indicated lengths. The length-dependent conditions in
Corollary~\ref{prop:even} and Proposition~\ref{prop:odd} cover additional
pairs \((n,L)\).

\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
  every node/.style={text=black},
  constructive/.style={draw=blue!65!black,line width=1.2pt,-{Latex[length=2.0mm,width=1.45mm]}},
  probabilistic/.style={draw=orange!80!black,line width=1.2pt,-{Latex[length=2.0mm,width=1.45mm]}}]

\node[anchor=west] at (0,5.30) {length $L$};
\node at (6.10,5.30) {original vertices $n$};
\node[anchor=west] at (9.70,5.30) {construction};
\draw[->,black!65] (2.85,4.88)--(9.28,4.88);
\foreach \x/\lab in {3.05/3,4.80/9,6.55/210,8.30/222}{
  \draw[black!65] (\x,4.80)--(\x,4.96);
  \node[below=3pt] at (\x,4.80) {$\lab$};
}

\node[anchor=west] at (0,4.02) {$L=3$};
\draw[constructive] (3.05,4.02)--(9.28,4.02);
\fill[blue!65!black] (3.05,4.02) circle(2.0pt);
\node[anchor=west,align=left] at (9.70,4.02)
  {Quadratic matrix\\and certificates};

\node[anchor=west] at (0,3.03) {$L=4$};
\fill[black] (3.05,3.03) circle(2.0pt);
\draw[constructive] (6.55,3.03)--(9.28,3.03);
\fill[blue!65!black] (6.55,3.03) circle(2.0pt);
\node[anchor=west] at (9.70,3.03) {Symmetric profiles};

\node[anchor=west] at (0,2.04) {$5\le L\le11$};
\fill[black] (3.05,2.04) circle(2.0pt);
\draw[constructive] (8.30,2.04)--(9.28,2.04);
\fill[blue!65!black] (8.30,2.04) circle(2.0pt);
\node[anchor=west] at (9.70,2.04) {Four positions};

\node[anchor=west] at (0,.74) {$L\ge12$};
\draw[black!55] (2.50,1.25)--(2.38,1.25)--(2.38,.23)--(2.50,.23);
\fill[black] (3.05,.74) circle(2.0pt);
\draw[probabilistic] (4.80,1.10)--(9.28,1.10);
\fill[orange!80!black] (4.80,1.10) circle(2.0pt);
\node[anchor=west] at (9.70,1.10) {Probabilistic construction};
\draw[constructive] (8.30,.38)--(9.28,.38);
\fill[blue!65!black] (8.30,.38) circle(2.0pt);
\node[anchor=west] at (9.70,.38) {Four positions};

\node[anchor=west,font=\footnotesize] at (0,-.43)
  {Black dots at $n=3$: cycles. Arrows include every larger order.};
\node[anchor=west,font=\footnotesize] at (0,-.89)
  {Horizontal scale is categorical. Unmarked ranges receive no assertion here.};
\end{tikzpicture}
\caption{Uniform existence ranges. Each line starts at an included
order and continues to the right. The points at \(n=3\) use the known
cycle case. In the bottom row, the two constructions overlap for
\(n\ge222\). The scale groups orders by the four displayed thresholds.
Unmarked intervals receive no assertion from this summary;
length-dependent conditions can cover further pairs.
At length two no resolving set exists for \(n\ge3\).}
\label{fig:existence-ranges}
\end{figure}

\subsection{The cost of restricting the selection}
The uniform construction uses only the first two depths, whatever the
path length. For fixed \(L\ge5\), comparing it with the restricted-depth
count in Section~\ref{supp:exact} shows the cost of this choice:
the minimum keeps exponent \(3/2\), even when further depths permit
a smaller exponent.

\begin{corollary}\label{cor:depth-two}
For each fixed \(L\ge5\), the minimum size among resolving sets whose
internal landmarks have depth at most two is \(\Theta(n^{3/2})\).
For \(n>33\), at least \(F_{32,2}(n)\) internal landmarks are needed,
where \(F_{Q,d}\) is the minimum total cost of integer vectors defined
in Section~\ref{supp:exact}.
\end{corollary}
\begin{proof}
In Theorem~\ref{thm:active-depths}, set \(s=2\), so \(Q_s=32\).
It gives the finite lower bound \(F_{32,2}(n)\) for \(n>33\), whose
order is \(n^{3/2}\) by~\eqref{eq:lattice-asymptotic} with \(d=2\).
Theorem~\ref{thm:uniform} gives the matching upper order.
\end{proof}

For comparison, Corollary~\ref{cor:symmetric-odd} gives
\(\Theta_k(n^{1+2/k})\) for symmetric profiles at length \(2k+1\),
when \(k\ge3\). Its lower bound already follows by distinguishing
only the central edges, as Proposition~\ref{prop:central-lower} shows.
The unrestricted order is
\(\Theta_k(n^{1+1/k})\). Thus using further depths helps, and allowing
opposite profiles to differ is also essential to attain the sharp odd
exponent.

The comparison with named distances follows from Theorem~\ref{thm:main}:
Proposition~\ref{prop:ordered} bounds \(\edim(S_L(K_n))\) between two
linear functions of \(n\), so, for every fixed \(L\ge3\),
\begin{equation}\label{eq:ratio}
 \frac{\edimm(S_L(K_n))}{\edim(S_L(K_n))}
 =\Theta_L\!\left(n^{1/\lfloor L/2\rfloor}\right).
\end{equation}
This is the factor required to replace named reports by a multiset.

The growth exponents leave the optimal leading constants open.
Proposition~\ref{prop:refined-three} improves the lower constant at length
three to \(c_*=0.080208390067\ldots\), giving
\[
 \edimm(S_3(K_n))\ge c_*n^2-O(n).
\]
The upper constant supplied by Theorem~\ref{short:thm:three} is \(1/2\).
Proposition~\ref{prop:biased-selection} also gives bounds using
sparse independent selections, for \(L\ge14\) and the explicit order
threshold stated there. These bounds complement the fixed-length
theorem when the length grows with \(n\).

\FloatBarrier
\section{Conclusion and further questions}\label{sec:conclusion}
We have determined the asymptotic number of landmarks needed to
identify edges of subdivided complete graphs from unnamed distance
reports. For each fixed \(L\ge3\), this number has order
\(n^{1+1/\lfloor L/2\rfloor}\), whereas named reports require only
\(\Theta(n)\) landmarks. The two shortest lengths are also settled
for every \(n\ge3\): no selection resolves \(S_2(K_n)\), while
\(S_3(K_n)\) has a resolving set of size at most \(\binom n2\).
These results extend the earlier finite computations to sharp
asymptotic bounds and identify a change in existence between
lengths two and three.

The proofs explain this behavior through the information retained
by endpoint counts. Counting the possible vectors gives the lower
bound, while realizing suitable labels as degrees or matrix margins
gives the matching constructions. At odd lengths, Sidon labels
identify endpoint pairs, and the projected kernels describe the
changes that a noncentral edge can hide. The quantitative results
also show that the freedom in these profiles matters: for fixed
\(L\ge5\), using only the first two depths has cost
\(\Theta(n^{3/2})\), and symmetric profiles at length \(2k+1\),
with fixed \(k\ge3\), have cost \(\Theta_k(n^{1+2/k})\).
The constructions uniform in \(L\) and the probabilistic bounds
complement this picture with explicit finite existence ranges.

Two questions follow naturally. At length three, does
\(\edimm(S_3(K_n))/n^2\) converge, and what is its limiting value
if it does? The current bounds place such a value between
\(c_*=0.080208390067\ldots\) and \(1/2\), leaving room for sharper
counting and more economical matrix constructions. A second question
is to classify the finite pairs \((n,L)\), with \(L\ge4\), that
admit a resolving set. The criteria for realizing endpoint profiles
and the exact certificate methods provide concrete ways to
investigate the orders below the sufficient thresholds obtained here.

\medskip
\noindent\textbf{AI-use disclosure.}
The author directed the research and made substantive use of OpenAI's ChatGPT and Codex as artificial intelligence (AI) tools for literature retrieval, mathematical exploration, code development, symbolic and numerical checks, and manuscript preparation. The author critically assessed this assistance and determined what to incorporate into the work. To refine the English, grammar, and presentation of results, proofs, and figures, the author made revisions directly or specified changes for the tools to implement, critically assessing successive versions as the exposition developed. AI tools also assisted in checking and maintaining the manuscript's internal consistency. The author checked all results and takes full responsibility for the mathematical content and the final manuscript.

\appendix
\section{Effective realization of the quadratic margins}\label{app:three}

We prove Proposition~\ref{short:prop:quadratic_matrix}. Throughout this
appendix, \(p=2m+1\), \(n=p-g\), and \(N=n(n-1)/2\).
The quadratic character \(\chi\) and its interval bound \(C_\chi\)
are as defined in Section~\ref{sec:three-balance}, with
\(H=C_\chi+g+2\le m/12\).
Each value of the quadratic modulo \(p\) offers two column sums. We must choose between
them so that their total matches the row sums and the chosen
diagonal still fits. Equal totals alone do not guarantee such a matrix.
We first quantify the room required for the diagonal, then show that
lifting the smallest columns leaves enough room in every cut.

\subsection{Room for the chosen diagonal}
We need enough spare capacity in each matrix cut to accommodate the
chosen diagonal. For each integer \(0\le k\le n\), define the margin gap
\begin{equation}\label{short:eq:galegap}
 G_k=\sum_{i=0}^{n-1}\min(Q_i,k)-\frac{k(2n-k-1)}2.
\end{equation}
The subtracted term is the sum of the largest \(k\) desired row sums;
the next lemma shows how a lower bound on this gap absorbs the
diagonal corrections.

\begin{lemma}\label{short:lem:diagonal}
Suppose the integers \(Q_i\) satisfy \(\sum_iQ_i=N\) and \(1\le Q_i\le n-2\).
Let \(\alpha_i\in\{0,1\}\) with \(\alpha_0=0\). If
\[
 G_k\ge n\qquad\text{whenever }\min_iQ_i\le k\le\max_iQ_i,
\]
then a binary matrix with row sums \(i\), column sums \(Q_i\),
and diagonal \(\alpha_i\) exists.
\end{lemma}
\begin{proof}
Reserve the diagonal ones, subtract \(\alpha_i\) from row and column \(i\),
and forbid all diagonal positions in the remaining matrix.
The residual demands are nonnegative and have the same total.
The integral-flow criterion for matrices with a forbidden diagonal
\cite[p.~832, equation~(2)]{fulkerson}, applied with rows and columns
interchanged, requires the following inequality for every
\(I\subseteq\{0,\ldots,n-1\}\):
\[
 \sum_{i\in I}(i-\alpha_i)
 \le \sum_j\min(Q_j-\alpha_j,k-\ind_{\{j\in I\}})
 \qquad (k=|I|).
\]
Moving the diagonal corrections to the left gives the equivalent condition
\begin{equation}\label{short:eq:diagonalcut}
 \sum_{i\in I}i
 +\#\{i\in I:\alpha_i=0,\ Q_i\ge k\}
 +\#\{i\notin I:\alpha_i=1,\ Q_i\le k\}
 \le\sum_i\min(Q_i,k).
\end{equation}
For \(k\) in the stated range the two counts sum to at most \(n\),
so the hypothesis verifies the cut.

If \(k<\min_iQ_i\), the second count vanishes and the first is at most \(k\).
Here \(G_k=k(k+1)/2\ge k\), so the cut also holds.
If \(k>\max_iQ_i\), the first count vanishes and the right side is \(N\).
The cut follows from
\(\sum_{i\notin I}\alpha_i\le\sum_{i\notin I}i\), since \(\alpha_0=0\) and
\(\alpha_i\le1\le i\) for \(i\ge1\).
The empty set satisfies the criterion as well. Integral flow gives the
required residual matrix, and restoring the diagonal completes the proof.
\end{proof}

\subsection{Two representatives and one-sided counts}
The balancing step will lift the smallest low representatives from
\eqref{short:eq:low}--\eqref{short:eq:lift}, so we need bounds on how
many are available in each parity class. Completing the square
expresses their multiplicities through the quadratic character,
whose interval bounds will control the cumulative counts. For counting purposes,
extend \(f(i)=i(i+3)/2\), \(r_i(d)=(f(i)+d)\bmod p\), and
\(L_i(d)=\lceil r_i(d)/2\rceil\) to \(0\le i<p\); the construction
retains only \(0\le i<n\). We omit \(d\) when the shift is fixed.
Over all \(p\) indices, the multiplicity of a residue
\(r\in\{0,\ldots,p-1\}\) is
\(1+\chi(8r+9-8d)\), by completing the square. Each multiplicity is at most two.
Let \(g_{\rm e}\) and \(g_{\rm o}\) count the even and odd output residues
among the removed indices \(n,\ldots,p-1\), so
\(g_{\rm e}+g_{\rm o}=g\).
Let \(C_{\rm e}(t)\) and \(C_{\rm o}(t)\) count retained low values at most
\(t\) in each parity class. For \(0\le t\le m\),
\begin{align}
 \lfloor t\rfloor+1-C_\chi-g_{\rm e}
 &\le C_{\rm e}(t)\le\lfloor t\rfloor+1+C_\chi,\notag\\
 \lfloor t\rfloor-C_\chi-g_{\rm o}
 &\le C_{\rm o}(t)\le\lfloor t\rfloor+C_\chi.
 \label{short:eq:counts}
\end{align}
Indeed, the even residues \(r=2\ell\) produce
\(\chi(16\ell+9-8d)\), and the odd residues \(r=2\ell-1\) produce
\(\chi(16\ell+1-8d)\). Since \(16\) is a square, each sum is a translated
character sum on an interval. Deleting inputs can only decrease a count.

The sum of all low values has a useful additional estimate.
For integer \(0\le t<m\), the full count with \(L_i\le t\) is
\(2t+1+E_t\), where
\[
 E_t=\sum_{r=0}^{2t}\chi(8r+9-8d),\qquad |E_t|\le C_\chi.
\]
Factoring the nonzero coefficient \(8\) reduces this to another interval sum.
Consequently,
\[
 S_{\rm full}:=\sum_{i=0}^{p-1}L_i
 =mp-\sum_{t=0}^{m-1}(2t+1+E_t),\qquad
 |S_{\rm full}-m(m+1)|\le mC_\chi.
\]
Put \(S(d)=\sum_{i=0}^{n-1}L_i(d)\), \(D(d)=N-S(d)\), and
\(\delta_0=g(g-1)/(2m)\). Write \(S,D\) when the shift is fixed.
The deleted low values have sum between zero and \(mg\). Expanding
\(N=(2m+1-g)(2m-g)/2\) therefore gives
\begin{equation}\label{short:eq:deficit}
 m-2g+\delta_0-C_\chi\le D/m\le m-g+\delta_0+C_\chi.
\end{equation}

\subsection{Balancing the total exactly}
The remaining deficit must be a sum of the two available increments,
\(m\) and \(m+1\). We vary the even shift \(d\) until \(D(d)\) modulo
\(m\) enters an interval that gives admissible numbers of lifts,
using a walk with bounded increments to guarantee such a shift.

For \(t\in\{0,\ldots,p-1\}\), let
\(c_t(d)=|\{i:0\le i<n,\ r_i(d)=t\}|\le2\).
Increasing \(d\) by two raises each low value by one, except that
residues \(p-2\) and \(p-1\) wrap to zero and one.
It follows that
\[
 S(d+2)-S(d)=n-(m+1)c_{p-2}(d)-mc_{p-1}(d),
\]
and hence
\begin{equation}\label{short:eq:walk}
 D(d+2)-D(d)\equiv g-1+c_{p-2}(d)\pmod m.
\end{equation}
The consecutive even shifts in \([m/2,3m/2]\) have
\(J=\lfloor3m/4\rfloor-\lceil m/4\rceil\ge m/2-2\) steps.
Lift the residues \(D(d)\bmod m\) to an increasing walk whose increments
lie in \([g-1,g+1]\), as permitted by~\eqref{short:eq:walk}.
Its total increase is at least \(4J\ge2m-8>m\).
Also \(g+1<m/3\), by~\eqref{short:eq:effective_condition}.
The next translated left endpoint of \([m/3,2m/3]\) is at most \(m\)
away, and the first crossing overshoots it by less than \(m/3\).
Fig.~\ref{fig:residue-walk} shows why the crossing stays in the
target interval. Thus an even shift satisfies
\begin{equation}\label{short:eq:xy}
 Y=D(d)\bmod m\in[m/3,2m/3],\qquad
 K=\lfloor D(d)/m\rfloor,\qquad X=K-Y.
\end{equation}
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=6cm,y=1cm,font=\small,>=Latex]
\fill[blue!12] (.3333,-.13) rectangle (.6667,.4);
\fill[blue!12] (1.3333,-.13) rectangle (1.6667,.4);
\draw[->] (.15,0)--(2.05,0) node[right] {lifted residue\(/m\)};
\foreach \x/\lab in {.3333/{1/3},.6667/{2/3},1/1,1.3333/{4/3},1.6667/{5/3},2/2}
 {\draw (\x,-.06)--(\x,.06);\node[below] at (\x,-.12) {\(\lab\)};}
\foreach \x in {.72,.90,1.08,1.26,1.44,1.62,1.80}\fill[black!65] (\x,.65) circle(2pt);
\foreach \x/\y in {.72/.90,.90/1.08,1.08/1.26,1.26/1.44,1.44/1.62,1.62/1.80}
 \draw[->,blue!70!black] (\x,.65)--(\y,.65);
\fill[orange!85!black] (1.44,.65) circle(3.2pt);
\draw[dashed] (1.44,.58)--(1.44,.07);
\draw[decorate,decoration={brace,amplitude=4pt}] (.72,1.55)--(1.8,1.55)
 node[midway,above=5pt] {total increase greater than one period};
\draw[<->,orange!85!black] (1.26,1.02)--(1.44,1.02)
 node[midway,above=1pt,text=black] {step $<1/3$};
\draw[decorate,decoration={brace,mirror,amplitude=3pt}] (1.3333,-.67)--(1.6667,-.67)
 node[midway,below=4pt] {target width $1/3$};
\end{tikzpicture}
\caption{Why a suitable shift exists in~\eqref{short:eq:walk}. Divide the
lifted values of \(D(d)\bmod m\) by \(m\). Consecutive values advance
by less than \(1/3\), and the walk travels more than one period. It
therefore enters a translate of \([1/3,2/3]\). The orange point marks
the first crossing in a schematic walk; the plotted values illustrate
the interval argument rather than a particular degree certificate.}
\label{fig:residue-walk}
\end{figure}
\FloatBarrier

In particular,
\begin{equation}\label{short:eq:exactbalance}
 D=mX+(m+1)Y
\end{equation}
holds exactly. Since \(g<m\), one has \(\delta_0\le g\).
Equation~\eqref{short:eq:deficit} gives
\begin{equation}\label{short:eq:k_bounds}
 m-2g+\delta_0-C_\chi-1\le K\le m-g+\delta_0+C_\chi.
\end{equation}
Hence \(0<X\le2m/3+C_\chi\).
The odd class has at least \(m-C_\chi-g\) indices by~\eqref{short:eq:counts},
which exceeds this upper bound for \(X\).
The even class after excluding index zero has at least \(m-C_\chi-g>2m/3\)
indices. These inequalities follow from \(C_\chi+g+2\le m/12\).

Choose the \(X\) smallest low values among indices with odd \(r_i\),
and the \(Y\) smallest among indices with even \(r_i\) and index different
from zero. Ties may be resolved arbitrarily.
Set \(\epsilon_i=1\) at these indices and \(0\) elsewhere, and define
\begin{equation}\label{short:eq:finaldegrees}
 Q_i=L_i+\epsilon_i(m+1-\alpha_i^0),\qquad
 \alpha_i=\begin{cases}\alpha_i^0,&\epsilon_i=0,\\1-\alpha_i^0,&\epsilon_i=1.\end{cases}
\end{equation}
Then \(2Q_i-\alpha_i=r_i+p\epsilon_i\), and~\eqref{short:eq:exactbalance} gives
\(\sum_iQ_i=N\).
Moreover, \(r_0=d\) is even, so
\begin{equation}\label{short:eq:zeroindex}
 \alpha_0=0,\qquad Q_0=d/2\in[m/4,3m/4].
\end{equation}
This exclusion respects the zero row sum at index zero.

\subsection{Bounds for the column tails}
The selection concentrates the columns. In the ideal case of uniform
low values and \(X=m-Y\), its two classes occupy the intervals
\([Y,Y+m]\) and \([m-Y,2m-Y]\), shown in
Fig.~\ref{short:fig:distribution}. We bound the finite errors through
the two tails to verify that this concentration leaves enough room
for the chosen diagonal. For a real number \(x\), write
\(x_+=\max\{x,0\}\) for its \emph{positive part}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[x=2.6cm,y=1.05cm]
\node[anchor=west] at (-.05,3.45) {(a) Ideal densities, $Y/m=1/3$};
\fill[blue!12] (1/3,0)--(1/3,1)--(2/3,1)--(2/3,2)
 --(4/3,2)--(4/3,1)--(5/3,1)--(5/3,0)--cycle;
\draw[blue!70!black,thick] (1/3,0)--(1/3,1)--(2/3,1)--(2/3,2)
 --(4/3,2)--(4/3,1)--(5/3,1)--(5/3,0);
\draw[dashed,thick] (0,1)--(2,1);
\draw[->] (0,0)--(2.17,0) node[right] {degree$/m$};
\draw[->] (0,0)--(0,2.45) node[above] {density};
\foreach \x/\lab in {0/0,.33333/{1/3},.66667/{2/3},1/1,1.33333/{4/3},1.66667/{5/3},2/2}
 {\node[below,font=\footnotesize] at (\x,-.05) {$\lab$};}
\node[left] at (0,1) {1};\node[left] at (0,2) {2};
\node[blue!70!black] at (1,2.28) {columns};
\node at (1.9,1.32) {rows};
\end{scope}
\begin{scope}[shift={(8.05,0)},x=3.7cm,y=2.2cm]
\node[anchor=west] at (-.05,1.6466) {(b) The room in the cut at $k=m$};
\fill[blue!15] (0,0)--(1,1)--(2/3,1/3)--(1/3,0)--cycle;
\draw[dashed,thick] (0,0)--(1,1);
\draw[blue!70!black,thick] (0,0)--(1/3,0)--(2/3,1/3)--(1,1);
\draw[->] (0,0)--(1.18,0) node[right] {$x$};
\draw[->] (0,0)--(0,1.18) node[above] {cumulative mass};
\foreach \x/\lab in {0/0,.33333/{1/3},.66667/{2/3},1/1}
 {\node[below,font=\footnotesize] at (\x,-.025) {$\lab$};}
\node[left] at (0,1) {1};
\node[font=\footnotesize] at (.52,.35) {$2/9$};
\end{scope}
\node[align=center] at (6.2,-1.1)
 {$\text{ideal gap}/m^2=\displaystyle\int_0^1
  \bigl(x-(x-\tfrac13)_+-(x-\tfrac23)_+\bigr)\,dx=2/9$};
\end{tikzpicture}
\caption{How concentration of the columns creates room for the chosen
diagonal. In (a), the ideal column measure is the sum of uniform densities
on \([1/3,4/3]\) and \([2/3,5/3]\); the dashed row measure is uniform
on \([0,2]\). The horizontal coordinate is a row or column sum divided
by \(m\); both measures have mass two and mean one. In (b), their
cumulative masses up to the normalized value \(x\le1\) enclose an area
of \(2/9\). Multiplying this
area by \(m^2\) gives the ideal gap at the cut \(k=m\).
The finite construction requires the error estimates below to retain
enough of this gap.}
\label{short:fig:distribution}
\end{figure}
\FloatBarrier

Put
\begin{equation}\label{short:eq:abq}
 \ell_1=Y-2H,\qquad \ell_2=m-Y-2H,\qquad \rho=m/6.
\end{equation}
Both \(\ell_1\) and \(\ell_2\) are at least \(\rho\).
An unselected low value with odd \(r_i\) is at least \(X-C_\chi\), by the upper
bound in~\eqref{short:eq:counts}; an eligible unselected low value with even \(r_i\) is at least
\(Y-C_\chi-1\). Equations~\eqref{short:eq:k_bounds} and~\eqref{short:eq:abq} imply
\[
 X-C_\chi\ge m-Y-2g-2C_\chi-1\ge\ell_2,\qquad Y-C_\chi-1\ge\ell_1.
\]
The lifted columns are at least \(m+1\), and~\eqref{short:eq:zeroindex}
handles index zero. Thus \(Q_i\ge\rho\) for every \(i\).

Let \(\widetilde C_{\rm e}\) exclude index zero from \(C_{\rm e}\).
The lower bounds in~\eqref{short:eq:counts} imply, for \(0\le t\le m\),
\begin{equation}\label{short:eq:low_tail_counts}
 C_{\rm o}(t)\ge t-1-C_\chi-g_{\rm o},\qquad
 \widetilde C_{\rm e}(t)\ge t-1-C_\chi-g_{\rm e}.
\end{equation}
Therefore every lifted column with odd \(r_i\) is at most \(U_{\rm o}\),
and every lifted column with even \(r_i\) is at most \(U_{\rm e}\), where
\[
 U_{\rm o}=m+X+C_\chi+g_{\rm o}+1,\qquad
 U_{\rm e}=m+Y+C_\chi+g_{\rm e}+2.
\]
For example, the \(X\)-th low value in the odd-residue class is at most \(X+C_\chi+g_{\rm o}+1\)
by~\eqref{short:eq:low_tail_counts}; the same reasoning applies to the even class.
Using~\eqref{short:eq:k_bounds} gives
\begin{align}
 n-U_{\rm o}&\ge Y-\delta_0-2C_\chi-g_{\rm o}\ge\ell_1,\notag\\
 n-U_{\rm e}&=m-Y-g-C_\chi-g_{\rm e}-1\ge\ell_2.
 \label{short:eq:upper_columns}
\end{align}
Here \(\delta_0\le g\) and \(g_{\rm e},g_{\rm o}\le g\).
Unlifted columns are at most \(m<n-\rho\). We conclude that
\begin{equation}\label{short:eq:interior}
 \rho\le Q_i\le n-\rho\qquad(0\le i<n).
\end{equation}
Since \(m\ge150\), the columns are integers between one and \(n-2\).

For real \(t\), put \(C_Q(t)=\#\{i:Q_i\le t\}\).
For \(0\le t\le m\), lifted values do not contribute, and selection of
the smallest values gives
\[
 C_Q(t)=(C_{\rm o}(t)-X)_+
       +(\widetilde C_{\rm e}(t)-Y)_+
       +\ind_{\{Q_0\le t\}}.
\]
The preceding estimates yield
\begin{equation}\label{short:eq:lower_cdf}
 C_Q(t)\le(t-\ell_1)_++(t-\ell_2)_+
                 +\ind_{\{m/4\le t\}}.
\end{equation}

For \(k\ge m\), only lifted columns contribute to \(\sum_i(Q_i-k)_+\).
In a class where the smallest \(T\) low values were selected, the number
of selected values above a real threshold \(t\) is \((T-C(t))_+\).
Here \(C=C_{\rm o}\) for odd residues and
\(C=\widetilde C_{\rm e}\) for eligible even residues.
Integrating~\eqref{short:eq:low_tail_counts} therefore gives
\begin{equation}\label{short:eq:upper_tail}
 \sum_i(Q_i-k)_+
 \le\frac{(U_{\rm o}-k)_+^2}{2}
    +\frac{(U_{\rm e}-k)_+^2}{2}.
\end{equation}
For the even class at \(k=m\), the low-value integration starts at \(-1\).
On \([-1,0]\), its tail count is at most \(Y\), which is bounded by
\(Y+C_\chi+g_{\rm e}+1-t\). Thus~\eqref{short:eq:upper_tail} also holds at that
endpoint. Above \(m\), the low-value tail is zero, and extending the
positive-part bound only increases the integral.

\subsection{Uniform room in the matrix inequalities}
The tail estimates must now give \(G_k\ge n\) throughout the range
required by Lemma~\ref{short:lem:diagonal}. We use the lower and upper
tails through the respective identities
\begin{align}
 G_k&=\frac{k(k+1)}2-\int_0^k C_Q(t)\,dt,\notag\\
 G_k&=\frac{(n-k)(n-k-1)}2-\sum_i(Q_i-k)_+
 \label{short:eq:gap_identities}
\end{align}
from~\eqref{short:eq:galegap} and \(\sum_iQ_i=N\). These forms reduce
the small and large cuts to a common one-variable bound.
For real \(x\in[\rho,m]\), define
\begin{equation}\label{short:eq:cut_function}
 F(x)=\frac{x(x-1)}2
       -\frac{(x-\ell_1)_+^2}{2}-\frac{(x-\ell_2)_+^2}{2}.
\end{equation}
For \(k\le m\), integrating~\eqref{short:eq:lower_cdf} in the first identity
of~\eqref{short:eq:gap_identities} gives
\[
 G_k\ge F(k)+k-(k-m/4)_+\ge F(k).
\]
For \(k\ge m\), use~\eqref{short:eq:upper_columns} and~\eqref{short:eq:upper_tail}
in the second identity to obtain \(G_k\ge F(n-k)\).
When \(\min_iQ_i\le k\le\max_iQ_i\), the relevant argument is in
\([\rho,m]\), by~\eqref{short:eq:interior} and \(n-m=m+1-g<m\).

The minimum of \(F\) on this interval is attained at an endpoint.
Its derivative is initially \(x-1/2>0\), then
\(\min(\ell_1,\ell_2)-1/2>0\), and finally
\(\ell_1+\ell_2-x-1/2\). The last expression decreases, so it can produce
a maximum but cannot produce an interior minimum. At the endpoints,
\begin{align}
 F(\rho)&=m^2/72-m/12,\notag\\
 F(m)&=Y(m-Y)-2mH-4H^2-m/2
       \ge m^2/36-m/2.\label{short:eq:explicit_gaps}
\end{align}
The second estimate uses \(m/3\le Y\le2m/3\) and \(H\le m/12\).
Both expressions are at least \(2m\) when \(m\ge150\).
Thus \(G_k\ge2m\ge n\) for every cut in the occupied column range.
Lemma~\ref{short:lem:diagonal} realizes the margins and diagonal in
\eqref{short:eq:finaldegrees}, proving Proposition~\ref{short:prop:quadratic_matrix}.

\subsection{An explicit threshold}
To verify the hypotheses of Proposition~\ref{short:prop:quadratic_matrix}
for every \(n\ge10\,000\), we combine published bounds on prime gaps
and quadratic-character sums. Dusart~\cite[Theorem~1, p.~55]{dusart1999}
proves that for every \(x\ge3275\) there is a prime
\begin{equation}\label{short:eq:dusart}
 x<p\le x\left(1+\frac1{2\log^2x}\right).
\end{equation}
For the quadratic character modulo a prime \(p>2\),
Lapkova~\cite[Lemma~3A]{lapkova2018} bounds every interval sum.
Her two cases, \(\chi(-1)=1\) and \(\chi(-1)=-1\), have leading
constants \(2/\pi^2\) and \(1/(2\pi)\), respectively.
Both imply the common bound
\begin{equation}\label{short:eq:pv_explicit}
 C_\chi=(0.203\log p+0.947)\sqrt p+1.668.
\end{equation}
The constants for \(\chi(-1)=1\) are \(2/\pi^2,0.9467,1.668\);
those for \(\chi(-1)=-1\) are smaller. All logarithms are natural.

\begin{corollary}\label{short:cor:threshold}
For every integer \(n\ge10\,000\), a prime \(p\ge n+5\) and a binary
matrix satisfying~\eqref{short:eq:target} exist.
\end{corollary}
\begin{proof}
Apply~\eqref{short:eq:dusart} to \(x=n+4\), and put \(g=p-n\) and
\(m=(p-1)/2\). Since \(\log(n+4)>9\),
\[
 \frac gn\le\frac4{10\,000}+\frac{1.0004}{162}
 <0.006576,\qquad p<1.01n.
\]
The functions \(\log(1.01n)/\sqrt n\) and \(1/\sqrt n\) decrease for
\(n\ge10\,000\). Using \(\log10\,100<10\) and \(\sqrt{1.01}<1.01\)
in~\eqref{short:eq:pv_explicit},
\[
 \frac{C_\chi}{n}
 <\frac{1.01(2.03+0.947)}{100}+\frac{1.668}{10\,000}
 =0.0302345.
\]
Consequently
\[
 \frac{C_\chi+g+2}{n}<0.0302345+0.006576+0.0002
 =0.0370105<\frac1{24}.
\]
Since \(g\ge5\), one has \(m>n/2\), so \(C_\chi+g+2<m/12\).
Also \(m\ge150\). Proposition~\ref{short:prop:quadratic_matrix} applies.
\end{proof}

\section{Realizing endpoint profiles}\label{sec:realization}
The constructions in Sections~\ref{sec:symmetric} and~\ref{sec:odd}
use two standard sufficient conditions for realizing chosen landmark
counts. The first produces binary matrices for different endpoint
profiles; the second handles symmetric selections, including middle
vertices. We recall their short proofs and describe how each realization
yields an ordinary landmark set.

\begin{lemma}\label{lem:margins}
Let \(r_i,c_i\in\{0,\ldots,n-1\}\), for \(0\le i<n\), have common sum \(E\), and suppose \(r_i\le M_r\), \(c_i\le M_c\), with nonnegative integer bounds. If
\[
(M_r+1)M_c\le E,
\]
there is a binary \(n\times n\) matrix with zero diagonal, row sums \(r_i\), and column sums \(c_i\).
\end{lemma}
\begin{proof}
This sufficient condition is due to Burstein and Rubin~\cite{burstein}; we give the flow argument. If \(E=0\), use the zero matrix. Otherwise \(M_c>0\). The bipartite flow criterion with diagonal entries forbidden~\cite{fulkerson} requires, for each set \(I\) of \(s\) rows,
\[
\sum_{i\in I}r_i\le\sum_{j=0}^{n-1}\min\{c_j,s-\ind_{j\in I}\}.
\]
For \(1\le s\le M_c\), the right side is at least
\[
\sum_j\min(c_j,s)-s\ge\frac{sE}{M_c}-s\ge sM_r.
\]
For \(s\ge M_c+1\), it equals \(E\). For the empty row set, both sides are zero. All cuts therefore have sufficient capacity, and integral flow supplies the binary matrix.
\end{proof}

Given such a matrix for positions \(t,L-t\), where \(t\) is an integer with \(1\le t<L/2\), select \(x_{ij}(t)\) when its \((i,j)\)-entry is one. Equivalently, on support \(ij\) with \(i<j\), its two relevant entries select positions \(t\) and \(L-t\). The row sums become \(D_i(t)\), and the column sums become \(D_i(L-t)\).

\begin{lemma}\label{lem:graphical}
Let \(m,M\) be positive integers. Suppose positive integers
\(d_0,\ldots,d_{n-1}\) have even sum and satisfy
\[
m\le d_i\le M<n,\qquad 4nm\ge(M+m+1)^2.
\]
Then they are the degrees of a simple graph.
\end{lemma}
\begin{proof}
This is the sufficient condition of Zverovich and Zverovich~\cite[Theorem 6]{zverovich1992}, also recalled in~\cite[Theorem 2]{cloteaux}. Order the degrees nonincreasingly and use the Erd\H{o}s--Gallai inequalities. For \(s\le m\), their right side is \(s(n-1)\), which dominates the sum of the first \(s\) degrees. For \(s>m\), the right side minus that sum is at least
\[
s(s-1)+(n-s)m-sM
=s^2-(M+m+1)s+nm\ge0.
\]
The last inequality follows from the assumed discriminant bound. Thus all the inequalities hold.
\end{proof}

For a simple graph with degrees \(d_i\), selecting both positions \(t,L-t\) on each of its edges gives \(D_i(t)=D_i(L-t)=d_i\). If \(L=2k\), selecting just the middle vertex on each graph edge gives \(D_i(k)=d_i\). In that case the total number of middle landmarks is \(\frac12\sum_i d_i\).

\section{Exact lattice counts and restricted depths}\label{supp:exact}

To turn the profile count into a finite lower bound, we fill
integer-vector layers in increasing order of their coordinate sum.
For positive integers \(Q,d\) and a nonnegative integer \(N\), let
\(F_{Q,d}(N)\) be the minimum total coordinate sum of \(N\) vectors
in \(\mathbb Z_{\ge0}^d\), with each vector allowed at most \(Q\)
occurrences. This allowance accounts for endpoints with the same
vector that can still be distinguished by their local choices.
The minimization ignores the cost of those local selections;
in particular, \(F_{Q,d}(0)=0\).

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:cost}
Let \(\ell\) be the smallest nonnegative integer satisfying
\(Q\binom{\ell+d}{d}\ge N\). Then
\begin{equation}\label{eq:lattice}
 F_{Q,d}(N)
 =Qd\binom{\ell+d-1}{d+1}
  +\ell\left(N-Q\binom{\ell+d-1}{d}\right).
\end{equation}
For fixed \(Q,d\),
\begin{equation}\label{eq:lattice-asymptotic}
 F_{Q,d}(N)=
 \frac d{d+1}\left(\frac{d!}{Q}\right)^{1/d}
 N^{1+1/d}+O_{Q,d}(N).
\end{equation}
Here \(\binom uv=0\) for nonnegative integers \(u<v\).
\end{lemma}
\begin{proof}
There are \(\binom{r+d}{d}\) nonnegative integer vectors of coordinate
sum at most \(r\). This is the Ehrhart polynomial of the standard simplex~\cite{beck}. A minimum fills each layer below \(\ell\) with
\(Q\) copies of every vector, and then uses the required number of
vectors in layer \(\ell\). The completed layers cost
\[
 Q\sum_{r=0}^{\ell-1}r\binom{r+d-1}{d-1}
 =Qd\binom{\ell+d-1}{d+1}.
\]
This gives the exact formula. As \(N\) tends to infinity,
\[
 N=\frac{Q}{d!}\ell^d+O_{Q,d}(\ell^{d-1}),\qquad
 F_{Q,d}(N)=\frac{Qd}{(d+1)!}\ell^{d+1}
                 +O_{Q,d}(\ell^d).
\]
Eliminating \(\ell\) proves the asymptotic formula.
\end{proof}

\Needspace{12\baselineskip}
\begin{theorem}[The number of active depths]
\label{thm:active-depths}
Let \(s\) be an integer with \(1\le s\le\lfloor L/2\rfloor\), put \(Q_s=2^{2s+1}\), and suppose
\(n>Q_s+1\). If an edge multiset resolving set in \(S_L(K_n)\) has
all its internal landmarks at depth at most \(s\), then its number \(B\)
of internal landmarks satisfies
\[
 B\ge F_{Q_s,s}(n).
\]
Original vertices may also be selected. In particular, for fixed \(s\),
\[
 B\ge a_s n^{1+1/s}-O_s(n),\qquad
 a_s=\frac{s}{s+1}\left(\frac{s!}{2^{2s+1}}\right)^{1/s}.
\]
The lower bound is uniform over all integers \(L\ge2s\).
\end{theorem}
\begin{proof}
Fix an original vertex \(i\), and let \(e_{ij}\) be the edge adjacent
to \(i\) on support \(ij\). The far-endpoint columns of its histogram are
\[
 B_t(z)=
 \begin{cases}
 z^{L-1+t}-z^{L+t},&1\le t\le\lfloor L/2\rfloor,\\
 0,&\lfloor L/2\rfloor<t<L.
 \end{cases}
\]
Consequently its histogram has the form
\[
 H_{e_{ij}}(z)=C_i(z)+\alpha_j(z^{L-1}-z^L)
 +\sum_{t=1}^{\lfloor L/2\rfloor}
 D_j(t)(z^{L-1+t}-z^{L+t})+E_{e_{ij}}(z),
\]
where \(C_i\) is independent of \(j\), and the support correction
\(E_{e_{ij}}\) from~\eqref{eq:local-error} depends only on the
landmark bits on support \(ij\).

First suppose \(L>2s\). The only allowed internal positions are
\(1,\ldots,s,L-s,\ldots,L-1\). The second group lies above
\(\lfloor L/2\rfloor\), so assign to \(j\) the profile
\[
 p_j=(D_j(1),\ldots,D_j(s)).
\]
For fixed \(i,p_j\), the displayed histogram is determined by
\(\alpha_j\) and the \(2s\) bits on support \(ij\). There are at most
\(2^{2s+1}=Q_s\) possibilities.

If \(L=2s\), use instead
\[
 p_j=(D_j(1),\ldots,D_j(s-1),\lfloor D_j(s)/2\rfloor).
\]
The additional parity bit of \(D_j(s)\) recovers its unrounded value.
Together with \(\alpha_j\) and the \(2s-1\) support bits, this again
gives at most \(2^{2s+1}\) histograms.

No profile class can have more than \(Q_s\) members. For a proper class
with more than \(Q_s\) members, take \(i\) outside it and apply the preceding bound to
its targets. If the class contains all \(n\) original vertices, any
origin sees \(n-1>Q_s\) targets. Either case would give a collision.

For \(L>2s\), every internal landmark contributes once to
\(\sum_j\|p_j\|_1\), so this sum is \(B\). For \(L=2s\), every
nonmiddle landmark still contributes once, while a middle landmark
is counted at both endpoints before the division by two. Hence
\[
 \sum_j\|p_j\|_1
 =B-\frac12\bigl|\{j:D_j(s)\text{ is odd}\}\bigr|\le B.
\]
The multiplicity bound gives \(B\ge F_{Q_s,s}(n)\), and
Lemma~\ref{lem:cost} gives the asymptotic statement.
\end{proof}

\begin{corollary}\label{cor:exact-lower}
For \(L\ge2\), put \(k=\lfloor L/2\rfloor\).
If \(n>2^{2k+1}+1\), every resolving set in \(S_L(K_n)\) has at least
\(F_{2^{2k+1},k}(n)\) internal landmarks. For each fixed \(L\),
\[
 \operatorname{edim}_{\rm m}(S_L(K_n))
 \ge a_k n^{1+1/k}-O_k(n)
\]
whenever a resolving set exists. In particular \(a_2=1/6\).
\end{corollary}
\begin{proof}
Every internal vertex has depth at most \(k\), so
Theorem~\ref{thm:active-depths} applies with \(s=k\).
Its finite bound and asymptotic constant give the assertion; at
\(k=2\), the constant is \((2/3)(2/32)^{1/2}=1/6\).
\end{proof}

\section{Restrictions and constants in the label constructions}

The label constructions leave two quantitative questions at odd
lengths: the cost of symmetric profiles and the scale needed for
asymmetric ones. We answer the first by matching a Sidon construction
with a central-edge count, and improve the second by bounding the
correction terms more closely.

\subsection{Symmetric profiles at odd lengths}
To determine the cost of symmetric profiles at odd lengths, we match
a construction with the central-edge lower bound in
Proposition~\ref{prop:central-lower}. Integer Sidon labels keep the
endpoint sums distinct, and writing them in a suitable base turns
them into short coordinate vectors.

\begin{corollary}\label{cor:symmetric-odd}
Let \(L=2k+1\ge5\), suppose \(n>2\), choose a prime \(P\) with \(n\le P<2n\),
and put \(Q=\lceil(2P^2)^{1/k}\rceil\).
If \(n\ge14Q\), there is a resolving set with symmetric profiles and
size less than \(12knQ\).
For every fixed \(k\ge3\), the minimum size of a resolving set with
symmetric profiles in \(S_{2k+1}(K_n)\) is
\(\Theta_k(n^{1+2/k})\).
\end{corollary}
\begin{proof}
For \(i=0,\ldots,n-1\), take the integer labels
\[
 z_i=2Pi+(i^2\bmod P)\in[0,2P^2).
\]
These are the classical integer Sidon labels of Erd\H{o}s and Tur\'an~\cite{erdos}.
For completeness, an equality \(z_i+z_j=z_u+z_v\) first gives
\(i+j=u+v\) over the integers: the difference between two residue sums
has absolute value below \(2P\).
The residue sums then agree, so reduction modulo \(P\) gives
\(i^2+j^2=u^2+v^2\).
Since \(P\) is odd, the products agree as well.
The two unordered pairs are the roots of the same monic quadratic
over \(\mathbb F_P\), and the indices \(0,\ldots,n-1\) are distinct
modulo \(P\).

Write each \(z_i\) in base \(Q\), using \(k\) digits.
The resulting vectors belong to \(\{0,\ldots,Q-1\}^k\) because
\(Q^k\ge2P^2\). Equality of their vector pair sums would imply
equality of the corresponding integer pair sums. Hence they form a
Sidon set, and Proposition~\ref{prop:symmetric-codes} applies.

For fixed \(k\ge3\), Bertrand's postulate provides the stated prime,
and \(Q\le8^{1/k}n^{2/k}+1\).
Thus \(n\ge14Q\) eventually holds.
The symmetric central-edge bound with \(s=k\) in
Proposition~\ref{prop:central-lower} supplies the matching
lower order.
\end{proof}

\subsection{A smaller scale for odd-length labels}
The construction in Proposition~\ref{prop:odd} remains valid with the fixed scale
\(K=7\) if its correction terms are bounded independently of \(k\).
We obtain this improvement by checking the nonzero columns among the
last \(k\) positions of each incidence matrix; within each family,
their distance coordinates are all distinct.

\begin{lemma}\label{lem:odd-correction}
Let \(k\ge1\) and \(0\le r\le k\) be integers, and put \(L=2k+1\).
Use the integer coefficient matrices \(\mathcal A,\mathcal B_r\)
from~\eqref{eq:incidence-columns}, after removing \(z^a\),
with \(\delta=2r\).
For \(r=0\), put \(\mathcal B_0=\mathcal A\).
If vectors \(u,v\in\mathbb Z^{2k}\) vanish in coordinates \(1,\ldots,k\) and
satisfy \(\|u\|_\infty,\|v\|_\infty\le1\), where this norm is the
largest absolute coordinate, then
\[
 \|\mathcal A u+\mathcal B_r v\|_\infty\le2
 \qquad(0\le r\le k).
\]
\end{lemma}
\begin{proof}
In the last \(k\) coordinates the columns of \(\mathcal A\) are
\[
 \mathcal A_t=e_t-e_{2L-t},\qquad k+1\le t\le2k.
\]
All \(2k\) displayed endpoints are distinct: positive exponents lie in
\([k+1,2k]\), and negative ones lie in \([2k+2,3k+1]\).
Consequently \(\|\mathcal A u\|_\infty\le1\).

For \(r>0\), the only nonzero columns of \(\mathcal B_r\) among these
coordinates are
\[
 (\mathcal B_r)_t=e_{t+2r}-e_{2L-t},
 \qquad k+1\le t\le2k-r.
\]
Their positive exponents are distinct and at most \(2k+r\).
Their negative exponents are distinct and at least \(2k+r+2\).
Thus all endpoints within this restricted family are again distinct,
and \(\|\mathcal B_r v\|_\infty\le1\).
The family is empty if \(r=k\).
For \(r=0\), the same estimate follows from \(\mathcal B_0=\mathcal A\).
The triangle inequality proves the assertion.
\end{proof}

\begin{proposition}\label{supp:prop:odd-seven}
Let \(L=2k+1\), \(k\ge2\). Choose a prime \(q>k\) with \(q^k\ge2n\),
and put \(m=7(q-1)+1\). If \(n>12\) and \(2n\ge9m+3\), then
\[
 \edimm(S_{2k+1}(K_n))<k(2m+1)n.
\]
\end{proposition}
\begin{proof}
Use the labels and balanced degrees of Proposition~\ref{prop:odd},
with \(K=7\). The margin, size, and depth arguments are unchanged.
In~\eqref{eq:rounding}, each correction difference is supported on
the last \(k\) coordinates and has norm at most one.
Lemma~\ref{lem:odd-correction} bounds its image by two.
The support error adds at most four, so the total is at most \(6<7\).
The integer divisibility argument therefore gives
\eqref{eq:exact-label-map}, and the same recovery proves the claim.
\end{proof}

\section{A bound uniform in the path length}\label{app:uniform}

We prove Theorem~\ref{thm:uniform} using only positions
\(1,2,L-2,L-1\), so the construction uses four endpoint counts for
every \(L\ge5\). A four-coordinate Sidon labeling provides the counts;
we balance and realize them as landmark selections, then recover
each edge from its histogram.

\subsection{Four-coordinate labels}

The four counts must identify endpoint pairs at central edges and
still permit recovery away from the center. We obtain labels with
both properties by writing a finite-field parabola in four
coordinates, then scale and balance them so that binary matrices
realize the counts. Fix integers \(n\ge222\) and \(L\ge5\), and let \(q\) be the least prime strictly larger than \(\lceil\sqrt n\rceil\). Choose a nonsquare \(\nu\in\F_q\) and \(n\) distinct pairs
\[
(u_i,v_i)\in\F_q\times\F_q^\times.
\]
Index these pairs by \(0\le i<n\).
There are enough pairs because \(q(q-1)\ge n\). With representatives in \(\{0,\ldots,q-1\}\), put
\begin{equation}\label{uniform:eq:code}
c_i=(u_i,v_i,\ u_i^2+\nu v_i^2\bmod q,\ 2u_iv_i\bmod q).
\end{equation}
The first two coordinates identify \(i\), and \(v_i\ne0\).

\begin{lemma}\label{uniform:lem:sidon}
The vectors \(c_i\) have distinct unordered pair sums in \(\Z^4\), including pairs with repetition.
\end{lemma}
\begin{proof}
In \(\F_{q^2}=\F_q(\sqrt\nu)\), put \(x_i=u_i+v_i\sqrt\nu\). An equality of integer vector sums implies
\[
x_i+x_j=x_k+x_\ell,\qquad x_i^2+x_j^2=x_k^2+x_\ell^2.
\]
Since \(q\) is odd, the products also agree. Both pairs are the roots of the same monic quadratic. The pairs of indices therefore agree as multisets. This is the finite-field parabola construction of~\cite{cilleruelo,ruiz}, in coordinates.
\end{proof}

The four coordinates will determine counts at positions
\(1,2,L-2,L-1\), in that order. Their margins must have matching
totals. For \(t\in\{1,2,3,4\}\), define
\[
\mu_t=\left\lfloor\frac{3\sum_i c_{i,t}}n\right\rfloor,\qquad
R_t=3\sum_i c_{i,t}-n\mu_t\in\{0,\ldots,n-1\},
\]
and set \(m=3q-2\), \(T=2m=6q-4\).
The number \(T\) is the common base of each target margin.
Start with \(T+3c_{i,t}-\mu_t\). In coordinate \(3\), add
\(\sigma_3=\sgn(R_2-R_3)\) to exactly \(|R_2-R_3|\) entries. In coordinate \(4\), add
\(\sigma_4=\sgn(R_1-R_4)\) to exactly \(|R_1-R_4|\) entries. The chosen entries may, for example, be the first ones in the indexing of the vertices. Write these corrections as \(\varepsilon_{i,t}\), with \(\varepsilon_{i,1}=\varepsilon_{i,2}=0\), and define
\begin{equation}\label{uniform:eq:degrees}
D_{i,t}=T+3c_{i,t}-\mu_t+\varepsilon_{i,t},\qquad D_i=(D_{i,1},\ldots,D_{i,4}).
\end{equation}
Then
\begin{equation}\label{uniform:eq:balance}
\sum_iD_{i,1}=\sum_iD_{i,4}=nT+R_1,\quad
\sum_iD_{i,2}=\sum_iD_{i,3}=nT+R_2,\quad
m\le D_{i,t}\le3m.
\end{equation}
The last bounds use \(0\le\mu_t\le3(q-1)\) and \(|\varepsilon_{i,t}|\le1\).

\begin{lemma}\label{uniform:lem:robust}
The vectors \(D_i\) retain distinct unordered pair sums. In each of their first two coordinates, the possible values differ by multiples of three.
\end{lemma}
\begin{proof}
In each corrected coordinate all corrections belong to \(\{0,\sigma_t\}\) for one fixed sign \(\sigma_t\). The difference between two sums of two corrections has absolute value at most two. Hence an equality \(D_i+D_j=D_k+D_\ell\) forces
\(c_i+c_j=c_k+c_\ell\) coordinatewise: the other part of the difference is a multiple of three. Apply Lemma~\ref{uniform:lem:sidon}. The first two coordinates have no corrections, which proves the second assertion.
\end{proof}

Apply Lemma~\ref{lem:margins} to \((D_{\cdot,1},D_{\cdot,4})\) and
\((D_{\cdot,2},D_{\cdot,3})\). By~\eqref{uniform:eq:balance}, their totals are at least \(nT\), and their maximum is at most \(\Delta=3m\). The sufficient inequality becomes
\begin{equation}\label{uniform:eq:threshold}
\Delta(\Delta+1)\le nT
\quad\Longleftrightarrow\quad
2n\ge27q-15.
\end{equation}
It also implies \(\Delta<n\): \(n\ge(3/2)(\Delta+1)>\Delta\).

For \(n\ge1024\), Bertrand's postulate gives \(q<2\lceil\sqrt n\rceil<2\sqrt n+2\). The inequality \(2n\ge54\sqrt n+39\) holds at \(n=1024\) and its left side minus its right side is increasing thereafter. This proves~\eqref{uniform:eq:threshold}. Table~\ref{uniform:tab:primes} covers the remaining interval; the left endpoint of each interval suffices.

\begin{table}[htbp]
\centering\footnotesize
\caption{Prime intervals establishing~\eqref{uniform:eq:threshold} for \(222\le n<1024\). For each interval, \(q\) is the least prime strictly exceeding \(\lceil\sqrt n\rceil\).}\label{uniform:tab:primes}
\begin{tabular}{@{}rcc@{\hspace{1cm}}rcc@{}}
\toprule
Range of \(n\) & \(q\) & \(27q-15\) & Range of \(n\) & \(q\) & \(27q-15\)\\
\midrule
\(222\text{--}256\) & 17 & 444 & \(485\text{--}784\) & 29 & 768\\
\(257\text{--}324\) & 19 & 498 & \(785\text{--}900\) & 31 & 822\\
\(325\text{--}484\) & 23 & 606 & \(901\text{--}1023\) & 37 & 984\\
\bottomrule
\end{tabular}
\end{table}

Let \(M^{(1)},M^{(2)}\) be any two matrices realizing these pairs of margins.
For every \(i<j\), select vertices according to
\begin{equation}\label{uniform:eq:marks}
\eta_{ij}(1)=M^{(1)}_{ij},\quad
\eta_{ij}(2)=M^{(2)}_{ij},\quad
\eta_{ij}(L-2)=M^{(2)}_{ji},\quad
\eta_{ij}(L-1)=M^{(1)}_{ji}.
\end{equation}
Let \(W\) consist precisely of these selected vertices. The four positions are distinct for \(L\ge5\).
Their degree profile is
\[
(D_i(1),D_i(2),D_i(L-2),D_i(L-1))=D_i.
\]
Writing \(T_1=\sum_iD_i(1)\), \(T_2=\sum_iD_i(2)\), we obtain
\begin{equation}\label{uniform:eq:size}
|W|=T_1+T_2=2nT+R_1+R_2<(12q-6)n<24n^{3/2}+18n.
\end{equation}
Thus the size estimate will follow once every realization is shown to resolve.

\subsection{Recovering every edge from its histogram}\label{uniform:sec:decoding}

To prove that the constructed selection resolves the graph, we
recover an edge from its histogram. The last occupied level
determines its depth, and the remaining levels recover the endpoints
through separate counts, a Sidon pair sum, or the mixed coordinates
listed in Table~\ref{uniform:tab:decoding}.

\begin{table}[H]
\centering\small
\caption{Recovery after the depth is known. The three cases distinguish
whether the endpoint counts can be read separately or first appear as a sum.}
\label{uniform:tab:decoding}
\begin{tabular}{@{}p{1.5cm}p{4.5cm}p{8.5cm}@{}}
\toprule
Case & Information recovered & How it identifies the edge\\
\midrule
\(\delta\ge2\) & \(u_i,v_i\), then \(u_j,v_j\) &
Read the nearer endpoint from~\eqref{uniform:eq:near}, then the farther
one from~\eqref{uniform:eq:far} or~\eqref{uniform:eq:boundary}.\\[5pt]
\(\delta=0\) & \(D_i+D_j\) &
The Sidon property identifies the unordered pair. Its central edge is unique.\\[5pt]
\(\delta=1\) & \(u_i,v_j,v_i+u_j\), \(2u_jv_j\bmod q\) &
Equation~\eqref{uniform:eq:even} gives these four values.
Divide the fourth by \(2v_j\ne0\) in \(\F_q\) to recover \(u_j\),
then subtract from the third to recover \(v_i\).
The ordered pair fixes the central position.\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{uniform:prop:decode}
Every selection defined by~\eqref{uniform:eq:marks}, using any matrices with the margins~\eqref{uniform:eq:degrees}, resolves \(S_L(K_n)\).
\end{proposition}
\begin{proof}
We first recover the depth \(a\) of an edge. By Table~\ref{tab:distances}, every landmark is at distance at most \(L+a+2\).
The bounds in~\eqref{uniform:eq:balance} give at least \(nm\) landmarks of depth two, while the supports sharing \(i\) or \(j\) contain at most \(4\Delta=12m\) such landmarks. Since \(n>12\), a depth-two landmark exists on a disjoint support. Consequently,
\begin{equation}\label{uniform:eq:last}
\max\{t:H_e^W(t)>0\}=L+a+2.
\end{equation}
It remains to distinguish edges at the same \(a\).

We repeatedly use the following elementary observation. If \(y=3x+C+\xi\), where \(C\) is known and \(\xi\) lies in a known interval of three consecutive integers, then \(y\) determines the integer \(x\). The intervals for consecutive values of \(x\) are disjoint.

Write \(\eta_t=\eta_{ij}(t)\), with value zero at positions outside \(1,2,L-2,L-1\), and \(D_i(t)=0\) at inactive positions. There are three cases.

\smallskip\noindent\emph{Case 1: \(\delta=b-a\ge2\).}
For \(s=1,2\), Table~\ref{tab:distances} gives
\begin{equation}\label{uniform:eq:near}
H_e^W(a+s)=D_i(s)-\eta_s+\eta_{2a+s+1}.
\end{equation}
The paths from \(i\) supply \(D_i(s)-\eta_s\); the supporting path can supply the displayed additional bit. Other supports have larger distances. The error is in \([-1,1]\). Therefore these layers recover \(u_i,v_i\), and hence \(i\).

If \(a\ge1\), the next useful layers are
\begin{equation}\label{uniform:eq:far}
H_e^W(b+s)=D_j(s)+D_i(\delta+s)-\eta_{L-s}-\eta_{\delta+s},
\qquad s=1,2.
\end{equation}
These layers precede contributions from disjoint supports. Contributions from the supporting path itself vanish, since \(b+s>b\), its largest edge-to-vertex distance on that path. After subtracting the known \(D_i(\delta+s)\), the remaining error is in \([-2,0]\). The two coordinates of \(j\) are therefore recovered.

If \(a=0\), the second layer in~\eqref{uniform:eq:far} would receive contributions from disjoint supports. Instead use
\begin{align}
H_e^W(L)&=D_j(1)-\eta_{L-1},\notag\\
H_e^W(L+1)&=T_1-D_i(1)-D_i(L-1)-D_j(1)+D_j(2)
+\eta_{L-1}-\eta_{L-2}.\label{uniform:eq:boundary}
\end{align}
The first equation recovers \(u_j\), so \(D_j(1)\) is known. After moving the other known terms in the second equation, the remaining error is in \([-1,1]\), recovering \(v_j\).
Thus the histogram identifies the ordered endpoints and the position.

\smallskip\noindent\emph{Case 2: \(\delta=0\).}
Here \(L=2h+1\) and the edge is central. For \(s=1,2\), put
\(\gamma_{ij,s}=\eta_{ij}(s)+\eta_{ij}(L-s)\), the number of selected
vertices of depth \(s\) on its own support. For each active position
\(t\in\{1,2,L-2,L-1\}\), put
\[
 X_{ij,t}=D_i(t)+D_j(t)-\eta_{ij}(t)-\eta_{ij}(L-t).
\]
This counts landmarks at that position on paths sharing one endpoint,
with \(ij\) excluded. The histogram identity~\eqref{eq:central} records
\(\gamma_{ij,s}\) at distance \(h-s\) and \(X_{ij,t}\) at distance
\(h+t\); these levels are distinct. Since
\[
D_i(t)+D_j(t)=X_{ij,t}+\gamma_{ij,\min(t,L-t)}
\]
at each active position, it determines \(D_i+D_j\). Lemma~\ref{uniform:lem:robust} identifies the unordered support, which contains exactly one central edge.

\smallskip\noindent\emph{Case 3: \(\delta=1\).}
Here \(L=2h\), \(h\ge3\), and \(a=h-1,b=h\). Directly from Table~\ref{tab:distances},
\begin{align}
H_e^W(h)&=D_i(1)-\eta_1,\notag\\
H_e^W(h+1)&=D_i(2)+D_j(1)-\eta_2-\eta_{L-1},\notag\\
H_e^W(h+2)&=D_j(2)-\eta_{L-2},\notag\\
H_e^W(3h-1)&=D_j(L-1)-\eta_1.\label{uniform:eq:even}
\end{align}
For the last equation, only landmarks at position \(L-1\) on paths leaving \(j\) reach that layer; landmarks on disjoint supports begin at \(3h\).
The first and third equations recover \(u_i,v_j\), and the second recovers the integer \(v_i+u_j\).
The last recovers the fourth code coordinate \(2u_jv_j\bmod q\).
Indeed, its total correction \(\varepsilon_{j,4}-\eta_1\) lies in
\([-1,1]\) when \(\sigma_4=1\), in \([-2,0]\) when \(\sigma_4=-1\), and in \([-1,0]\) when \(\sigma_4=0\). Each is a known interval of width at most two.

Since \(v_j\ne0\), division by \(2v_j\) in \(\F_q\) gives \(u_j\).
The integer sum already recovered then gives \(v_i\). The ordered support and edge position are determined. This explains the nonzero second coordinate imposed in~\eqref{uniform:eq:code}.
All three cases identify the support and position once the depth is known.
Together with the size estimate~\eqref{uniform:eq:size}, this proves
Theorem~\ref{thm:uniform}.
\end{proof}

\section{Additional quantitative bounds}\label{app:refinements}

We refine the finite lower bounds and extend the known existence
ranges for long replacement paths. Central-edge histograms give
stronger counts, while independent selections, controlled through
distance-level forests, give further existence estimates and allow
the selection probability to vary.

\subsection{Finite central-edge bounds}
\label{subsec:central-lower}

Counting only the central edges gives another finite estimate and, at some odd
lengths, a larger leading constant. Its symmetric specialization also
quantifies the cost of equal profiles at opposite positions.

\begin{proposition}\label{prop:central-lower}
Let \(n\ge3\), let \(k,s\) be integers with \(k\ge1\) and
\(1\le s\le k\), and put \(L=2k+1\).
Suppose a landmark set distinguishes the central edges and has no
internal landmark of depth greater than \(s\). Its number \(B\) of
internal landmarks satisfies
\[
 B\ge
 \left\lceil\frac{F_{3^{s+1},\,2s}\bigl(\binom n2\bigr)}
                         {2(n-2)}\right\rceil.
\]
If its endpoint profiles are symmetric,
\(D_i(t)=D_i(L-t)\), then also
\[
 B\ge
 \left\lceil\frac{F_{3^{s+1},\,s}\bigl(\binom n2\bigr)}
                         {n-2}\right\rceil.
\]
In particular the respective asymptotic orders are
\(\Omega_s(n^{1+1/s})\) and \(\Omega_s(n^{1+2/s})\).
The first bound has leading constant
\[
 c_s=\frac{2s}{2s+1}
     \left(\frac{(2s)!}{3^{s+1}}\right)^{1/(2s)}
     2^{-2-1/(2s)}.
\]
\end{proposition}
\begin{proof}
For a support \(ij\), put
\[
 \begin{aligned}
 \gamma_{ij,t}&=\eta_{ij}(t)+\eta_{ij}(L-t) &&(1\le t\le s),\\
 X_{ij,t}&=D_i(t)+D_j(t)-\eta_{ij}(t)-\eta_{ij}(L-t) &&(1\le t<L).
 \end{aligned}
\]
Each \(X_{ij,t}\) counts selected vertices on paths sharing an endpoint, other
than \(ij\), and is therefore nonnegative.
Only the positions
\[
 J_s=\{1,\ldots,s,L-s,\ldots,L-1\}
\]
can have a nonzero \(X\)-coordinate.
Let \(A_0=\sum_i\alpha_i\), and let \(T_t\) be the total number of selected
internal vertices of depth \(t\).
Write \(H_{ij}=H_{e_{ij}}^W\) for the histogram of the unique central
edge \(e_{ij}\) on \(ij\). Its nonzero ranges are
\begin{equation}\label{eq:central}
 \begin{aligned}
 H_{ij}(k-t)&=\gamma_{ij,t} &&(1\le t\le s),\\
 H_{ij}(k)&=\alpha_i+\alpha_j,\\
 H_{ij}(k+t)&=X_{ij,t} &&(t\in J_s),\\
 H_{ij}(L+k)&=A_0-\alpha_i-\alpha_j,\\
 H_{ij}(L+k+t)&=T_t-\gamma_{ij,t}-X_{ij,t}-X_{ij,L-t}
                                                   &&(1\le t\le s).
 \end{aligned}
\end{equation}
All other entries are zero. These ranges are disjoint.
For the fixed landmark set, the central histogram is thus equivalent to
the tuple consisting of the \(s+1\) tags
\(\gamma_{ij,1},\ldots,\gamma_{ij,s},\alpha_i+\alpha_j\),
each in \(\{0,1,2\}\), and the \(2s\) coordinates
\((X_{ij,t})_{t\in J_s}\). The \(\binom n2\) such tagged vectors
must be distinct.

Every selected internal vertex on support \(u v\) contributes once
for each support containing \(u\) but not \(v\), and once for each
support containing \(v\) but not \(u\). Hence
\[
 \sum_{i<j}\sum_{t\in J_s}X_{ij,t}=2(n-2)B.
\]
Apply Lemma~\ref{lem:cost} with \(Q=3^{s+1}\),
\(d=2s\), and \(N=\binom n2\), then divide by \(2(n-2)\).
Integrality gives the first finite bound, and the asymptotic formula
gives the stated constant.

Under symmetry, \(X_{ij,t}=X_{ij,L-t}\).
The first \(s\) coordinates therefore determine the tuple, and their
total sum is \((n-2)B\). The same argument with \(d=s\)
gives the second bound.
\end{proof}

The unrestricted central bound is the specialization \(s=k\).
For example, at \(L=5\), its leading constant is
\(c_2=2/(5\sqrt6)\), whereas the star bound gives \(a_2=1/6\).
At \(L=7\),
\[
 a_3=\frac34(3/64)^{1/3}\approx0.270421794,\qquad
 c_3=\frac67(80/9)^{1/6}2^{-13/6}\approx0.274765879.
\]
Thus retaining both finite bounds preserves information beyond the
common growth exponent.

\subsection{A refined lower bound at length three}\label{app:refined-three}

The count in Proposition~\ref{prop:central-lower} treats the local
landmark choices as a fixed number of tags. We obtain a stronger bound
by retaining the number of supports of each local type. The counting
ingredient is again the lattice-point count for a simplex~\cite{beck}.

For an integer \(t\ge0\), write \(F(t)=F_{3,2}(t)\), the minimum total cost of
\(t\) distinct elements of
\(\{0,1,2\}\times\mathbb Z_{\ge0}^2\), where the cost of
\((a,u,v)\) is \(u+v\). Thus \(F(0)=0\). If \(t>0\) and \(\ell\)
is the least nonnegative integer with \(3\binom{\ell+2}{2}\ge t\), then
\begin{equation}\label{eq:refined-three-cost}
 F(t)=\ell t-\frac{\ell(\ell+1)(\ell+2)}2,
 \qquad
 F(t)=\frac23\sqrt{\frac23}\,t^{3/2}+O(t).
\end{equation}
Indeed, there are \(3(j+1)\) points of cost \(j\). Filling the levels
below \(\ell\) and then the required part of level \(\ell\) gives the
exact formula. The relations
\(t=3\ell^2/2+O(\ell)\) and
\(F(t)=\ell^3+O(\ell^2)\) give its asymptotic form.

Put \(M=\binom n2\). For integers \(0\le b\le2M\), define
\begin{equation}\label{eq:refined-three-j}
 J_M(b)=
 \min_{\substack{x\in\mathbb Z\\
 \max(0,b-M)\le x\le\lfloor b/2\rfloor}}
 \bigl(F(M-b+x)+F(b-2x)+F(x)\bigr).
\end{equation}
The interval in this definition is nonempty.

\begin{proposition}\label{prop:refined-three}
Let \(n\ge3\), and suppose that a set of landmarks distinguishes the
central edges of \(S_3(K_n)\). If \(B\) is the number of its internal
landmarks, then
\begin{equation}\label{eq:refined-three-finite}
 2(n-2)B\ge J_M(B).
\end{equation}
In particular, with
\[
 h(n)=\min\{b\in\{0,\ldots,M\}:2(n-2)b\ge J_M(b)\},
\]
one has
\begin{equation}\label{eq:refined-three-bilateral}
 h(n)\le B\le n(n-1)-h(n).
\end{equation}
Moreover,
\begin{equation}\label{eq:refined-three-asymptotic}
 B\ge c_*n^2-O(n),
 \qquad c_*=0.080208390067\ldots,
\end{equation}
where \(c_*\) is the unique solution in \((0,1/10)\) of
\begin{equation}\label{eq:refined-three-root}
 2c_* = \frac23\sqrt{\frac23}
 \bigl((1/2-c_*)^{3/2}+c_*^{3/2}\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Write each replacement path as
\(v_i-x_{ij}-x_{ji}-v_j\), and let \(\alpha_i\) and \(\eta_{ij}\)
indicate the selection of \(v_i\) and \(x_{ij}\), respectively.
Here \(x_{ij}=x_{ij}(1)\) and \(\eta_{ij}=\eta_{ij}(1)\).
Put
\[
 d_i^+=\sum_{j\ne i}\eta_{ij},\qquad
 d_i^-=\sum_{j\ne i}\eta_{ji},\qquad
 A_0=\sum_i\alpha_i,\qquad B=\sum_i d_i^+.
\]
For a support \(\{i,j\}\), define
\[
 s_{ij}=\eta_{ij}+\eta_{ji},\quad
 u_{ij}=d_i^++d_j^+-s_{ij},\quad
 v_{ij}=d_i^-+d_j^--s_{ij}.
\]
Both \(u_{ij}\) and \(v_{ij}\) are nonnegative. Its central-edge
histogram, ordered by distances zero to five, is
\[
 \bigl(s_{ij},\ \alpha_i+\alpha_j,\ u_{ij},\ v_{ij},\
 A_0-\alpha_i-\alpha_j,\ B-u_{ij}-v_{ij}-s_{ij}\bigr).
\]
Consequently, within a fixed class \(s_{ij}=s\), the triples
\((\alpha_i+\alpha_j,u_{ij},v_{ij})\) are distinct.

Let \(M_s\) be the number of supports in this class. Then
\[
 M_0+M_1+M_2=M,\qquad M_1+2M_2=B,
\]
and
\[
 \sum_{i<j}(u_{ij}+v_{ij})=2(n-2)B.
\]
For the last identity, the sums of the outdegrees and indegrees over all
pairs each contribute \((n-1)B\), while the two copies of
\(\sum_{i<j}s_{ij}\) subtract \(2B\).
Applying the definition of \(F\) in each of the three classes gives
\begin{equation}\label{eq:refined-three-classes}
 2(n-2)B\ge F(M_0)+F(M_1)+F(M_2).
\end{equation}
Taking \(x=M_2\) proves~\eqref{eq:refined-three-finite}.

The minimum defining \(h(n)\) exists. At \(b=M\), the choice \(x=0\)
gives \(J_M(M)\le F(M)\le(n-2)M\): the levels up to \(n-2\) contain
\(3\binom n2=3M\) points, each of cost at most \(n-2\).
Equation~\eqref{eq:refined-three-finite} therefore gives \(B\ge h(n)\)
when \(B\le M\), and the same conclusion is immediate when \(B>M\).
For the full vertex set, every central edge has histogram
\[
 \bigl(2,2,2n-4,2n-4,n-2,(n-2)(n-3)\bigr).
\]
Subtracting the chosen histogram from this common vector shows that the
complement also distinguishes all central edges. It has \(2M-B\)
internal landmarks. Applying the lower bound to that complement proves
\eqref{eq:refined-three-bilateral}. This complementation argument concerns
the central edges.

It remains to derive the constant. Write
\(C=(2/3)\sqrt{2/3}\). If \(B\ge n^2/10\), the desired asymptotic
bound follows from \(c_*<1/10\). Otherwise put
\(c=B/n^2\) and \(d=M_2/n^2\). The error term in
\eqref{eq:refined-three-cost} is uniform for arguments between zero and
\(M\). Divide~\eqref{eq:refined-three-classes} by \(n^3\) and use
\(M/n^2=1/2+O(1/n)\) to obtain
\[
 2c\ge C\min_{0\le d\le c/2}
 \bigl((1/2-c+d)^{3/2}+(c-2d)^{3/2}+d^{3/2}\bigr)-O(1/n).
\]
The function being minimized is convex. Its right derivative at zero is
\[
 \frac32\bigl(\sqrt{1/2-c}-2\sqrt c\bigr)\ge0
 \qquad(0\le c\le1/10).
\]
The minimum is therefore attained at \(d=0\).
Define
\[
 g(c)=2c-C\bigl((1/2-c)^{3/2}+c^{3/2}\bigr).
\]
On \([0,1/10]\), one has
\[
 g(0)<0,\qquad
 g(1/10)=\frac{5-\sqrt{15}}{25}>0,\qquad
 g'(c)=2+\frac{3C}{2}\bigl(\sqrt{1/2-c}-\sqrt c\bigr)>2.
\]
These facts prove the existence and uniqueness of \(c_*\).
The inequality \(g(c)\ge-O(1/n)\), together with the derivative bound,
gives \(c\ge c_*-O(1/n)\), proving
\eqref{eq:refined-three-asymptotic}.
\end{proof}

Every edge multiset resolving set distinguishes the central edges.
Proposition~\ref{prop:refined-three} thus improves the asymptotic lower
constant at length three. The simpler bound \(n^2/16-n/2\) remains an
explicit finite consequence of the terminal-edge count.

\subsection{A probabilistic bound for long replacement paths}
\label{app:long-path-probability}

The forest estimate of Allikvere~\cite[Lemma~11]{allikvere} converts
independent landmark choices into a bound on histogram collisions. We
recall the estimate and specialize its distance-level graph to complete
subdivisions. This gives an existence range at smaller orders than the
four-position construction. For every nonnegative integer \(j\), write
\[
 \beta(j)=2^{-j}\binom{j}{\lfloor j/2\rfloor}.
\]
\begin{lemma}[Forest estimate]\label{lem:distance-forest}
Select every vertex of a finite connected graph independently with
probability \(1/2\), and let \(W\) be the selected set. Fix two distinct
edges \(e,f\). Suppose that a forest \(F\) has vertices among the
nonnegative distance levels and that, for each edge
\(\{\lambda,\mu\}\in E(F)\), a group of \(m_{\lambda\mu}\) graph vertices
has \(\{d(e,x),d(f,x)\}=\{\lambda,\mu\}\).
Here \(m_{\lambda\mu}\) is a nonnegative integer and \(\lambda\ne\mu\).
Then
\[
 \Pr(H_e=H_f)\le\prod_{\{\lambda,\mu\}\in E(F)}\beta(m_{\lambda\mu}).
\]
\end{lemma}
\begin{proof}
The groups are disjoint because their unordered distance pairs differ.
Condition on all landmark choices outside them. Choose an orientation
of each forest edge. The contribution of its group to \(H_e-H_f\)
is its oriented incidence column multiplied by a signed sum of
independent Bernoulli variables. Replacing each negatively signed
variable \(X\) by \(1-X\) expresses this sum as a translate of
\(\operatorname{Bin}(m_{\lambda\mu},1/2)\). The greatest probability of any single value is
\(\beta(m_{\lambda\mu})\).

The incidence columns of a forest are independent. Equivalently,
successive elimination of leaves shows that fixing the net flow at
each vertex determines every edge flow. Thus \(H_e-H_f=0\) allows
at most one value for each group sum. Conditional independence gives
the product bound, which also holds after removing the conditioning.
This is the forest argument of~\cite[Lemma~11]{allikvere}.
\end{proof}

\begin{proposition}\label{prop:long-path-probability}
For all integers \(n\ge9\) and \(L\ge12\),
\[
 \operatorname{edim}_{\mathrm m}(S_L(K_n))
 \le\left\lfloor\frac{n+(L-1)\binom n2}{2}\right\rfloor.
\]
\end{proposition}
\begin{proof}
Put \(r=\lfloor L/2\rfloor\) and
\(N=n+(L-1)\binom n2\). Select each of the \(N\) vertices
independently with probability \(1/2\), and call the selected set \(W\).

\emph{Distance forests.}
For an edge \(e\), let \(q_e\) be its distance from its nearer original
endpoint. Its distances from its two supporting originals are
\(q_e,L-1-q_e\); every other original is at distance \(L+q_e\).
Fix \(e\ne f\), let \(I\) be the union of the originals supporting
them, and interchange \(e,f\) if necessary so that \(q_e\le q_f\).

First suppose some nearer original \(u\) of \(e\) satisfies
\(d(f,u)>q_e\). For every \(k\notin I\), the internal vertices on
the path \(uk\), measured from \(u\), satisfy
\begin{align*}
 d(e,x_{uk}(t))&=q_e+t,\\
 d(f,x_{uk}(t))&=\min\{d(f,u)+t,2L+q_f-t\}>q_e+t,
 \qquad 1\le t<L.
\end{align*}
The last inequality follows from \(d(f,u)>q_e\), \(q_f\ge q_e\),
and \(t<L\). The corresponding \(L-1\) unordered pairs of distance
levels form a forest. Their smaller endpoints are distinct, so the
smallest vertex of a hypothetical cycle would have to be the smaller
endpoint of two different edges. For each forest edge, the group has
\(n-|I|\) vertices. Lemma~\ref{lem:distance-forest} bounds this
pair's collision probability by \(\beta(n-|I|)^{L-1}\).

If this case fails, every nearer original of \(e\) is also a nearer
original of \(f\), and \(q_e=q_f\). Two distinct edges with the same
support cannot have this property. Nor can a central edge of an odd
path: its two nearer originals would force the supports, and then the
central edges, to coincide. The remaining pairs have supports with a common endpoint
\(01,02\), and both edges are at the same depth
\(q\in\{0,\ldots,r-1\}\) from the common original zero.

For such a pair and \(k\notin\{0,1,2\}\), the distances on path
\(1k\) are
\[
 \min\{L-1-q+t,2L+q-t\},\qquad
 \min\{L+q+t,2L+q-t\}.
\]
They differ exactly when \(1\le t\le r+q\). Their smaller levels
\(L-1-q+t\) are distinct, so these \(r+q\) pairs also form a forest.
The paths \(2k\) give the same pairs with the opposite orientations.
Each group therefore contains \(2(n-3)\) vertices. Its collision
probability is at most \(\beta(2(n-3))^{r+q}\).
Fig.~\ref{fig:distance-forest} displays this forest for one length and depth.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 original/.style={circle,fill=black,inner sep=1.8pt},
 level/.style={circle,draw,fill=white,minimum size=6mm,inner sep=1pt},
 landmark/.style={circle,fill=orange!85!black,inner sep=2.5pt}]
\node at (3,4.35) {(a) \(L=12,\ q=1,\ t=4\)};
\node[original,label=left:\(0\)] (o) at (0,1.8) {};
\node[original,label=above left:\(1\)] (i) at (2.5,3.6) {};
\node[original,label=below left:\(2\)] (j) at (2.5,0) {};
\node[original,label=right:\(k\)] (k) at (6,1.8) {};
\draw[black!50] (o)--(i)--(k)--(j)--(o);
\draw[black!35,dashed] (o)--(k) node[pos=.42,above=3pt,text=black] {\(12\)};
\draw[blue!80!black,line width=2.4pt] (.85,2.412)--(1.21,2.6712);
\draw[blue!80!black,line width=2.4pt] (.85,1.188)--(1.21,.9288);
\node at (1.02,2.99) {\(e\)};
\node at (1.02,.61) {\(f\)};
\node at (0,2.55) {\(q=1\)};
\node at (0,1.05) {\(q=1\)};
\node[landmark] (x) at (3.6667,3) {};
\node[landmark] (y) at (3.6667,.6) {};
\node[above right=1pt] at (x) {\(x_{1k}(4)\)};
\node[below right=1pt] at (y) {\(x_{2k}(4)\)};
\node at (3.02,3.67) {\(4\)};
\node at (3.02,-.07) {\(4\)};
\node at (3.75,2.5) {\((14,17)\)};
\node at (3.75,1.1) {\((17,14)\)};
\node at (3,-.78) {The ordered pairs give distances to \((e,f)\).};
\node at (10.55,4.35) {(b) From positions to pairs of levels};
\foreach \n/\x/\y in {11/7.3/3.2,14/8.6/3.2,17/9.9/3.2,18/11.2/3.2,15/12.5/3.2,12/13.8/3.2,13/8.6/1.5,16/9.9/1.5,19/11.2/1.5}
  \node[level] (v\n) at (\x,\y) {\(\n\)};
\foreach \a/\b/\t in {11/14/1,17/18/7,15/18/5,12/15/2,13/16/3,16/19/6}
  \draw[->] (v\a)--(v\b) node[midway,above=4pt,font=\scriptsize] {\(t=\t\)};
\draw[->,orange!85!black,very thick] (v14)--(v17)
  node[midway,above=4pt,font=\scriptsize,text=black] {\(t=4\)};
\node at (10.55,.1) {Arrow \(t\) joins the distances at position \(t\).};
\node at (10.55,-.55) {Seven distinct pairs, no cycle.};
\end{tikzpicture}
\caption{A shared-endpoint comparison for \(L=12\) and \(q=1\). In (a), the edges \(e\) and \(f\) have the same distance \(q\) from the original vertex \(0\). The vertices at position \(t=4\) on the supports \(1k\) and \(2k\) have ordered distance pairs \((14,17)\) and \((17,14)\). In (b), each position \(t=1,\ldots,7\) gives an arrow from the smaller level \(\ell_t\) to the larger level \(h_t\); the highlighted arrow corresponds to (a). These seven pairs form a forest. For each pair, varying \(k\) outside \(\{0,1,2\}\) supplies \(2(n-3)\) vertices. The drawn supports in (a) are schematic paths of length \(12\).}\label{fig:distance-forest}
\end{figure}
\FloatBarrier

\emph{Summing the collision probabilities.}
We use the elementary bound
\begin{equation}\label{eq:forest-binomial}
 \beta(j)\le\bigl(3\lceil j/2\rceil+1\bigr)^{-1/2}.
\end{equation}
For even indices, induction starts with \(\beta(0)=1\), uses
\(\beta(2k+2)=\beta(2k)(2k+1)/(2k+2)\), and observes that
\[
 (2k+2)^2(3k+1)-(2k+1)^2(3k+4)=k\ge0.
\]
The odd indices follow from \(\beta(2k-1)=\beta(2k)\).

Write
\[
 \widehat\beta(j)=(3\lceil j/2\rceil+1)^{-1/2},\qquad
 \theta_n=(3(n-3)+1)^{-1/2}.
\]
The numbers of unordered pairs of supports that are equal, sharing an endpoint,
or disjoint are respectively
\(\binom n2\), \(n\binom{n-1}{2}\), and \(3\binom n4\).
There are \(\binom L2\) pairs of different positions on one support
and \(L^2\) position pairs on two supports. Hence the total probability
for the pairs in the first case is bounded above by
\begin{equation}\label{eq:forest-generic}
 G(n,L)=L^2\left[
 \frac12\binom n2\widehat\beta(n-2)^{L-1}
 +n\binom{n-1}{2}\widehat\beta(n-3)^{L-1}
 +3\binom n4\widehat\beta(n-4)^{L-1}\right].
\end{equation}
The middle term uses all pairs of positions on supports with a common endpoint to overestimate
the number in the first case. The exceptional pairs are bounded
separately. There is one exceptional position pair at each depth \(q\)
for each pair of supports with a common endpoint, giving the bound
\begin{equation}\label{eq:forest-exceptional}
 E(n,L)=n\binom{n-1}{2}\frac{\theta_n^r}{1-\theta_n}.
\end{equation}
The union bound is therefore \(\Pr(\text{some collision})\le G(n,L)+E(n,L)\).

\emph{Uniform numerical bounds.}
For \(n\ge9\), the ratio of the expression in
\eqref{eq:forest-generic} at successive lengths is at most
\[
 \left(\frac{13}{12}\right)^2\frac1{\sqrt{10}}<1
 \qquad(L\ge12).
\]
For each parity of \(n\), every summand also decreases with \(n\).
Up to a positive constant it has the form
\[
 \frac{n(n-1)\cdots(n-k+1)}{(n-k+d)^{(L-1)/2}},
 \qquad k\in\{2,3,4\},\quad d\in\{2/3,5/3\}.
\]
Its logarithmic derivative is at most
\[
 \frac{k}{n-k+1}-\frac{L-1}{2(n-k+d)}<0.
\]
Indeed, it suffices that
\(11(n-k+1)-2k(n-k+d)>0\). Its minimum for the displayed choices
and \(n\ge9\) is \(38/3\), at \(k=4,d=5/3,n=9\).
It follows that
\begin{align*}
 G(n,L)&\le\max\{G(9,12),G(10,12)\}=G(10,12)\\
 &=\frac{55080}{13^5\sqrt{13}}+
   \frac{90720}{10^5\sqrt{10}}\\
 &<\frac{18360}{371293}+\frac{189}{625}<\frac9{25}.
\end{align*}
For the comparison, \(G(9,12)\) has the same second term and numerator
\(2592\) in its first term.

Since \(r\ge6\), the expression in
\eqref{eq:forest-exceptional} is at most
\(n\binom{n-1}{2}\theta_n^6/(1-\theta_n)\), which decreases with \(n\ge9\).
For example,
\[
 n\binom{n-1}{2}\theta_n^6
 =\frac1{54}\prod_{j=0}^2\frac{n-j}{n-8/3},
\]
and all three factors decrease; so does \((1-\theta_n)^{-1}\).
Therefore
\[
 E(n,L)\le\frac{252}{19^3(1-1/\sqrt{19})}
 <\frac{336}{6859}<\frac1{20}.
\]
The probability of any collision is consequently less than
\(9/25+1/20=41/100<1/2\).

Finally, the symmetry of \(\operatorname{Bin}(N,1/2)\) gives
\(\Pr(|W|\le\lfloor N/2\rfloor)\ge1/2\). With positive probability
the landmark set both satisfies this size bound and has no histogram
collision. Such a set proves the proposition.
\end{proof}

\subsection{Sparse independent selections}

The same distance forests give a finite bound with the selection
probability as a parameter. This can be useful when \(L\) varies with
\(n\), although its fixed-length exponent is weaker than
Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:biased-selection}
Let \(L\ge14\) be an integer, and put \(r=\lfloor L/2\rfloor>6\),
\(R=L-1\), and \(\alpha_L=3R/r-4>0\).
Define
\[
 n_{\rm prob}(L)=\left\lceil\max\left\{8,\,
 8^{r/(r-6)},\,L^{2/\alpha_L}\right\}\right\rceil.
\]
For every \(n\ge n_{\rm prob}(L)\), writing
\(N=n+(L-1)\binom n2\), we have
\[
 \edimm(S_L(K_n))\le
 \left\lfloor8Nn^{-1+6/r}\right\rfloor.
\]
\end{proposition}
\begin{proof}
For a signed sum of independent Bernoulli variables with total variance
\(V>0\), every atom has probability at most \(\sqrt{\pi/(8V)}\).
Indeed, replace a negative Bernoulli variable by its complement and
absorb the constant. Fourier inversion bounds each atom by
\[
 \frac1{2\pi}\int_{-\pi}^{\pi}
 e^{-2V\sin^2(t/2)}\,dt
 \le\frac1{2\pi}\int_{-\infty}^{\infty}
 e^{-2Vt^2/\pi^2}\,dt
 =\sqrt{\frac{\pi}{8V}}.
\]
Here \(\sin(|t|/2)\ge |t|/\pi\) for \(|t|\le\pi\).

Select each vertex independently with probability \(0<p\le1/2\).
Let \(W\) be the selected set and put \(w=np\).
For \(n\ge8\), each generic forest group contains at least \(n/2\)
vertices and has variance at least \(w/4\). Each exceptional group
contains \(2(n-3)\ge n\) vertices and has variance at least \(w/2\).
Their largest atoms are therefore less than \(\sqrt{2/w}\) and
\(1/\sqrt w\), respectively. The conditioning and leaf-elimination
proof of Lemma~\ref{lem:distance-forest} applies with these atom bounds.
For \(w>1\), the two classes of pairs have total collision
probability less than
\[
 \frac{L^2n^4}{8}\left(\frac2w\right)^{R/2}
 \quad\hbox{and}\quad
 \frac{n^3}{2}\frac{w^{-r/2}}{1-w^{-1/2}}.
\]
The first count bounds all pairs among the \(L\binom n2\) edges.
The second sums the exceptional depths as a geometric series.

Choose \(p=4n^{-1+6/r}\). The threshold gives \(p\le1/2\),
\(w=4n^{6/r}\ge4\), and \(n^{\alpha_L}\ge L^2\).
Thus the two displayed probabilities are at most \(1/8\) and
\(2^{-r}\le1/128\). Also \(\alpha_L\ge2-3/r>0\), since
\(R\ge2r-1\), so the threshold is well defined.
By Markov's inequality, \(\Pr(|W|>2Np)\le1/2\).
The sum of this probability and the collision bound is less than one.
Some selection resolves all edges and has size at most
\(\lfloor2Np\rfloor\), as required.
\end{proof}

\FloatBarrier
\small

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}